\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{question}[theorem]{Problem}
\newcommand{\Eq}{\operatorname{Eq}}\newcommand{\Latt}{\mathcal L}
\title{Equations of Hilbert lattices: dimension, field,\\closure and spectral obstructions}
\author{Joaquim Reizi Higuchi\\[2pt]\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\[2pt]\small ORCID: \href{https://orcid.org/0009-0006-1392-3770}{0009-0006-1392-3770}}
\date{25 December 2026 (version 0.4.4)\\[2pt]\small DOI: \href{https://doi.org/10.5281/zenodo.25632697}{10.5281/zenodo.25632697}}
\begin{document}\maketitle
\begin{abstract}
We survey the closed-subspace lattices of Hilbert spaces as algebraic models for quantum logic, distinguishing their structural and representation theory, equational theories, and operator-enriched semantics. Finite-dimensional identity decision, the common theory of finite dimensions and type II$_1$ factors, and the common nonmodular infinite-dimensional theory have different effective boundaries. We give detailed proofs of explicit three-variable minimum-dimension identities, sharp real--complex dimension thresholds, and finite-witness and closure obstructions. Geometric and categorical reconstruction, small subspace systems, strong versus weak embedding, and spectral perturbation clarify which facts are intrinsic to lattice diagrams. Separate sections treat states, contextual probabilities, measurement, composition and information invariants. Recent preprint claims are distinguished from classical theorems and checked supporting proof records. The final research agenda identifies precise unresolved obligations and already settled neighboring questions.
\end{abstract}
\section{Introduction}
Birkhoff and von Neumann \cite{BvN} treated the closed-subspace lattice as the algebra of quantum events. It differs from a Boolean algebra even in dimension two, while finite-dimensional Hilbert geometry satisfies the modular law. In the infinite-dimensional case, topological closure in the join is essential, and the relevant algebraic identity is orthomodularity. Amemiya and Araki \cite{AA} connected orthomodularity of biorthogonally closed subspaces with completeness of an inner-product space. These are separate algebraic and analytical assertions; neither establishes a decision procedure for pure identities.

Dunn, Hagge, Moss and Wang \cite{DHMW} revived the study of the exact equational theories of finite-dimensional subspaces in quantum computation. The later survey by Harding and Wang \cite{HW} places the subject between universal algebra, operator theory and the classical question of finite-dimensional quantum satisfiability. We follow this division rather than treating the word problem, quasi-identities, and strong Hilbert representations as interchangeable. Our first objective is to describe the finite-dimensional hierarchy and its exact limits, including field-dependent finite witness sizes. We then analyze the failure of naive finite approximation in infinite dimension and the limitations of lattice data in distinguishing operator models. The final questions are intended to clarify what additional complexity bounds, stability theorems and structural invariants would be needed for stronger results.
\section{Signature and model strata}
For a real or complex Hilbert space $H$, let $\Latt(H)$ be all closed linear subspaces, with
\[
 U\wedge V=U\cap V,\quad U\vee V=\overline{U+V},\quad
 U'=U^\perp,\quad 0=\{0\},\quad 1=H.
\]
This is an orthomodular lattice. All finite-dimensional subspace lattices are modular, whereas infinite-dimensional Hilbert lattices need not be. This separates the following objects:
\[
 E_{\mathbb K,d}^{(n)}=\Eq_n(\Latt(\mathbb K^d)),\qquad
 E_{\mathbb K,\mathrm{fd}}^{(n)}=\bigcap_{d\ge1}E_{\mathbb K,d}^{(n)},\qquad
 E_{\mathbb K,\infty}^{(n)}=\Eq_n(\Latt(\ell^2(\mathbb K))).
\]
Superscript $(n)$ restricts equations to $n$ variables. An enriched operator signature with matrix entries, projection products, norms, actual ranges or trace is \emph{not} the pure ortholattice signature. A classification in the enriched signature cannot be inferred from a pure equational theorem.

\begin{figure}[htbp]
\centering
\[
\begin{array}{c@{\qquad}c}
 E_{\mathbb R,d}\supseteq E_{\mathbb C,d} & E_{\mathbb K,1}\supsetneq E_{\mathbb K,2}\supsetneq E_{\mathbb K,3}\supsetneq\cdots\\
 &\rotatebox{90}{$\supseteq$}\\[-1mm]
 & E_{\mathbb R,\mathrm{fd}}=E_{\mathbb C,\mathrm{fd}}=\Eq(\mathcal P(M_{II_1}))\\
 &\rotatebox{90}{$\supsetneq$}\\[-1mm]
 & E_{\mathbb R,\infty}=E_{\mathbb C,\infty}
\end{array}
\]
\caption{Inclusions and coincidences of pure equational theories, where $M_{II_1}$ is any type $\mathrm{II}_1$ factor. For a larger ambient space, put a finite counterexample on an orthogonal summand and assign arbitrary subspaces on its orthogonal complement. Operations are coordinatewise on reducing subspaces, so the counterexample persists; the interval alone is not a bounded homomorphism into the larger lattice. Strictness at the lower edge arises from modularity. The fixed-field chain includes all positive dimensions. The real--complex comparison at fixed $d$ is not asserted strict for every $d$. The infinite-dimensional coincidence is proved in the later section on the common infinite-dimensional theory.}
\label{fig:eq-regimes}
\end{figure}

\section{Geometric reconstruction and the limits of the lattice signature}
\label{s:geometry}
\subsection{Orthogonal closure, completeness, and coordinatization}
For any inner-product space $V$, the biorthogonally closed sets of vectors are linear subspaces. Their lattice has intersection, biorthogonal closure of sum, and orthogonal complement. What distinguishes a Hilbert space is not just the existence of these operations but the decomposition of every vector into its components in each closed subspace and its orthogonal complement. The theorem of Amemiya and Araki \cite{AA} states the converse for complex inner-product spaces; analogous arguments apply to the real case. Its proof exploits the geometry of noncomplete inner-product spaces to construct a biorthogonally closed subspace for which this orthogonal splitting fails. This is a structural characterization, not an equational definition of a class of operators with a specified field. For an abstract OML, completeness of the lattice is a different requirement from completeness of a normed space. The orbit obstruction for arbitrary OMLs discussed in the companion OML survey makes the difference particularly acute: an abstract finitely generated OML need not admit any faithful embedding into a complete OML.

In finite dimension the field can still be almost arbitrary. An anisotropic Hermitian space over a skew field has an ordinary modular subspace lattice, and orthocomplementation is induced by the form. For finite-field examples one must be much more careful: a nondegenerate form need not be anisotropic, since a line can be orthogonal to itself, in which case complementing subspaces via this form fails the bounded ortholattice axiom. Chajda and L\"{a}nger \cite{HILL010} investigate the finite-field setting with explicit restrictions. By contrast the proatomic representation programme of Herrmann and Roddy \cite{HILL013} and the representation of regular rings by Herrmann and Niemann \cite{HILL014} give algebraic model classes relevant to equational approximations. Neither proatomicity nor a coordinatization alone identifies a lattice with the full lattice of closed subspaces of a real or complex Hilbert space.

The orthogonality representation theorem discussed by Holland \cite{HILL032}, based on Sol\`{e}r's theorem, recovers one of the three classical division rings from an infinite orthonormal sequence in an orthomodular Hermitian space. The equal-length requirement is important: the existence of arbitrarily many pairwise orthogonal nonzero vectors is not a substitute for an infinite orthonormal sequence in a general skew field. In the normalized real and complex situation this distinction disappears, but the theorem's content is precisely that conditions in the general field recover classical analysis. The geometric approach to linear orthosets in Paseka and Vetterlein \cite{HILL009} and its finitary precursor \cite{HILL015} reformulate projective geometry using a symmetric irreflexive relation. In rank at least four, the linear orthoset axioms yield the projective points of an anisotropic Hermitian space. Orthomodularity of the biorthogonal closure lattice is a further condition, formulated by the maximal orthogonal-set criterion of Dacey spaces.

For clarity, if $X$ is an orthoset and $A\subseteq X$, define
\[
 A^\perp=\{x\in X:x\perp a\text{ for all }a\in A\},\qquad
 \mathcal C(X)=\{A:A=A^{\perp\perp}\}.
\]
This is a complete ortholattice for an irreflexive proper orthogonality relation (with the harmless zero-element convention adjusted when needed). A Dacey condition requires that in every orthoclosed $A$, any maximal orthogonal subset $D$ have $D^{\perp\perp}=A$. For Hilbert rays the condition is just completeness of an orthonormal basis of a closed subspace. The point is that a combinatorial orthoset may satisfy the condition without being a Hilbert ray geometry. Vetterlein's transitivity approaches for real spaces \cite{HILL034} and infinite-dimensional complex spaces \cite{HILL068} illustrate exactly where geometric symmetry is needed. Lindenhovius and Vetterlein's Sasaki-map characterization \cite{HILL007} uses point-level orthogonal projection: an abstract Sasaki map onto an orthoclosed subset is a retraction with an appropriate orthogonality adjoint condition. This is not the claim that every OML, which already has lattice Sasaki terms, has a Hilbert realization. The crucial additional input is the behaviour of points under these maps.

\begin{proposition}
A closed-subspace lattice of a real or complex Hilbert space has the covering property: if $a$ is a closed subspace and $p$ is a line not contained in $a$, then $a\vee p$ covers $a$.
\end{proposition}
\begin{proof}
Let $p=\mathbb K u$. The vector $(I-P_a)u$ is nonzero. Then $a\vee p=a\oplus\mathbb K(I-P_a)u$. A closed subspace between $a$ and this orthogonal sum is determined by its intersection with the one-dimensional complementary part, by orthogonal decomposition. There are exactly two choices.
\end{proof}
One cannot reverse this reasoning for arbitrary abstract OMLs without hypotheses on irreducibility, atomisticity, rank and representation. The covering property is already informative for finite incidence models: it rules out many horizontal pastings, but it is not required of a finite OML that embeds only as a sublattice of a Hilbert lattice. Covers in a sublattice can skip ambient elements, and atoms need not be rays. This observation will matter in Section~\ref{s:representations}.

\subsection{Reconstruction of maps and automatic rigidity}
The full projective lattice retains much more information about its geometry than the sublattice generated by a few marks. The fundamental theorem of projective geometry gives a semilinear implementation of suitable lattice isomorphisms. Additional preservation of orthogonality allows one to normalize to unitary or antiunitary maps in classical Hilbert settings of sufficient dimension. Pankov and Vetterlein's geometric proof \cite{HILL033} is noteworthy because orthogonality preservation without an assumed surjectivity is sufficient for complex Hilbert spaces of finite dimension at least three; their lineation formulation separates the general isometric embedding conclusion from the finite-dimensional onto conclusion. The rank condition cannot simply be dropped: the orthogonality graph of a two-dimensional Hilbert space is a matching of complementary rays, whose pair permutations are far more numerous than the transformations of its metric Bloch sphere.

Chevalier \cite[Thm.~2]{HILL084} identifies the automorphisms of a different construction, the projection poset of an irreducible G-lattice (complete or modular complemented DAC-lattice) of length at least four. Its elements are image/kernel pairs of complementary subspaces satisfying suitable modular-pair conditions. Even automorphisms preserve the image/kernel roles and arise from lattice automorphisms; odd ones interchange these roles and arise from anti-automorphisms. The proof uses atom and coatom incidence to recover the action on the finite/cofinite sublattice, then extends by atomisticity. For a Hilbert space the resulting poset represents bounded linear idempotents, not merely orthogonal projections. Confusing those two posets would obscure the role of orthocomplementation.

The Grassmannian results of Pankov \cite{HILL047,HILL048,HILL049} treat rank-specific geometries. Here incidence, orthogonality, order, and preservation of transition probabilities are different assumptions. The geometric proof mechanism recovers adjacency, lines or lower-dimensional Grassmannians, then applies projective geometry. On infinite-dimensional Grassmannians there are non-surjective maps preserving orthogonality whose ranges do not arise from linear or conjugate-linear isometries under the weakest hypotheses; an isometry classification must state the actual assumptions. A rank-preservation theorem is not a classification of embeddings of arbitrary finite OML tables.

For a concrete von Neumann algebra $M\subseteq B(H)$ let $\mathcal P(M)$ denote its self-adjoint idempotents. The lattice contains the meet and join of any family of these projections calculated on $H$. Dye's reconstruction is generalized by Hamhalter \cite[Thms.~4.2--4.3]{HILL088}: when the domain AW$^*$-algebra has no type $I_2$ direct summand, a map of projection lattices preserving arbitrary suprema and orthocomplements extends to a Jordan $*$-homomorphism; an orthoisomorphism extends to a Jordan $*$-isomorphism. The proof first regards the map as an additive projection-valued measure, obtains linearity in two-projection generated subalgebras and then uses preservation of conjugation by symmetries. This theorem needs much more than the equality of equational theories. Nor does Jordan reconstruction preserve the orientation of multiplication: the opposite algebra shares the same Jordan product.

Mori \cite[Thm.~3.1]{HILL091} gives another rigidity theorem: von Neumann algebras with no type $I_1$ direct summands are Jordan $*$-isomorphic precisely when their full projection lattices are isometric for the operator norm. Proper Grassmann components and central support recover direct summands, followed by an extension of the isometry and a direct-summand Schr\"{o}der--Bernstein argument. By comparison, the marked eight-element lattice constructed later in this survey retains no entire ambient projection-lattice geometry. There is therefore no conflict between these reconstruction theorems and the loss of arbitrary angle spectra in a small generated sublattice.

The operator-norm topology itself can be compared with lattice-defined neighbourhood relations. Brunet \cite[Thms.~20--21]{HILL085} constructs an intrinsic topology from iterated orthogonality relations, obtains the metric topology for Hilbert lattices in dimension at least three, and the discrete topology for Boolean algebras. In applying such results in infinite dimension, supremal distances rather than assumed attained maxima are the appropriate metric quantities. The equality of topologies does not mean that the meet operation is jointly continuous in that topology; indeed two distinct lines converging to the same line give a counterexample already in dimension two. This is a particularly instructive distinction for quantitative finite-witness problems.

\subsection{Relative rank and classification of small generated configurations}
A closed subspace lattice is simple as an abstract bounded lattice in many classical finite-dimensional cases, but the algebra of a marked tuple may be very small or have multiple factors. For two projections there is a precise decomposition into the four commuting corner projections and a generic two-subspace part. Halmos's canonical generic block model has two subspaces given by an axis and the graph of an injective positive angle transform (or equivalently by the sine/cosine operator block matrices). In the generic sector the two projections and their two complements form four incomparable proper elements, with zero meet and full closed join for any distinct pair. Thus the six-element $MO_2$ occurs independent of the continuous geometry of the angle operator.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.9mm}
\begin{picture}(118,43)
\put(5,18){\line(1,0){46}}\put(28,0){\line(0,1){36}}
\put(8,8){\line(2,1){40}}\put(37,0){\line(-1,2){18}}
\put(52,18){$U$}\put(29,32){$U^\perp$}
\put(48,28){$V$}\put(9,34){$V^\perp$}
\put(5,39){(a) Distinct nonorthogonal lines}
\put(87,36){$1$}\put(68,18){$U$}\put(80,18){$U^\perp$}\put(95,18){$V$}\put(107,18){$V^\perp$}
\put(87,2){$0$}
\put(87,33){\line(-1,-1){14}}\put(87,33){\line(-1,-2){7}}
\put(88,33){\line(1,-2){7}}\put(88,33){\line(1,-1){14}}
\put(87,6){\line(-1,1){14}}\put(87,6){\line(-1,2){5}}
\put(88,6){\line(1,2){5}}\put(88,6){\line(1,1){14}}
\put(64,39){(b) Same abstract $MO_2$}
\end{picture}
\caption{A geometric configuration and its marked lattice diagram. Varying the angle does not change the six-element incidence table as long as the four lines remain distinct. Edges in (b) are cover relations, not orthogonality relations. Schematic not to scale.}
\end{figure}

The distinction between small marked lattice and operator equivalence becomes much stronger for three and four subspaces. Enomoto and Watatani's study of three-subspace systems \cite{HILL062} uses bounded invertible systems of maps, decompositions of pairwise sums/intersections and a double triangle; without closed-sum hypotheses one cannot apply the finite-dimensional classification verbatim. Their four-subspace work \cite{HILL063,HILL064} develops indecomposable systems via graphs of operators and representations of quivers. Infinite-dimensional examples admit behaviours far beyond finite-dimensional Kronecker-type normal forms. In particular, classifying orthogonal-complemented term diagrams is not the same problem as classifying subspace systems up to a bounded invertible map, since such a map need not preserve orthogonality.

Dong, Wu and Yuan \cite{HILL065} and Kli\'{s}-Garlicka and M\"{u}ller \cite{HILL066} investigate small subspace lattices in connection with operator reflexivity. The reflexive lattice of a family of operators consists of subspaces invariant under every operator in the family; it is a complete subspace lattice but need not be closed under orthocomplements. If the family is closed under adjoints, invariance is equivalent to reduction, so orthogonal complements are again invariant. These representation questions are thus naturally adjacent to, but not identical with, pure OML classification. A finite family of projections generates a concrete operator $*$-algebra and an ortholattice; the latter need not determine the former. Their commutants and the geometry of finite-rank sectors have to be treated separately.

\subsection{Morphisms: product, quotient and direct sum}
The category of full Hilbert lattices admits particularly natural relative embeddings. If $H=K\oplus L$, the reducing subspaces relative to this splitting form the direct product $\Latt(K)\times\Latt(L)$. The map $(U,V)\mapsto U\oplus V$ preserves all lattice operations, including complements. However the full ambient lattice is strictly larger whenever both factors are nonzero: the ray spanned by a vector with two nonzero coordinates is not in this product. The diagonal copy $U\mapsto U\oplus U$ is a bounded homomorphism into $\Latt(K\oplus K)$. The two axes and diagonal/antidiagonal of this space give an external $MO_2$ with which the diagonal copy commutes. This construction is not a proof that arbitrary abstract OMLs admit such a doubling.

\begin{proposition}
For any bounded homomorphism $f$ of an ortholattice, equality tests at its images can only lose distinctions. For a full Hilbert lattice on $H$, restricting to a proper nonzero summand does not generally define a bounded lattice homomorphism on all of $\Latt(H)$.
\end{proposition}
\begin{proof}
The first assertion is preservation of all terms under $f$. For the second, take a nonzero $u\in K$ and $v\in K^\perp$ in an orthogonal decomposition of $H$. Let $U,V$ be the lines generated by $u+v$ and $u-v$. Both meet $K$ trivially, whereas their join meets $K$ in $\mathbb K u$. Hence $W\mapsto W\cap K$ fails to preserve the join of this pair. On the reducing sublattice the product argument above gives a homomorphism.
\end{proof}
This elementary example supplies the missing hypothesis in naive compressions: one must prove that the chosen subspace reduces all input projections and all relevant outputs. Replacing intersection by compressing a projection does not solve the issue, because the compressed operator may be an effect rather than an idempotent.

\subsection{Categorical semantics, rather than a new signature-free representation}
The dagger-kernel programme of Heunen and Jacobs \cite[Prop.~24]{HILL102} obtains the orthomodular structure on kernel subobjects, and the Sasaki adjunction from image/pullback along the projection associated with a kernel. In Hilbert space, if $m:M\hookrightarrow H$ is an isometry then $mm^*$ projects onto its range, giving
\[
 (mm^*)_*(K)=\overline{P_MK},\qquad
 (mm^*)^{-1}(N)=M^\perp\vee(M\wedge N).
\]
These are respectively a left adjoint and its right adjoint in the order of closed subspaces. The additional existence of universal quantifiers as right adjoints of all substitutions forces Booleanity (Prop.~25). Heunen's related categorical formulation \cite{HILL035} gives the same conceptual reason why nonclassical conjunction cannot simply be reinterpreted as ordinary classical implication. Janowitz's quantifier algebra \cite{HILL016} and Foulis's coordinatizing semigroups \cite{HILL017} are historical precursors emphasizing that logical operations can arise from algebraic structure of maps.

Paseka and Vetterlein \cite[Thms.~6.7,6.9,6.12]{HILL089} prove that orthoclosure is a faithful dagger functor from irredundant orthosets to complete ortholattices, essentially surjective, but generally without either adjoint. Restricting to Fr\'{e}chet orthosets and atom/zero-preserving adjoints yields a dagger equivalence with complete atomistic ortholattices. The Dacey variant targets complete OMLs. Their further work \cite[Thms.~3.23,5.8--5.9]{HILL103} relates adjointable maps of projective orthosets to linear maps of the Hermitian spaces; with strong transitivity and infinite rank the classical fields emerge. The new categorical reconstruction of complex Hilbert spaces \cite[Thm.~9.13]{HILL090} adds dagger biproducts, orthogonal subspace splitting, conditions on maps between unital orthosets, ordered availability of dagger monomorphisms, infinite rank and strict square roots of dagger automorphisms. Scalar-field rigidity uses Sol\`{e}r-type arguments followed by the strict-root condition that excludes the real and quaternionic cases. Fullness uses algebraic generation of operators by projections and sums of products, not merely joins and meets.

There are independent reconstructions with different structures: Heunen and Kornell \cite{HILL069} characterize Hilbert categories via dagger and categorical completeness; Heunen, Kornell and van der Schaaf \cite[Thm.~26]{HILL076} characterize real or complex Hilbert spaces and linear contractions in a dagger rig setting with a scalar localization argument; Lack and Tobin \cite[Thms.~6.8,7.4]{HILL077} use a simple generator, biproducts, dagger kernels and directed colimits, with a further monoidal requirement to exclude quaternions. These are not identical hypotheses, and reconstruction of a richer category should not be confused with recognition of a pure bounded-lattice reduct. This boundary is especially important if one seeks connections with representation questions of arbitrary abstract OMLs.

Finally, Dietzel and Rump \cite[Thm.~1]{HILL086} builds a paraunitary group of a concrete von Neumann algebra. The elementary unitary Laurent polynomial $p+p^\perp t$ is associated with a projection $p$; successive decomposition of the first quotient of a bounded shift-invariant formal-series subspace yields a free transitive action on the stated space of invariant subspaces. This connects the structure-group approach to concrete geometry, but it assumes a Hilbert-space action from the start. It cannot be used as a circular proof of the existence of a Hilbert representation.

\section{Finite-dimensional theories and their common intersection}\label{s:finite}
\subsection{Decidability and nonisomorphic models with identical theories}
For an OML equation $e$, write $\Eq(\mathcal K)$ for validity throughout a specified class $\mathcal K$ of models (or in a single specified lattice). Hagge \cite[Thm.~1]{Hagge} proved that distinct finite dimensions over the complexes have distinct equational theories. The strict descending chain of theories and its common intersection are summarized by Harding and Wang \cite[Thm.~4.6]{HW}. Herrmann's account \cite[Thm.~2]{Herrmann} provides a more extensive structural comparison. Namely, if $E_{\rm fd}$ denotes the common theory of all finite-dimensional complex Hilbert lattices, then this theory also coincides with the common finite-dimensional real theory, the theory of the standard metric-limit continuous geometry $CG(\mathbb C)$, and the theory of the projection lattice of \emph{each} type $\mathrm{II}_1$ factor. The last assertion is due to Giudici, with the proof presented by Herrmann \cite[Thm.~5.1]{Herrmann2010}. Moreover, the theory common to the \emph{class} of finite Rickart $C^*$-algebra projection lattices equals $E_{\rm fd}$. This is not a statement about every individual finite Rickart algebra; $\mathbb C$ alone would be a counterexample. Equality of equational theories does not imply isomorphism or even faithful embedding. In particular von Neumann's continuous geometry and the hyperfinite factor projection lattice need not be isomorphic despite having identical identities \cite[Sec.~5]{Herrmann}.

A fixed finite Hilbert dimension is susceptible to the decision methods of real algebraic geometry. For completeness, one standard translation is recalled below.
\begin{proposition}[Elementary finite-dimensional decision reduction]
For each fixed positive $d$, $\Eq(\Latt(\mathbb R^d))$ and $\Eq(\Latt(\mathbb C^d))$ are decidable.
\end{proposition}
\begin{proof}Represent a subspace by a unique self-adjoint idempotent $P$. For two projections, $P\le Q$ iff $PQ=P$. The meet is the unique projection $R$ satisfying $R\le P,Q$ and $\forall S\,((S\le P,Q)\implies S\le R)$, with $S$ restricted to projections. The complement is $I-P$ and join follows by De Morgan. Every finite term yields a first-order polynomial formula describing its value, and inequivalence is satisfiability of this formula with unequal output projections. For complex matrices encode real and imaginary entries. Quantifier elimination for real closed fields decides the resulting sentence.\end{proof}
This is a standard reduction. Moreover the finite-dimensional common theory is also decidable: Herrmann \cite[Sec.~8]{Herrmann} records that a failure in some finite dimension has a countermodel in dimension bounded by the length of the equation. Together with the above fixed-dimension algorithm this yields a uniform test. It is not an infinite-dimensional witness theorem. Strong satisfiability (an assignment making a term equal to the full ambient space) and quasi-equations over varying finite dimensions are different problems, with undecidability results discussed in \cite[Sec.~8]{Herrmann}. Complexity claims must distinguish fixed dimensions, the ordinary finite syntax-tree input, and the model of computation (for example, classical bit complexity versus the Blum--Shub--Smale real model).
 
\subsection{A three-variable dimension hierarchy}
Write $\pi_A(U)=A\wedge(A^\perp\vee U)$ for the Sasaki projection. The following explicit family is proved in full below (see the prior proof record \cite{FRT001}); the construction and proof are included to distinguish it from the unrestricted-arity theorem. Put
\[
 W_0=z,\quad W_{j+1}=W_j\vee\pi_x(W_j)\vee\pi_y(W_j),\qquad e_d:W_d=W_{d-1}.
\]
The interpretation of $\pi_X(U)$ in a Hilbert lattice is the closure of the ordinary projected image $P_XU$. In every OML, an evaluation of the iteration forms an increasing sequence; if equality occurs it persists under the same update. If the initial seed is zero, every term is zero. Thus failure of $e_d$ exhibits $0<W_0<\cdots<W_d$, $d+1$ strict steps. Height at most $d$ suffices, without any geometric axioms. 

To obtain a sharp countermodel in dimension $n=d+1$, start with an orthonormal coordinate basis $u_1,\dots,u_n$, use the spans of $u_j+u_{j+1}$ for odd and even $j$ as $X_n,Y_n$, and take the seed line $Z_n=\mathbb K u_1$. Adjacent averages have disjoint supports within each parity class, and each projection of a vector in the first $r$ coordinates stays within the first $r+1$ coordinates. At the endpoint of the current prefix one averaging plane introduces $u_{r+1}$ with nonzero coefficient. Joining the two images and the original prefix therefore gives $W_i=\mathrm{span}(u_1,\ldots,u_{i+1})$. The least dimension of a counterexample is exactly $d+1$ over both fields. The construction also works in an orthogonal sequence in any infinite dimension.

The conclusion is that, for either field, the $d$-th equation fails first at dimension $d+1$. Thus the inclusion of three-variable theories is strict for every adjacent positive dimension. The unrestricted hierarchy is classical; the fixed three-variable version is the more specific result here. For $d\ge2$ fewer variables cannot distinguish the adjacent dimensions. The latter follows by the two-generator free OML structure and realization of the relevant two-generator representations in every dimension $d\ge2$. More explicitly, for arbitrary two projection terms any difference lies in a Boolean sector or the generic two-projection sector; the first is witnessed in dimension one, and the second by two distinct, nonorthogonal lines in dimension two. This explains why the three-variable result, rather than a new unrestricted dimension chain, matters. It furnishes explicit test identities with minimum dimension, but not the field gap examples developed next: their real and complex minima coincide. We make no priority claim for this exact fixed-variable family.

\section{Minimum counterexample dimensions and scalar fields}
Let $m_{\mathbb K}(e)$ be the least positive dimension of a finite countermodel to equation $e$, or $\infty$ if none. Restricting terms to any $n$ variables changes the domain but not the following bounds.
\begin{proposition}
If a finite-dimensional countermodel exists over either field, then both minimal dimensions are finite, and
\[
 m_{\mathbb C}(e)\le m_{\mathbb R}(e)\le 2m_{\mathbb C}(e).
\]
\end{proposition}
\begin{proof}Complexification $U\mapsto U+iU$ embeds the real subspace lattice in the complex one of the same dimension: intersections, sums and orthocomplements are preserved. Conversely each complex subspace of $\mathbb C^d$ can be regarded as a real subspace of $\mathbb R^{2d}$; the real orthogonal complement coincides with the complex orthogonal complement because the subspace is closed under multiplication by $i$. Both maps preserve constants and are injective. Apply them to a minimal countermodel.\end{proof}
The inequality is classical; the interesting additional question is sharpness for a fixed small variable alphabet. Herrmann and Ziegler \cite{HZ} interpret polynomial constraints via projective coordinates, including the real--complex distinction associated with $T^2+I$. The following result from the recent proof record \cite{FRT002} gives exact minimum dimensions by combining such graph arithmetic with a common-image guard in a three-variable decoder. We reproduce the construction and proof to make the dimension accounting explicit.
\subsection{A five-variable source law forcing a complex structure}
For subspaces let $\pi_A(W)=A\wedge(A^\perp\vee W)$, which in finite dimensions is exactly $P_AW$. All graph computations below take place in finite dimensions. We first construct an explicit term $f(x_1,x_2,g_1,g_2,g_3)$ for which the equation $f=0$ has minimum counterexample dimensions $3$ and $6$. The construction of scalar/ring operations by three-coordinate graph arithmetic has classical precedents, discussed in \cite{HZ}; the purpose here is a particularly direct unconditional term with a sharp dimension budget under \emph{all} assignments.

\paragraph{Extraction of genuine coordinate graphs.}
In an arbitrary evaluation set the mutually orthogonal subspaces
\[
 P=x_1,\quad Q=x_2\wedge P^\perp,\quad R=(P\vee Q)^\perp .
\]
For orthogonal $P,V$ and arbitrary subspace $g$, put
\begin{equation}
 \mathcal G(P,V;g)=
 (g\wedge(P\vee V))\wedge
 ((g\wedge P)\vee(g\wedge V))^\perp .
 \label{eq:chart}
\end{equation}
The extracted subspace is contained in $P\oplus V$ and meets both axes in zero, since it is inside $g$ and perpendicular to their respective intersections with $g$. Therefore its two orthogonal coordinate projections restrict to isomorphisms onto their respective images: it is a graph of a linear isomorphism between a subspace of $P$ and a subspace of $V$. This includes a zero-dimensional graph.

Apply \eqref{eq:chart} to form $L_1=\mathcal G(P,Q;g_1)$ and $L_2=\mathcal G(P,R;g_2)$. Put
\begin{align*}
 A&=\pi_P(L_1)\wedge\pi_P(L_2),\\
 I_{AB}&=L_1\wedge(A\vee Q),&
 B&=\pi_Q(I_{AB}),\\
 I_{AC}&=L_2\wedge(A\vee R),&
 C&=\pi_R(I_{AC}).
\end{align*}
Both graph restrictions have domain exactly $A$. The orthogonal axes $A,B,C$ have the same dimension and are identified by the two extracted linear isomorphisms $\iota_B:A\to B$, $\iota_C:A\to C$. We use coordinates $(u,v,w)\in A^3$ to abbreviate the vector $u+\iota_B v+\iota_C w$ in $A\oplus B\oplus C$. The identifications are not assumed to be isometries; all the following algebraic graph additions and intersections require only linear isomorphisms. In these coordinates
\[
 I_{AB}=\{(u,u,0)\},\qquad I_{AC}=\{(u,0,u)\}
 \quad (u\in A).
\]
The terms
\begin{align*}
 D_0&=(I_{AB}\vee C)\wedge(I_{AC}\vee B),\\
 I_{BC}^+&=(D_0\vee A)\wedge(B\vee C),\\
 I_{BC}^-&=(I_{AB}\vee I_{AC})\wedge(B\vee C),\\
 I_{AC}^-&=(I_{AB}\vee I_{BC}^+)\wedge(A\vee C)
\end{align*}
have respectively the coordinate descriptions
\begin{align*}
 D_0&=\{(u,u,u):u\in A\},&
 I_{BC}^+&=\{(0,u,u):u\in A\},\\
 I_{BC}^-&=\{(0,u,-u):u\in A\},&
 I_{AC}^-&=\{(u,0,-u):u\in A\}.
\end{align*}
For the first equality compare the first components in the two summands of the intersection; the second deletes the first coordinate using the whole $A$ axis; the third cancels the first coordinate between two graphs. In the fourth, cancel the middle coordinate between $(u,u,0)$ and $(0,v,v)$, forcing $v=-u$. Thus the signs follow from subspace sums and intersections, not from an assumed unitary identification.

\paragraph{Partial maps and the invariant kernel.}
Define
\[
 G=(g_3\wedge(A\vee B))\wedge(g_3\wedge B)^\perp .
\]
Since $G\wedge B=0$, the projection onto $A$ is injective on $G$, identifying $G$ with the graph of a linear map $T:D_T\to A$ with domain $D_T=\pi_A G\subseteq A$ and second component identified by $\iota_B$. Neither full domain nor injectivity of $T$ is assumed. In coordinates $G=\{(u,Tu,0):u\in D_T\}$.

Now set
\begin{align}
 G_{AC}&=(G\vee I_{BC}^-)\wedge(A\vee C),\label{eq:gac}\\
 G_{BC}^{-T}&=(I_{AB}\vee G_{AC})\wedge(B\vee C),\label{eq:gbc}\\
 C_{AC}&=(G\vee G_{BC}^{-T})\wedge(A\vee C),\label{eq:cac}\\
 f&=\pi_A(C_{AC}\wedge I_{AC}^-).\label{eq:f}
\end{align}
We calculate their actual sets of vectors. In \eqref{eq:gac}, a general summand is $(u,Tu+v,-v)$ with $u\in D_T$ and $v\in A$. Its middle coordinate vanishes exactly at $v=-Tu$. Thus
\[
 G_{AC}=\{(u,0,Tu):u\in D_T\}.
\]
In \eqref{eq:gbc} a general summand is $(v+u,v,Tu)$ with $v\in A,u\in D_T$. The first coordinate vanishes exactly at $v=-u$, yielding
\[
 G_{BC}^{-T}=\{(0,w,-Tw):w\in D_T\}.
\]
For \eqref{eq:cac} a general summand is $(u,Tu+w,-Tw)$ with $u,w\in D_T$; its middle coordinate vanishes precisely if $w=-Tu$ belongs to $D_T$. Thus
\[
 C_{AC}=\{(u,0,T^2u):u\in D_T,\ Tu\in D_T\}.
\]
Intersecting with $I_{AC}^-$ and projecting onto $A$ finally gives
\begin{equation}
 f=\{u\in D_T:Tu\in D_T,\ T^2u=-u\}=:S.
 \label{eq:S}
\end{equation}
The projection $\pi_A$ here produces exactly the displayed subspace, with no closure qualification. This calculation also applies if one or more extracted axes or the domain are zero.

The set $S$ in \eqref{eq:S} is a linear subspace of $A$. For $u\in S$, the vector $v=Tu$ belongs to $D_T$, $Tv=-u$ belongs to $D_T$, and $T^2v=T(-u)=-v$. Hence $T(S)\subseteq S$ and $(T|_S)^2=-I_S$. Over $\mathbb R$, if $S\ne0$ its dimension is even by taking determinants of this last equality (the determinant squared is positive). Over $\mathbb C$ a nonzero such $S$ can have dimension $1$.

\begin{theorem}[Sharp source]\label{thm:source}
The unconditional five-variable equation $e_*:f=0$, with $f$ defined by the finite terms above, satisfies
\[
 m_{\mathbb C}(e_*)=3,\qquad m_{\mathbb R}(e_*)=6 .
\]
\end{theorem}
\begin{proof}
Every failure gives $S\ne0$. Since the three axes are mutually orthogonal and equally dimensional, the ambient dimension is at least $3\dim A\ge3\dim S$. The real even-dimension constraint makes this at least $6$ over $\mathbb R$ and the complex nonzero constraint at least $3$ over $\mathbb C$.

For attainment over $\mathbb C$, take $H=\mathbb C^3$, standard coordinate axes $P,Q,R$, assign $x_1=P,x_2=Q$, and assign $g_1,g_2$ the graphs of the identity coordinate maps between $P$ and $Q$, and $P$ and $R$. They have zero intersections with the two individual axes, so normalization does not change them; $A=P,B=Q,C=R$. Assign $g_3$ the graph of multiplication by $\mathrm i:P\to Q$. The vertical intersection is zero, $D_T=A$ and $S=A\ne0$.

For real attainment replace each coordinate axis by a copy of $\mathbb R^2$, use the same identification graphs and assign $g_3$ the graph of the operator
\[
 T=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Again $S=A\ne0$, and the ambient dimension is $6$. Every assignment describes actual subspaces, not additional relations imposed on universally quantified variables.
\end{proof}
All displayed upper-case symbols in the source equation are recursively defined lattice terms in the stated five input variables. The graph arithmetic proves the equation's evaluation on \emph{arbitrary} inputs; it is not a premise conditional on those inputs constituting a frame.

\subsection{A rank-exact three-variable encoding}
\paragraph{Normalization and adjoint calculus.}
We prove a general dimension-budget theorem for arbitrary finite ortholattice equations. Fix a positive integer $k$ at least the number of source variables (unused positions may be included). The three new variables are $x,g,z$. For any evaluation set
\begin{align*}
 X&=x,& Y&=X^\perp,\\
 \Gamma&=g\wedge((g\wedge X)\vee(g\wedge Y))^\perp,\\
 D&=\pi_X\Gamma,& E&=\pi_Y\Gamma .
\end{align*}
As in \eqref{eq:chart}, $\Gamma$ has zero intersection with the two coordinate axes and lies in $D\oplus E$. It is the graph of a genuine isomorphism $T:D\to E$: the image of each of the axis projections on $\Gamma$ is the corresponding full axis $D$ or $E$, and both restrictions are injective. In particular $\dim D=\dim E$, and this is true without a total-axis or nonzero assumption on the input variables.

For $B\le D$ and $C\le E$ define the terms
\[
 I^+(B)=((\Gamma\wedge(B\vee E))\vee D)\wedge E,\qquad
 I^-(C)=((\Gamma\wedge(C\vee D))\vee E)\wedge D .
\]
A vector $(u,Tu)$ in $\Gamma\cap(B\oplus E)$ is precisely one with $u\in B$. Adding $D$ allows subtraction of the first component, leaving exactly $(0,Tu)$ for such $u$ on the second axis. Similarly the other term restricts the second coordinate to $C$, then deletes it. These facts give
\[
 I^+(B)=T(B),\qquad I^-(C)=T^{-1}(C).
\]
Here $T$ need not be a unitary. Define
\[
 J(C)=D\wedge I^-(E\wedge C^\perp)^\perp,\qquad
 \alpha(B)=J(I^+(B)).
\]
For $v\in D$, orthogonality of $Tv$ to $C$ is exactly orthogonality of $v$ to $T^*(C)$, where the adjoint uses the actual Hilbert inner products on the subspaces $D,E$. Taking complements relative to these axes gives
\[
 T^{-1}(C^{\perp_E})=(T^*(C))^{\perp_D},\qquad
 J(C)=T^*(C),\qquad
 \alpha(B)=T^*T(B).
\]
All operators here are finite-dimensional maps. If $D=E=0$ every displayed image is zero and the formulas still hold.

\paragraph{Shells and common image guard.}
Set
\begin{align*}
 C_0=B_0&=D\wedge z,\\
 C_{i+1}&=C_i\vee\alpha(C_i),&
 B_{i+1}&=C_{i+1}\wedge C_i^\perp
 \quad(0\le i<k-1).
\end{align*}
Each $C_i\le D$, $C_i\le C_{i+1}$ and $C_{i+1}=C_i\oplus B_{i+1}$, so the $B_i$ are mutually orthogonal subspaces of $D$. For $1\le i<k$ define
\[
 \ell_i(F)=\pi_{B_{i-1}}(\alpha(F))\quad(F\le B_i),\qquad
 L_i=\ell_1\circ\cdots\circ\ell_i,\qquad L_0=\mathrm{id}.
\]
The composition is read right to left. On each required domain $\ell_i$ is a subspace image under a linear map, namely $P_{B_{i-1}}T^*T|_{B_i}$. Hence $L_i$ acts by the image under a linear map from $B_i$ to $B_0$.

Define the crucial common image and $k$ decoded inputs
\begin{equation}
 U=\bigwedge_{i=0}^{k-1} L_i(B_i),\qquad
 R_i=U\wedge L_i(B_i\wedge I^-(z\wedge E))
 \quad(0\le i<k).
 \label{eq:guard}
\end{equation}
This is a finite conjunction of ordinary terms. The guard $U\le B_0$ is a subspace of the image of \emph{every} shell. Consequently,
\begin{equation}
 \dim B_i\ \ge\ \dim U\ (0\le i<k),\qquad
 \dim H\ \ge\ \dim D+\dim E\ =\ 2\dim D\ \ge\ 2k\dim U.
 \label{eq:budget}
\end{equation}
For $k=1$ the guard is just $B_0$; zero shells force $U=0$. The condition is not a hypothesis about evaluations, but an automatic inequality for the terms.

\paragraph{Translation and exact minimum.}
For any bounded ortholattice term $s(a_0,\ldots,a_{k-1})$ let $\tau_k(s)$ be obtained recursively by replacing $a_i$ with $R_i$, $0$ with $0$, $1$ with $U$, and each complement of a translated subterm $V$ by $U\wedge V^\perp$. Meets and joins remain the same operations. By induction each translated value lies in $[0,U]$ and equals the ordinary source term evaluated in $\Latt(U)$ at the decoded $R_i$. The case $U=0$ yields the trivial algebra and cannot refute an equation.

\begin{theorem}[Rank-exact compression]\label{thm:compression}
For every finite bounded ortholattice equation $e:s=t$ with at most $k\ge1$ variables, there is an effective unconditional three-variable equation $\tau_k(e):\tau_k(s)=\tau_k(t)$ satisfying
\[
 m_\mathbb K(\tau_k(e))=2k\,m_\mathbb K(e)
 \quad\text{for }\mathbb K=\mathbb R,\mathbb C.
\]
The convention is $2k\cdot\infty=\infty$.
\end{theorem}
\begin{proof}
Suppose an arbitrary finite-dimensional assignment violates the translated equation. As shown above, the decoded assignment is an actual source counterexample in $\Latt(U)$, so $\dim U\ge m_\mathbb K(e)$. Then \eqref{eq:budget} gives $\dim H\ge2k\,m_\mathbb K(e)$. If the source has no finite counterexample, neither does the translation. This proves the lower bound, in particular ruling out small accidental countermodels caused by degeneracies of the coding charts.

For the converse let $V=\mathbb K^m$ carry any source counterexample $A_0,\ldots,A_{k-1}$ with $m=m_\mathbb K(e)<\infty$. Form two orthogonal spaces $X,Y$, each isometric to $V^k$, with blocks $X_i,Y_i$ of dimension $m$ ($0\le i<k$). In these copies of the same coordinate space let $S$ be the truncated forward shift sending block $i$ isometrically to block $i+1$ when $i<k-1$, annihilating the last block. Choose the isomorphism from $X$ to $Y$ with matrix
\[
 T=I+\tfrac12 S,\qquad
 T^{-1}=\sum_{j=0}^{k-1}(-S/2)^j .
\]
Let $W_0=\bigoplus_{i=0}^{k-1} A_i^{(i)}\le X$ where $A_i^{(i)}$ is the copy of $A_i$ in $X_i$. The marked assignment in $H=X\oplus Y$ is
\[
 x=X,\qquad g=\operatorname{graph}(T)\subset X\oplus Y,\qquad
 z=X_0\oplus T(W_0) ,
\]
where $T(W_0)$ is in the \emph{second} axis $Y$. As $T$ is invertible, normalization leaves $g$ unchanged, $D=X$, $E=Y$ and $D\wedge z=X_0$, $z\wedge E=T(W_0)$. In these identifications
\[
 T^*T=I+\tfrac12(S+S^*)+\tfrac14 S^*S .
\]
The only possible new block in $T^*T(X_0\oplus\cdots\oplus X_i)$ outside that prefix is $X_{i+1}$, from the forward coefficient $1/2$ on $X_i$ for $i<k-1$. That coefficient is a scalar multiple of an isometry onto the next whole block; adding the old prefix therefore yields exactly the next prefix. Induction gives $C_i=X_0\oplus\cdots\oplus X_i$ and $B_i=X_i$. Likewise $P_{X_{i-1}}T^*T|_{X_i}$ is $1/2$ times the block identification to $X_{i-1}$, because only the backward shift contributes; this includes the last block. Thus $L_i$ identifies subspaces of $X_i$ with their copies in $X_0$ (the nonzero scalar $2^{-i}$ does not change subspaces), and $L_i(B_i)=X_0$ for every $i$. Hence the guard is exactly $U=X_0$.

Finally $I^-(z\wedge E)=T^{-1}(T(W_0))=W_0$. Thus $B_i\wedge I^-(z\wedge E)=A_i^{(i)}$, and $R_i$ is exactly the copy of the specified source input $A_i$ in $U=X_0$. The translated equation fails there. The constructed ambient dimension is precisely $2km$, establishing equality. For $k=1$ the empty shift is the zero operator and the same proof works with a single block.
\end{proof}

This theorem retains the finite block-shift decoding mechanism of \cite[Sec.~14]{integrated}, but additionally ensures the converse dimension barrier for all evaluations via normalized graph charts and the intersection $\bigwedge_i L_i(B_i)$. It applies to equations whether or not they are modular identities, and only to their finite-dimensional minima; no infinite-dimensional equivalence claim is necessary.

\subsection{A sharp three-variable scalar difference}
Apply Theorem~\ref{thm:compression} with $k=5$ to the explicit source $e_*$ from Theorem~\ref{thm:source}. The resulting single ordinary equation is
\begin{equation}
 \widehat e:\quad \tau_5(f)(x,g,z)=0,
\end{equation}
where all macros are defined by the displayed finite term syntax. The identity contains no premise, no matrix entries, no constant for $\mathrm i$, and no additional parameter. We obtain
\begin{proposition}
The identity $\widehat e$ attains $m_{\mathbb C}(\widehat e)=30$ and $m_{\mathbb R}(\widehat e)=60$. In particular $m_{\mathbb R}(\widehat e)/m_{\mathbb C}(\widehat e)=2$, the maximal possible ratio in the scalar inequality above. For every $k\ge5$, adding $k-5$ shell restrictions in the same translation, with the source term using its first five inputs, gives exact thresholds $6k$ and $12k$; hence equality of the ratio is attainable at arbitrarily large minimum dimensions.
\end{proposition}
This proves attainment of the upper scalar-field ratio. The family variant really constrains the dimension of the three-input valuation, through all $k$ images in the guard, rather than merely padding an existing counterexample.

By embedding finite counterexamples as orthogonal summands, with arbitrary values on the complementary summand, each equation fails in all larger dimensions over the same field. Thus $\widehat e$ is valid over the reals in all dimensions $1$ to $59$, fails from $60$ onward, is valid over the complexes in dimensions $1$ to $29$, and fails from $30$ onward. This determines the exact first failure for this \emph{particular} identity; it makes no assertion that $30$ is the least over every possible three-variable real--complex separator.

The general three-variable syntax is essential for this dimension distinction: the standard two-generator projection-lattice decomposition is a product of Boolean factors and at most one six-element $\mathrm{MO}_2$ factor, so the same five elementary tests determine every two-variable identity over both fields at every dimension at least two. The preceding two-variable discussion explains why three variables are essential. The sharpness here does not result from allowing more variables or from testing quasi-identities under externally imposed relations.

\section{The common infinite-dimensional theory and nonfinite axiomatizability}
The scalar embeddings used for finite-dimensional comparison extend to closed subspaces of any real or complex Hilbert space. Complexification and realification preserve infinite Hilbert dimension (the latter doubles cardinal dimension, without changing an infinite cardinal). Furthermore no dependence on the infinite dimension survives in pure finitary equations. This is already established by the elementary argument in \cite[Sec.~2]{integrated}; it does not depend on any new decision procedure. We recall the argument because it separates the scalar comparison from the difficult effectivity question.
\begin{proposition}
Every infinite-dimensional real and complex Hilbert lattice has the same pure equational theory.
\end{proposition}
\begin{proof}
Suppose a finite-term identity fails in an infinite Hilbert space at a finite family of input projections $P_1,\ldots,P_m$. Choose a vector $v$ on which the two output projections differ. Let $K$ be the closed span of the vectors obtained by applying all finite words in the $P_i$ to $v$, including the empty word. Then $K$ is separable, nonzero, and invariant under every $P_i$, hence reducing. Every term in these projections decomposes on $K\oplus K^\perp$, because the subspace operations preserve such orthogonal decompositions, including closed sums. The restriction to $K$ therefore still refutes the identity. It embeds as a direct summand of every infinite Hilbert space over the same field; extend the valuation by arbitrary subspaces on the complement. This transfers the failure over that field. Applying complexification or realification and the same argument transfers the failure across fields.\end{proof}
The common infinite-dimensional theory is strictly smaller than the common finite-dimensional theory discussed in Section~\ref{s:finite}, as the modular law example in Section~\ref{s:closure} shows. The equality proposition is not an algorithm for computing either theory: it reduces all infinite spaces to one separable model but gives no effective presentation of the witnessing reducing subspace.

The author's recent nonfinite-axiomatization construction \cite[Thm.~9.1]{integrated} supplies a further distinction. More precisely, the result in Part~II of that manuscript (original source indexed at \cite{R19}) claims a computable sequence of three-variable Hilbert-valid identities $(e_h)$ such that for each finite family $\Delta$ valid in an infinite Hilbert lattice, all sufficiently large $h$ have a three-generated modular ortholattice $M_h$ satisfying $\Delta$ and falsifying $e_h$. The countermodel is a generated sublattice of an anisotropic finite-dimensional dot-product space over a finitely generated extension of $\mathbb Q$; it is countable and equality of terms at the distinguished generators is decidable. Thus the conclusion concerns derivability from arbitrary finite valid sets, not a sequence of finite classical Hilbert counterexamples. Its proof combines Pfister-form level bounds for transfer of finitely many valid equations, an algebraic cyclic rotation creating a nonclassical countermodel, and ordinary three-variable graph-decoding terms. This preprint theorem is not reverified in its entirety here. Its consequence for research is that knowing an increasing family of valid equations, even with a terminating test of membership in each finite segment, does not provide a finite basis for the ternary theory. This does not preclude an effective infinite basis.
\section{Infinite-dimensional closure and finite witnesses}\label{s:closure}
Let $K=\ell^2(\mathbb K)$ and $De_j=j^{-1}e_j$. In $K\oplus K$ take
\[
 X=K\oplus0,\quad Y=\{(v,Dv):v\in K\},\quad C=K\oplus\mathbb K h,
 \qquad h=(1/j)_{j\ge1}.
\]
The graph $Y$ is closed. The range of $D$ is dense but excludes $h$; $Y\cap C=0$, $X\vee Y=K\oplus K$ and $X\le C$. Therefore
\[
 X\vee(Y\wedge C)=X\ne C=(X\vee Y)\wedge C .
\]
The failure relies on a genuinely nonclosed sum. The example is also used by Sun \cite[Sec.~1.1]{Sun}. It proves nonmodularity of the class of infinite-dimensional Hilbert lattices and explains why finite-dimensional validity does not transfer by naive approximation.
 
For closed subspaces $U,V$, the Friedrichs cosine is
\[
 c(U,V)=\sup\{|\langle u,v\rangle|:\ u\in U\ominus(U\cap V),\
 v\in V\ominus(U\cap V),\ \|u\|=\|v\|=1\},
\]
with supremum zero if either unit sphere is empty. The sum is closed exactly when $c(U,V)<1$; this phenomenon must be tracked at each join and, after dualization, each meet. A norm bound on input projections alone cannot control lattice operations at a singular intersection.
\subsection{Structured finite witnesses beyond unrestricted closure}
For clarity, an independent finite-witness mechanism in the author's previous work \cite{Core,integrated} applies to a specified finite partition hypergraph $G=(V,E)$. For ordered distinct $v,w$ in a common edge let $K_{v,w}=p_w^\perp\vee(p_w\wedge p_v^\perp)$ and define
\begin{align*}
 D_0&=\bigwedge_{e\in E}\left[\left(\bigvee_{v\in e}p_v\right)\wedge
 \bigwedge_{v\ne w\in e}K_{v,w}\right],\\
 D_{n+1}&=D_n\wedge\bigwedge_{v\in V}\left[(D_n\wedge p_v)\vee(D_n\wedge p_v^\perp)\right].
\end{align*}
The term $K_{v,w}$ is the kernel of the operator $P_vP_w$. Consequently membership in $D_0$ amounts to the partition equations on the given vector: pairwise product annihilation and sum equal to the vector at each edge. The displayed recursion then means that every projection word of length at most $n$ sends the vector into $D_0$. If $0\ne\xi\in D_n$, put $W_j=\mathrm{span}\{P_w\xi:|w|\le j\}$, using the empty word as identity. In $W_{n+1}$ let $Q_v$ project onto $P_v W_n$. Then $Q_v y=P_v y$ for $y\in W_n$ because $P_v y$ is in the new range and $y-P_vy$ is perpendicular to it. All words of length at most $n+1$ applied to $\xi$ are preserved, as are the partition relations on $W_n$. Thus $\xi$ still belongs to $D_n(Q)$ and the counterexample to $D_n=0$ occurs in dimension at most $\sum_{j=0}^{n+1}|V|^j$. No full partition representation on the compressed space is asserted. This particular mechanism uses projection relations on a finite orbit, not the general preservation of lattice operations under compression.

The earlier signed-event result \cite{Rows,integrated} concerns terms $T=\bigwedge_r\bigvee_{i\in r}E_i$ where each event $E_i$ is a finite meet of signed literals. It gives a finite witness of dimension bounded by the number of event occurrences when each bipartite graph of allowed cross-pairings between two nonsingleton within-row connected components has at most one connected component containing an edge. Here allowed means that the paired literal lists do not contain opposite signs of the same variable. The proof balances the row and column sums of prescribed conflicting inner products on each cross graph, then adds a positive graph Laplacian that preserves the required row sums. When there are two independent allowed cross components, the balance can fail. In particular the same graph $D$ used above gives an infinite-only instance of the three-variable term
\[
 T_2=C\wedge X^\perp\wedge((X\wedge C)\vee Y)\wedge(Y^\perp\vee C^\perp).
\]
A finite-dimensional vector in this term is $x+y$ with $x\in X\cap C$ and $y\in Y\cap C$, and is perpendicular to both summands, so is zero. At the infinite-dimensional valuation above, $X\subseteq C$, $X\vee Y=H$, and $Y\cap C=0$, so $(0,h)\ne0$ lies in $T_2$. This demonstrates an actual difference of identities in finite and infinite dimensions and an obstruction from nonclosed sums. The proof of the special row theorem is stronger than the elementary all-node condition below in that it permits nonclosed sums under a graph restriction; it is not a uniform theorem about arbitrary pure syntax.
\subsection{An elementary sufficient condition for finite refutation}
One way to obtain a finite witness is to require exact algebraic decompositions at all evaluations of joins needed to trace a nonzero inner product. The following is a useful sufficient statement, not an unrestricted finite-witness theorem. Versions for special term shapes occur in \cite{integrated}; no novelty claim is made for the elementary all-node argument.
\begin{proposition}\label{p:finitecore}
Suppose $s=t$ fails in a Hilbert lattice. Choose the orientation $s\nleq t$. If every join in the two negation-normal-form expressions for $s$ and $t^\perp$ has closed algebraic sum at the assignment, the equation fails in a finite-dimensional Hilbert lattice over the same field, of dimension at most the total number of their leaf occurrences. In particular, closed join and dual-meet sums at every corresponding original node suffice.
\end{proposition}
\begin{proof}
After possibly interchanging $s$ and $t$, take $v\in s$ and $w\in t^\perp$ with $\langle v,w\rangle\ne0$, which exist since $s\nleq t$. Push orthocomplements of $s$ and $t^\perp$ to the leaves using De Morgan. At each join in these signed expressions the needed sum is closed by hypothesis. Trace membership of $v,w$ down the two finite term trees. At a meet use the same vector in both child spaces; at a join write the vector as an actual sum of two child vectors. The resulting leaf witnesses form a finite family. Let $K$ be their linear span; the two root vectors $v,w$ are already in this span by the chosen decompositions. Hence $\dim K$ is bounded by the total leaf count of the two signed negation-normal-form trees. For each variable $X$, take in $K$ the subspace $X\cap K$. Every positive leaf witness belongs to this subspace, every negative leaf witness is perpendicular to it, and the tree decompositions persist in $K$. Thus $v\in s_K$ and $w\in(t_K)^\perp$. Their nonzero inner product shows $s_K\nleq t_K$.\end{proof}
The statement isolates a qualitative obstruction: an equation holding in every finite dimension but failing in an infinite Hilbert lattice cannot have all of these sums closed at a failing assignment. The FRT-003 supporting record \cite{FRT003} verifies that the stronger demand to inspect dual meets is essential, even if the equation is supplied in negation normal form. For an explicit counterexample, take the dual $T_2^\perp=1$ of the preceding finite-valid law, written with complements only at leaves:
\[
 (C^\perp\vee X)\vee\bigl[((X^\perp\vee C^\perp)\wedge Y^\perp)\vee(Y\wedge C)\bigr]=1.
\]
Every finite-dimensional valuation satisfies it because $T_2=0$ there. Use again the particular infinite-dimensional valuation $X=K\oplus0$, $C=K\oplus\mathbb K h$, $Y=\operatorname{graph}(D)$, $D e_n=e_n/n$ and $h=(1/n)$. Since $C^\perp\subseteq X^\perp$, $X^\perp\vee C^\perp=X^\perp$ with closed algebraic sum. Also $X^\perp\wedge Y^\perp=0$ because the range of $D$ is dense, and $Y\wedge C=0$ because no nonzero multiple of $h$ lies in the range of $D$. The inner join is zero. The remaining join equals the closed orthogonal sum of $X$ and $C^\perp$, namely $K\oplus h^\perp$, a proper subspace of $K\oplus K$. Thus every literal join node of this displayed, negation-normal-form equation has a closed algebraic sum, yet the equation fails. The failure of the original join-only criterion is not merely a syntactic trick: a dual meet must be examined. The construction is obtained directly from the previously published $T_2$ example \cite{Rows,integrated} and is not claimed as another original theorem. Finally the proof of Proposition~\ref{p:finitecore} does not preserve quantitative Friedrichs angle bounds; the new subspaces can have different mutual angles.
The same leaf-space construction also preserves a prescribed amount of output separation. In fact for projections $P,Q$ one has
\[
 \|P-Q\|=\max\{\|(I-Q)P\|,\|(I-P)Q\|\}.
\]
To see this, note that $(P-Q)^2$ leaves the ranges of $P$ and $I-P$ invariant, and its restrictions there have norms equal to the squares of the two indicated norms. If the original projection distance is at least $\delta>0$, choose the direction attaining the maximum and unit vectors $v,w$ as in Proposition~\ref{p:finitecore} with $|\langle v,w\rangle|>\delta-\eta$, for any $0<\eta<\delta$. The finite leaf span retains these unit vectors and their inner product. Hence its output projection distance is greater than $\delta-\eta$ and its dimension is bounded by the same combined leaf count. The witness-tree method underlying this argument is classical (see \cite[Lemma~2.2]{Herrmann2010}, \cite[Lemma~5.16]{HZ}, and the author's earlier Gram witness construction in \cite{integrated}). The question of whether one can preserve input and intermediate numerical angles is separate; the next theorem gives a negative answer in general.
\subsection{A strictly positive angle gap does not transfer to finite dimension}\label{q:angle}
The quantitative problem is whether an arbitrary failed equation with all original binary-node Friedrichs cosines at most $1-\varepsilon$ and output distance at least $\delta>0$ admits a finite-dimensional counterevaluation with all cosines at most $1-\varepsilon/2$ and output distance at least $\delta/2$. Even existence of such a finite witness is false, notwithstanding Proposition~\ref{p:finitecore} and its norm refinement. The following construction is from the supporting proof record \cite{FRT004}. We give its details to show why it is not just an infinite-only identity arising from nonclosed sums.

Recall that the Friedrichs cosine has the same value on a pair and on the pair of orthogonal complements. One proof uses the two-projection decomposition \cite{Halmos,BS}: the reducing signed intersections contribute zero, and on the generic part the two cosine operators are related by the unitary in the polar decomposition of the off-diagonal block of the second projection. Equivalently, with that projection written $\left(\begin{smallmatrix}D&T^*\\T&E\end{smallmatrix}\right)$ relative to the first projection, $T^*T=D-D^2$, $TD=(I-E)T$, and the generic block $T$ is injective with dense range. Hence $D$ and $I-E$ are unitarily equivalent; the squared cosines are their corresponding norms. In particular a condition imposed on joins and dual meets is equivalent to imposing it on their original child pairs.
\begin{theorem}[An angle-preserving finite-witness obstruction]\label{t:gap}
For any $1/\sqrt2\le\alpha<1$, there exists an ordinary finite pure ortholattice equation admitting an infinite-dimensional counterexample in which all binary-node cosines are at most $1/\sqrt2$ and the output projection distance is one, but which holds in every finite-dimensional evaluation whose binary-node cosines are all at most $\alpha$. In particular, for $\varepsilon=1/4$ and any $0<\delta\le1$, the proposed transfer to finite dimension with the relaxed angle-gap and distance bounds fails.
\end{theorem}
\begin{proof}
Set $b^2=(1-\alpha^2)/\alpha^2$, $a^2=1/b^2$, and choose $n$ with $1+nb^2>a^4$. Use $2n+4$ variables $a_0,\ldots,a_{n+1},g,g_B,g_1,\ldots,g_n$ and recursively disjointize the axes by
\[
 V_0=a_0,\qquad V_j=a_j\wedge(V_0\vee\cdots\vee V_{j-1})^\perp.
\]
Put $P=V_0$, $B=V_1$, $X_i=V_{i+1}$. All the axes are mutually orthogonal under any evaluation, without imposing any relations on the variables. For $V\in\{B,X_1,\ldots,X_n\}$ define an ordinary term
\[
 L(h,V)=(h\wedge(P\vee V))\wedge((h\wedge P)\vee(h\wedge V))^\perp .
\]
In finite dimension this term is the graph of an isomorphism between its two projected ranges, since it intersects each coordinate axis trivially. In particular its two raw nodes $h\wedge P$ and $h\wedge V$ occur explicitly.

Use the common-domain restriction of the graphs:
\begin{align*}
 L&=L(g,B),& L_B&=L(g_B,B),& L_i&=L(g_i,X_i),\\
 S&=\pi_P(L)\wedge\pi_P(L_B)\wedge\bigwedge_{i=1}^n\pi_P(L_i),\\
 G&=L\wedge(S\vee B),& F_B&=L_B\wedge(S\vee B),&F_i&=L_i\wedge(S\vee X_i),\\
 R&=\pi_B(G),& S_B&=\pi_B(F_B),&S_i&=\pi_{X_i}(F_i).
\end{align*}
In finite dimension $G,F_B,F_i$ are the graphs of linear bijections $T:S\to R$, $I_B:S\to S_B$, $I_i:S\to S_i$. Define
\begin{align*}
 \Gamma_0&=G\vee\bigvee_{i=1}^n X_i,\\
 H_i&=F_i\vee B\vee\bigvee_{j\ne i}X_j,
 &\Gamma_i&=\Gamma_{i-1}\wedge H_i,\\
 W&=S\vee S_B\vee\bigvee_{i=1}^n S_i,\\
 s_n&=(S_B\wedge R^\perp)\vee
       (\Gamma_n\wedge(\Gamma_n\wedge W)^\perp),&t_n&=0.
\end{align*}
All displayed multiple operations are expanded as finite binary operations; any empty auxiliary join is omitted. The successive meets impose precisely the coordinate graph equations:
\[
 \Gamma_i=\{(u,Tu,I_1u,\ldots,I_i u,x_{i+1},\ldots,x_n):
 u\in S,\ x_j\in X_j\}.
\]
This follows by induction since $H_i$ imposes only the relation between the source coordinate and the $i$-th auxiliary coordinate. We show that in an arbitrary finite-dimensional valuation satisfying the binary angle bound $\alpha$, $s_n=0$. A vector of $F_i$ is orthogonal to $g_i\cap P$ and lies in $g_i$; using the definition of cosine at the raw pair $(g_i,P)$ gives $\|I_i u\|^2\ge b^2\|u\|^2$. Similarly the bound at $(g,B)$ implies $\|Tu\|^2\le a^2\|u\|^2$. These inequalities do not require the charts to be isometries. If $\Gamma_n\nleq W$, choose $0\ne v\in\Gamma_n\ominus(\Gamma_n\cap W)$. Write $v=(u,Tu,I_1u,\ldots,I_nu)$. Projection onto $W$ preserves perpendicularity to the intersection, so
\begin{align*}
 c(\Gamma_n,W)^2
 &\ge \frac{\|P_W v\|^2}{\|v\|^2}\\
 &\ge \frac{\|u\|^2+\sum_i\|I_i u\|^2}
 {\|u\|^2+\sum_i\|I_i u\|^2+\|Tu\|^2}\\
 &\ge \frac{1+nb^2}{1+nb^2+a^2}>\alpha^2.
\end{align*}
This contradicts the bound at the actual term node $\Gamma_n\wedge W$. Thus $\Gamma_n\le W$, which implies $Tu\in S_B$ for all $u\in S$ and $R\subseteq S_B$. Equality follows from $\dim R=\dim S_B=\dim S$. Both summands of $s_n$ vanish; the zero-domain case also gives zero.

For an infinite counterevaluation, take every axis to be a copy of $K=\ell^2(\mathbb K)$ and their orthogonal sum as ambient space. Use identity-isometry graphs for $g_B,g_i$, and for $g$ the graph of the unilateral shift $Ue_j=e_{j+1}$ from $P$ to $B$. Then $S=P$, $S_B=B$, $S_i=X_i$, $R=UK$, $W=H$. Hence $s_n=B\ominus UK$ is a nonzero line, so the projection difference from zero has norm one. We check all binary occurrences: the disjointized axes, the coordinate sums, the domain meets, the graph-normalization meets with coordinate planes and the restrictions to those planes have nested or orthogonal children, except the raw pairs $(h,P),(h,V)$ whose cosine is $1/\sqrt2$ by the isometric graph description. Each inner Sasaki node $(A^\perp,h)$ also has cosine at most $1/\sqrt2$, and the outer Sasaki node has commuting children since the projected ranges are closed. All joins producing $\Gamma_0,H_i,W$ are orthogonal sums. For the iterative meet $\Gamma_{i-1}\wedge H_i$, the complement $H_i^\perp$ is the antigraph on $P\oplus X_i$. Since $\Gamma_{i-1}$ contains $X_i$, projection of an antigraph vector $(u,-u)$ onto $\Gamma_{i-1}^\perp$ has norm at most $\|u\|$, while its norm is $\sqrt2\|u\|$. The two complements meet trivially. The dual cosine equality gives the required bound $1/\sqrt2$. The final nodes have commuting children since $W=H$ and $R\le S_B$. This covers all binary occurrences, with repeated terms having the same evaluations.

Now take $\alpha=7/8$, so $b^2=15/49$, $a^2=49/15$. With $n=32$ the threshold is $529/49>2401/225$. The infinite model has all cosines $\le1/\sqrt2<3/4$ and distance one. Yet every finite evaluation with cosines $\le7/8$ satisfies $s_n=t_n$. This disproves the desired conclusion for $\varepsilon=1/4$, and any specified $\delta\le1$, since the demanded distance $\delta/2$ is positive.\end{proof}
The equation just constructed is not an unconditional finite-valid identity. In finite dimension take $P,X_i$ to be lines, $B$ a plane, and the two graphs into $B$ to use two orthogonal target lines. The graph chart conditions hold and $S_B\wedge R^\perp=S_B\ne0$, but the binary angle at $\Gamma_n\wedge W$ is $\sqrt{(n+1)/(n+2)}$, exceeding $7/8$ for the chosen $n$. Thus the new obstruction is specific to preservation of numerical angles, even when all original and all relevant dual sums are closed. The unconstrained signed-leaf finite-witness result remains valid. This proof does not assert that 68 variables is minimal, and its international novelty is not established. It suggests the narrower research problem of identifying structural restrictions on terms or models which do permit quantitative angle transfer.

\subsection{Infinite-dimensional decision claims and their exact scope}
Harding--Wang Problem~6 \cite{HW} concerns pure equations, while Fritz \cite[Thm.~14, Rem.~16]{Fritz} derives undecidability for quasi-identities, including the fixed separable infinite-dimensional complex model, using Slofstra's group-theoretic result. One must not transport premises into an unconditional lattice identity. The all-OML undecidability preprint \cite{H-word} explicitly excludes the Hilbert problem. The nonfinite-axiomatizability result discussed above is compatible with decidability.

Sun's December 2026 preprint \cite[Thm.~1.1]{Sun} asserts that the pure equational theories of every infinite-dimensional real and complex Hilbert space coincide and are decidable. The equality component follows already from the preceding elementary proposition; it is the claimed decision procedure and complexity that require the further proof audit. For terms represented by occurrence-counted syntax trees it further claims membership in $\exists\mathbb R\cap\mathrm{co}\exists\mathbb R$, hence PSPACE. The core claimed construction assigns bilinear pairing data to pairs of tree nodes, with positive semidefinite support constraints, then realizes these data simultaneously in one separable Hilbert space. The theorem statement is directly verified in the cited source, but the crucial simultaneous realization with fixed variable subspaces across repeated occurrences has not been independently certified here. Its status must be distinguished from the established finite-dimensional results. Even if valid, it does not automatically give polynomial bounds on bit lengths of rational or algebraic witnesses, a complexity bound for DAG-encoded shared subterms measured by DAG size, or a classification of strong Hilbert representations.
\begin{question}[Input representation and certificates]
Determine the complexity of infinite-dimensional pure Hilbert-lattice identities for shared-subterm DAG encodings, and the precise strength and bit complexity of finite certificates for validity and failure. These questions should be addressed independently of the recent syntax-tree claim, or derived with an explicit reduction preserving input length.
\end{question}
\section{Operator information not visible in the pure lattice signature}
The pure lattice signature compares subspaces by the operations of intersection, closed span and complement. It records no operator norm, spectrum or associative product. The following results, drawn from recently checked working proof records and classical operator theory, describe several exact ways in which additional data matters. Complete proofs for the six result groups summarized here and in the representation discussion are supplied in the accompanying proof appendix, Parts I--VI. Results are identified by local theorem numbers within each part. These arguments have not undergone external peer review and do not establish priority. The emphasis is on exact hypotheses and implications, not a new claim that all Hilbert identities can be classified spectrally.
\subsection{Compact perturbations and essential codimension}
The two-projection geometry of Halmos \cite{Halmos}, the Friedrichs-angle criterion \cite{Angles}, and essential codimension in projection-pair Fredholm theory \cite{LN,KL} are the classical background. For compactly related projections the index orientation used here is $e(P,\bar P)=\operatorname{ind}(\bar P|_{\operatorname{ran}P}:\operatorname{ran}P\to\operatorname{ran}\bar P)$, i.e. kernel dimension minus cokernel dimension. In finite dimension this is $\operatorname{rank}P-\operatorname{rank}\bar P$. The input consists of two valuations of arbitrary finite pure ortholattice terms on the same separable infinite-dimensional complex Hilbert space. Corresponding input projections differ compactly. For a binary meet with input projections $P,Q,\bar P,\bar Q$, let $M=P\wedge Q$, $\bar M=\bar P\wedge\bar Q$, let $L=I-PQP$, $\bar L=I-\bar P\bar Q\bar P$, and define
\[
 A_k=\mathbf1_{(0,1/k)}(L),\qquad B_k=\mathbf1_{(0,1/k)}(\bar L),\quad k\ge2.
\]
Unlike ordinary spectra, these windows measure \emph{directions} of small positive angles, excluding exact nullspace. Theorem 2 of \cite[Part I, Thm.~2]{proofappendix} states that $M-\bar M$ is compact exactly if for every $l\ge2$
\[
 \lim_{k\to\infty}\|(I-B_l)A_k\|_{\rm ess}
 =\lim_{k\to\infty}\|(I-A_l)B_k\|_{\rm ess}=0 .
\]
The analogous join criterion comes from replacing inputs by their complements. Thus recursion over syntax decides the structural compactness condition \emph{as a spectral criterion}, not an effective decision procedure on arbitrary operator input. If both sums are closed, the compactness property propagates locally. If exactly one pair has a closed sum, it fails for meet and join.

Theorem 4 of Part I on index transport uses the polar partial isometries $V,\bar V$ of addition operators from the Hilbert direct sum of the two ranges to the ambient space (equivalently the extended operators on $H\oplus H$). Their final spaces are the corresponding closed joins, while their initial spaces are the orthogonal complements of the anti-diagonal intersections inside the domain; assuming the meets are compactly related gives
$e(M,\bar M)=e(P,\bar P)+e(Q,\bar Q)-\operatorname{ind}(\bar VV^*|_{\operatorname{ran}J})$
where $J=P\vee Q$ and the displayed comparison map takes its values in $\operatorname{ran}\bar J$, with $\bar J=\bar P\vee\bar Q$. The comparison map is Fredholm even if $J-\bar J$ is not compact. The sharp realization Theorem 6 of Part I classifies integer quadruples $(a,b,m,j)$ of input and output essential codimensions: with both algebraic sums closed, precisely $m+j=a+b$; with both sums nonclosed, every integer quadruple is realized. The result assumes compactness preservation of all two-variable lattice terms. Its value is a complete local index constraint and exact obstruction to transporting lattice equations through compact perturbations. It neither decides all infinite-dimensional equations nor gives a universal congruence on projection lattices. The standard two-subspace spectral representation and Fredholm theory are not new; the claimed contribution is tail alignment and arbitrary local integer realization. This local result does not prove that arbitrarily prescribed integer data at all nodes of a term tree can be realized simultaneously; that would be a different global transport problem.

\subsection{Marked lattice equivalence and angle measures}
Theorem 1 of \cite[Part II, Thm.~1]{proofappendix} states that every Borel probability measure $\mu$ on $[1,2]$ admits a marked triple with the same eight-element OML $MO_3$, with irreducible common commutant, and a designated angle operator whose simple spectral measure is the pushforward by $g(t)=(1+t^2)^{-1}$. The construction on $K=L^2([1,2],\mu)$ uses the horizontal axis and the graphs of $A=M_t$ and $B=4I+E$, where $E$ projects onto the constant unit vector. Graph orthogonal complement is the graph of the negative inverse. The ranges of values from these three complementary pairs have trivial intersections and are complementary; this keeps the lattice table fixed. The rank-one coupling $E$ with the multiplication operator removes the common reducibility that would plague a naive direct-sum construction. Pure point, absolutely continuous and singular continuous angle types therefore coexist with exactly the same lattice-term table; the marked unitary equivalence class recovers the full probability measure, not merely its measure class. This exhibits inequivalent operator models with the same exact marked OML diagram. It does not imply arbitrary spectral data for all multiple-pair angles simultaneously, and ordinary two-projection classifications remain established prior art.

\subsection{Ultraproduct defect propagation}
Let $\omega$ be a nonprincipal ultrafilter on $\mathbb N$. For sequences of finite-dimensional valuations, the raw coordinatewise node projection $R_v$ need not equal the actual projection $P_v$ in the Hilbert-space ultraproduct. This failure is structural; it does not contradict algebraic \L{}o\'{s}'s theorem for the coordinate \emph{lattice} ultraproduct. At a meet take child projections $A_n,B_n$ and $M_n=A_n\wedge B_n$. At a join take their complements and complementary output, with sign $\sigma_v=-1$. For meets set $\sigma_v=1$. Put
\[
 T_n=A_n B_n A_n-M_n,\quad S_{k,n}=\mathbf 1_{(1-1/k,1)}(T_n).
\]
In \cite[Part III]{proofappendix}, for integers $k\ge2$, the raw intrinsic defect is $D_v=\mathrm{s}\!-\!\lim_k(S_{k,n})_\omega$, equivalently the projection onto the eigenspace at one of the lifted $T_n$. Lemma 1 gives $D_v\ne0$ exactly when the ultralimit of the coordinate Friedrichs cosines equals one. The whole-tree criterion (Part III, Theorem 2) says all nodes agree iff every binary node has a positive ultralimit angle gap. This is stronger than merely comparing final outputs, where errors may cancel.

The rank-profile Theorem 3 of Part III identifies $\dim\operatorname{ran}D_v\ge r$ exactly when each fixed window has coordinate ranks $\ge r$ on an ultrafilter-large set. Infinite defect dimension is continuum. For later nodes, define $E_v=P_v-R_v$, $\widetilde A=A+\sigma_vE_a$, $\widetilde B=B+\sigma_vE_b$, $C=ABA$, $\widetilde C=\widetilde A\widetilde B\widetilde A$. The signed propagation Theorem 4 of Part III gives
\[
 E_v=\sigma_v\left[D_v+
 \mathrm{s}\!-\!\lim_{j\to\infty}\sum_{i=0}^{j-1}
 \widetilde C^i(\widetilde C-C)C^{j-1-i}\right].
\]
The limit is a telescoping difference of powers, so the formula does not silently commute noncommuting factors or interchange coordinate limits with ultraproducts. Its importance is an exact error calculus for arbitrary finite syntax, not a solution of the converse finite-witness construction: it controls a given sequence but does not construct approximants for an arbitrary valuation. The preceding angle-transfer obstruction shows why this stability of a chosen sequence is not an unrestricted constructive approximation theorem.

\subsection{Communication invariants invisible to a marked sublattice}
In \cite[Part V]{proofappendix} form the operator system
\[\mathcal S(\mathbf P)=\mathrm{span}_{\mathbb C}\{P_U:U\text{ a value of a lattice term in the marks}\}.\]
This is not the algebra generated by all associative projection products. For a qubit family let $k$ be the real span dimension of its Bloch directions. Theorem 2 of Part V yields the DSW quantum Lov\'asz number $4,2,1$ and entanglement-assisted zero-error capacity $2,1,0$ in the regimes $k=0$, $k=1,2$ and $k=3$. The DSW framework, including its multiplicative upper bound and entanglement-assisted independent-set characterization, is established in \cite{DSW}. The specific parameter values above are elementary qubit calculations in \cite[Part V, Thm.~2]{proofappendix}: for $k=2$ the orthogonal complement of the operator system is spanned by a traceless self-adjoint unitary, and for $k=1$ it is unitarily equivalent to the off-diagonal matrices. Positivity of the defining extended Lov\'asz matrix bounds its norm by two in both cases; the bound is attained. For $k=3$ the orthogonal complement is zero, and the parameter equals one. For $k=0$ the fixed marginal in the extended positive matrix gives the bound four, attained on a maximally entangled pair. One, two, or four orthogonal unitary encodings attain the respective capacity upper bounds. The capacity here is the entanglement-assisted zero-error \emph{classical} capacity in bits (logarithm base two). Theorem 3 of Part V states their noninvariance under exact marked lattice equivalence: three directions in a single plane versus three independent directions give the identical marked $MO_3$ with all six lines distinct, but operator-system dimensions three and four, hence different capacities. The minimum common Hilbert dimension is two and the minimum mark count there is three. This connects a logical classification failure to quantum communication without pretending that all associative word spans have the same separation. The corresponding question for associative projection-product spans requires distinct invariants.

\subsection{Associative reconstruction and the sharp two-projection threshold}
Part IV of the accompanying proof appendix (FRT018) \cite[Part IV, Thms.~1--2, Cor.~3 and Thms.~4--5]{proofappendix} compares scalar order, matrix order, and generated algebras. For a pair of projections the generic model is described by an interior spectral set $K\subset(0,1)$ and the set $\Gamma$ of scalar characters, expressed as signs of $2P-I$ and $2Q-I$. Scalar order retains $\Gamma$, generic presence unless all four corners mask it, and the upper and lower generic spectral endpoints unless the corresponding same-sign or opposite-sign corners mask them. In finite dimension $|\Gamma|+2|K|\le d$; at $d\le5$ the surviving endpoints and character data determine all interior parameters. In dimension six use the generic parameters $K_A=\{1/4,3/4\}$ (repeat one block) and $K_B=\{1/4,1/2,3/4\}$. They have identical marked scalar order but their generated algebras are respectively $M_2(\mathbb C)^{\oplus2}$ and $M_2(\mathbb C)^{\oplus3}$. Hence the minimum common dimension is six. FRT018 gives an explicit detecting pencil: at an interior parameter $t_0$, put $u_0=2t_0-1$ and $c_0=u_0+i\sqrt{1-u_0^2}$. For $X=2P-I$, $Y=2Q-I$ the squared generic norm of $X+c_0Y$ equals
\[
2+2\bigl(uu_0+\sqrt{1-u^2}\sqrt{1-u_0^2}\bigr),\quad u=2t-1,
\]
and reaches four at exactly $t=t_0$. Thus matrix order through level two detects the full generic spectrum and, together with the recovered characters, is equivalent to marked generated $C^*$-algebra isomorphism for two projections. This is not a universal matrix-level bound.

For three sharp Pauli markers the order embedding $a\mapsto j(a)=(a,a^{\mathsf T})$ from $M_2(\mathbb C)$ into $M_2(\mathbb C)\oplus M_2(\mathbb C)$ preserves every scalar state restriction and the palindromic sequential product on its image. Yet $j(X)j(Y)-i j(Z)=(0,-2iZ)$ generates a central summand upon multiplication by $j(Z)$, so the generated algebra has two simple summands instead of one. A positive matrix of level two becomes the flip in the second component under the transpose, exhibiting matrix-order failure. Scalar measurement histories therefore do not determine the associative orientation in general.

A faithful test state $\omega$ and full complex moments of words recover the norm of every noncommutative polynomial $f$ by $\|f\|=\lim_{n\to\infty}\omega((f^*f)^n)^{1/(2n)}$. Equality of the recovered marked norm profiles is necessary and sufficient for marked $*$-isomorphism. When word Gram ranks stabilize at consecutive degrees $r,r+1$, faithfulness identifies the formal nullspace with algebraic relations; every longer word reduces, and a competing faithful model with the same degree-$(r+1)$ nullspace is marked-isomorphic. If the reference has complex algebra dimension $D$, degree-$2D$ coherent moments suffice. These comparisons do not claim priority for standard two-projection geometry, positivity or moment norm formulae; international novelty remains unassessed.

\section{Further classification and axiomatization problems}
\subsection{Spectral reconstruction and finite-rank sectors}
The marked examples show that even all pure term identities at a marked tuple need not recover its joint spectral distribution. In a noncommutative probability representation, marginal spectral measures are substantially weaker than joint mixed moments. Conversely a full distribution for a faithful cyclic state can be used in a GNS representation, but multiplicities and the ambient representation must still be specified. This leads to the following precise research direction.
\begin{question}[Spectral reconstruction]
For a finite marked family of projections, which additional spectral data of the compressed word operators, beyond the pure lattice-term diagram, suffice for simultaneous unitary classification? Determine the indispensable joint information and representation multiplicities, or show that a proposed bounded family of marginal spectral tests can never suffice.
\end{question}
For a three-generated Hilbert sublattice $L$ of $\Latt(H)$ put \[ K=\overline{\mathrm{span}\bigcup\{U\in L:\dim U<\infty\}}.\] There is an elementary exact reduction: for finite-dimensional $U\in L$ and any generator $a$, the Sasaki image $\pi_a(U)=P_aU$ lies in the same finite-rank family. Thus $K$ is invariant and, by self-adjointness, reducing for every generator and every lattice term. For any $A\in L$, $A\cap K$ is the closed span of the finite-dimensional members of $L$ contained in $A$: project the finite-rank elements onto $A$ by their Sasaki images. Write $\rho_K(A)=A\cap K$, $\rho_R(A)=A\cap K^\perp$. The pair map is faithful. For a marked pair $A,B$ of term values, put $D=(A\vee B)\wedge(A\wedge B)^\perp$. It is zero exactly when $A=B$. The displayed finite-rank trace result implies that the marked equation holds on $K$ but fails on $K^\perp$ exactly when $D\ne0$ and no nonzero finite-rank member of $L$ lies below $D$. Hence such a marked equation exists exactly when the finite-rank family is not order-dense: for the reverse implication take a term for a nonzero $D$ with zero trace and compare it with zero. This is not the same as comparing identities under all substitutions in two component algebras.

In the special case of a nonzero finite-rank marked generator, the residual algebra is at most two-generated. There is then a universal identity valid in $\rho_K(L)$ and not in $\rho_R(L)$ if and only if $\rho_K(L)$ is Boolean and $\rho_R(L)$ is not Boolean. Indeed the finite-rank component is nontrivial. If the residual is Boolean, every identity of the former holds in every Boolean algebra. If the former is non-Boolean, its two noncommuting elements generate a subalgebra with a six-element $MO_2$ quotient, by the two-projection decomposition, so its identities hold in both $2$ and $MO_2$. They consequently hold throughout the at most two-generated residual algebra. In the remaining case distributivity separates the components. When only a finite-rank term value is known, all three generators may survive in the residual algebra; the universal-equational part of the corresponding classification remains open.
\begin{question}[Residual classification]
Classify the possible residual marked sublattices on $K^\perp$ when $L$ has finite-rank elements but none of the marked generators is finite rank. Determine when an identity can fail in the residual sector while holding throughout the finite-rank-generated part.
\end{question}
\section{Comparing the equational regimes}
\label{s:comparison}
\subsection{Four logically different decision tasks}
The diagram below summarizes two sources of difficulty: varying the dimension and allowing additional premises. A decision procedure in a cell does not imply the same for an adjacent cell.
\begin{table}[htbp]
\centering\small
\begin{tabular}{p{.30\linewidth}p{.30\linewidth}p{.26\linewidth}}
\toprule
Model class & Pure identities & Finite premises / satisfiability\\
\midrule
Fixed finite real or complex dimension & Decidable (real closed fields) & Decidable (same translation)\\
All finite real or complex dimensions & Decidable (finite failure bound) & Undecidable in specified unbounded-dimensional satisfiability fragments\\
A type $\mathrm{II}_1$ factor & Common finite-dimensional theory & Do not infer uniform-word decision from Eq\\
All infinite real or complex Hilbert dimensions & One common theory; recent decidability claim requires verification & Established undecidable universal/quasi-identity fragments\\
All OMLs & Three-variable undecidability claimed in recent preprint & Different algebraic class\\
\bottomrule
\end{tabular}
\caption{Scope of established and recent claimed results. See \cite{DHMW,Herrmann,Herrmann2010,HZ,HILL020,HILL070,Fritz,Sun,H-word}. The third column is a family of tasks, not a single interreducibility assertion.}
\end{table}

The complexity of fixed dimension is sensitive to low dimensions and input representation. In dimension one the lattice is Boolean. In dimension two it is an infinite height-two modular ortholattice. The projective space of a two-dimensional vector space is a projective line, not a projective plane; its lattice records complementary ray pairs rather than the incidence configurations used for coordinatization in higher dimensions. Herrmann and Ziegler \cite{HZ} establish NP-completeness for their weak and strong satisfiability problems in fixed dimension two, and a real-algebraic complexity characterization for fixed dimension at least three. Here weak satisfaction means a term can have a nonzero value, whereas strong satisfaction means a term can take the unit value in a nontrivial model. They use frames and relational interpretations of arithmetic to encode polynomial operations, rather than assuming that a finite subspace lattice contains a copy of the scalar field as elements. Herrmann \cite[Thm.~20, Cor.~22]{HILL020} obtains polynomial-time equivalences of refutation problems with real polynomial feasibility for the specified finite-dimensional modular ortholattice classes. One must distinguish the bit-part of the real computational model from a classical integer-bit algorithm and from a bound on rational witnesses. The proof's frame representation carries nontrivial rank conditions; a zero-dimensional frame would not encode arithmetic faithfully.

For the common finite-dimensional theory, a finite counterexample can be compressed to a dimension depending on term length. The absence of an a priori bound on dimension for strong satisfiability is entirely compatible with this fact. Indeed Herrmann, Tsukamoto and Ziegler \cite[Thm.~2]{HILL070} use relational ring interpretations and finite nontrivial group images to prove undecidability in suitable classes of unbounded-dimensional subspace structures. Their construction imposes a system of simultaneous equations; in the modular ortholattice setting conjunctions can be encoded using a single satisfiability equation. This does not provide the same reduction to universal pure identities. The distinction is the difference between searching for a special configuration satisfying all prescribed conditions, and forbidding every configuration at which a term identity fails.

\subsection{Dimension bounds, universal test sets and finite bases}
There are three independent finiteness notions:
\begin{enumerate}
\item A bound on the dimensions needed to detect any failing identity of a specified syntactic length.
\item A universal test set $T$ inside one fixed algebra, i.e. testing every term-valued identity on each finite tuple from the same $T$ detects all failures.
\item A finite equational axiom basis for the entire theory of a class.
\end{enumerate}
Knowing (1) does not give (2). In fact Herrmann \cite[Thm.~1]{HILL092} proves that an infinite modular ortholattice of finite lattice dimension admits no finite universal test set. In the irreducible case, projective frames give terms whose failure requires an increasingly rich set of distinct input values; a finite set $T$ eventually cannot supply the required pattern. In the general finite-dimensional case direct decompositions and dimension profiles reduce to these frame constraints. Thus even a decidable fixed finite-dimensional Hilbert lattice cannot be replaced by a finite universal sample of its elements.

There is also a positive result, which should not appear in a list of conjectures as still unsolved. Herrmann \cite[Thm.~2]{HILL092} proves that the projection lattices of every type $\mathrm{II}_1$ factor, and von Neumann's algebraic continuous geometry, admit countable universal test sets. These sets arise by embedding a directed union of dyadic finite-dimensional lattices over the field of real algebraic numbers, with normalized dimensions having powers of two in the denominator. The proof combines matrix-ring direct limits, the presence of an approximately finite subfactor, and the affiliated regular ring with the same projections. The embedding provides witnesses to failures of the common modular theory. It is not a finite test set, and it does not give a countable effective universal test set for the full nonmodular $\Latt(\ell^2)$.

The fixed-three-variable dimension spectrum in the earlier section refines (1) and the classical hierarchy but does not prove (3). The nonfinite-basis preprint theorem discussed there concerns (3), with countermodels in anisotropic nonclassical spaces. These are three independent contributions, and their distinction makes clear how they fit with Dunn--Hagge--Moss--Wang and Herrmann.

\begin{question}[Constructive universal testing in infinite dimension]
Does there exist an explicitly presented countable set $T\subseteq\Latt(\ell^2)$ with a specified effective representation of its projections such that all pure identities can be tested on tuples from $T$ and all relevant equalities and inequalities of term values admit a uniform effective procedure? Separate bare existence from effective testing.
\end{question}
Bare countable existence is immediate: there are countably many identities, choose a tuple refuting each failing one and take their union. The nontrivial content is the effective representation and evaluation. Thus the question is not about the cardinality of a test set alone. Even a decision procedure for the common infinite theory would not automatically produce such explicit closed-subspace realizations unless witnesses could be constructed. This distinction avoids rephrasing an unknown problem as a trivial countability theorem.

\subsection{Named Hilbert-valid equation families and their comparison}
Megill and Pavi\v{c}i\'{c} \cite{MP,HILL004,HILL008} study families of generalized orthoarguesian and state-related laws. The underlying geometric idea of orthoarguesian laws is a system of incidence relations among subspaces and vectors. For example, represent subspaces as closed spans instead of arbitrary subsets and apply the equality properties of vector addition, then translate inclusions back into lattice terms. A naive use of the modular law is not valid in infinite-dimensional Hilbert lattices. Their Hilbert proofs exploit the special orthogonality and closure hypotheses of the particular equations, and their finite lattice calculations show that distinct familiar families are not interchangeable.

\begin{proposition}[A geometric three-orthoarguesian formulation]
For any closed subspaces $a,b,c,d$ of a Hilbert space with $a\perp b$ and $c\perp d$,
\[
 (a\vee b)\wedge(c\vee d)
 \le a\vee\bigl[b\wedge\{c\vee((a\vee d)\wedge(b\vee c))\}\bigr].
\]
\end{proposition}
\begin{proof}
Let $z$ belong to the left side. Orthogonality gives actual decompositions $z=x+y=u+v$ with $x\in a$, $y\in b$, $u\in c$, $v\in d$. Hence $y-u=v-x$ belongs simultaneously to $a\vee d$ and $b\vee c$. Consequently $y\in b\wedge[c\vee((a\vee d)\wedge(b\vee c))]$ and $z=x+y$ belongs to the right side. All uses of a closed span are in the direction of inclusion of an algebraic sum; exact decomposition is used only for orthogonal pairs.
\end{proof}
This is the four-variable conditional form of 3OA given in \cite[Eq.~7.5]{MP}. The orthogonality hypotheses can be eliminated inside OML to obtain the customary equational formulations; the above proof is an elementary verification of this particular geometric instance. In the same source, Theorem~7.3 identifies an apparently more complex five-variable Mayet equation with 3OA itself, by taking three substitution instances of the four-variable form and conjoining the right sides using Foulis--Holland. Thus proving the larger formula is not necessarily an increase in equational strength. The comparison of the full EA family with the whole nOA family was explicitly left open in that article; we do not assert here that this question has remained unresolved.

\begin{proposition}[Balanced state equations]
Let $L$ be an OML with a strong set of states. Suppose $t_1,\ldots,t_m$ and $u_1,\ldots,u_m$ are finite joins of mutually orthogonal elements within each join (a singleton is permitted), and that the multiset of variables on the left and on the right agree, counting repetitions. Then
\[
 \bigwedge_{i=1}^m t_i=\bigwedge_{j=1}^m u_j.
\]
\end{proposition}
\begin{proof}
Put $x=\bigwedge_i t_i$. If $x\not\le u_j$ for some $j$, strength of the state family gives a state $m_0$ with $m_0(x)=1$ and $m_0(u_j)<1$. Each $m_0(t_i)=1$ by monotonicity, so the total sum of left-hand values is $m$. Orthogonality makes that sum the sum of all individual variable values with multiplicity. By the balance assumption, the total of right-hand values is also $m$. Since each is at most one, all $m_0(u_i)=1$, contradiction. Hence $x\le u_j$ for all $j$. Interchanging the sides proves equality. No assumption that arbitrary states take value one at the meet of value-one elements was used.
\end{proof}
This proves the underlying balanced-pattern validity used in Mayet--Godowski equations; see \cite[Def.~III.3, Thms.~III.4--III.6]{HILL004}. The strict inclusion of the full MGE variety in the intersection of all Godowski-law varieties is an established result there, not an unsolved comparison. The authors' finite-diagram algorithms distinguish checking a finite initial segment of n-Go laws from proving the whole infinite family. The latter is the correct target for a strict variety separation. Related Hilbert-space-valued state equations employ a vector-valued additive map on orthogonal sums with orthogonal images; a scalar additive state is weaker. Their geometric proofs and the state-balance mechanism are distinct sources of laws.

Mayet's chapter \cite{Mayet} gives a systematic account of these geometric and state-based distinctions. The state-related families encode consequences of strong sets of states and additive inequalities. They are useful because a finite incidence diagram can be tested for a state without constructing general linear operators. However a feasible state polytope does not supply a common representable projection valuation, and a violated state equation may obstruct an embedding only when the requisite state property is inherited by the embedded sublattice. Conversely in a Hilbert lattice one can construct strong states directly, as proved in Section~\ref{s:state}. An algorithm testing state feasibility can therefore furnish necessary conditions without being complete for strong representability.

For an exact formulation fix an enumerated family $\Sigma$ of identities already proved valid in every Hilbert lattice, such as a specified version of an orthoarguesian hierarchy together with an explicitly indexed state-equation family. Let
\[
 \mathcal V_\Sigma=\{L\in \mathbf{OML}:L\models\Sigma\},\qquad
 \mathcal V_H=\operatorname{HSP}\{\Latt(H):H\text{ infinite classical Hilbert}\}.
\]
Since all $\Sigma$ are Hilbert-valid, $\mathcal V_H\subseteq\mathcal V_\Sigma$. To prove equality one needs a derivation of every Hilbert identity from the specified full family; to prove strictness one needs a model satisfying the whole family and refuting at least one Hilbert-valid identity. A succession of finite countermodels defeating increasing finite fragments is not enough: their failing identities may change with the fragment. If the same identity fails in every member of a suitable sequence and each fixed family axiom eventually holds, an algebraic ultraproduct can combine these data. This yields a precise separation mechanism, with the fixed-witness requirement made explicit.

\begin{proposition}
Let $\Sigma=\{\sigma_1,\sigma_2,\ldots\}$ consist of Hilbert-valid identities. If there is a fixed Hilbert-valid identity $e$ and OMLs $L_n$ satisfying $\sigma_1,\ldots,\sigma_n$ and refuting $e$ for every $n$, then $\mathcal V_\Sigma\neq\mathcal V_H$.
\end{proposition}
\begin{proof}
Choose a nonprincipal ultrafilter on the naturals. For any $i$, $L_n\models\sigma_i$ for all sufficiently large $n$, hence the algebraic ultraproduct satisfies $\sigma_i$ by \L{}o\'{s}'s theorem. The negated universal equation $\neg e$ holds in every component, so it holds in the ultraproduct. This algebra lies in $\mathcal V_\Sigma$ and not in $\mathcal V_H$.
\end{proof}
The proof uses an algebraic ultraproduct of lattices, not a Hilbert-space ultraproduct. The latter may change intersections because of vanishing angles. The distinction connects directly to the defect propagation theorem already stated. As a proposed research programme, the fixed-witness separation criterion is meaningful only if such a fixed Hilbert-valid identity is actually supplied and the countermodels are shown to satisfy every requested initial segment. It does not by itself prove incompleteness of any named axiom family.

\begin{question}[Axiom-family completeness]
For specified orthoarguesian and Hilbert-valid state-related equation families, determine whether their full union axiomatizes the pure theory of Hilbert lattices over OML. A negative answer requires an OML satisfying every identity in the stipulated union and refuting a Hilbert identity; an affirmative answer requires a uniform deduction theorem, not just finite tests of initial segments.
\end{question}
This problem is different from the finite-basis question already addressed in \cite{integrated}. It also differs from the universal compatibility condition studied in the free OML problem. A finite counterexample that violates one additional Hilbert law may illuminate strict separation between families but does not settle the proposed full basis.

\section{Closed ranges, spectral limits and approximation}
\subsection{Analytic mechanisms behind exact joins and meets}
For closed subspaces $U,V$, the addition operator $T:U\oplus V\to H$, $T(u,v)=u+v$, has range equal to the algebraic sum $U+V$. Its kernel is the anti-diagonal of $U\cap V$. The range is closed if and only if there is a $c>0$ such that $\|Tz\|\ge c\|z\|$ on the kernel's orthogonal complement. Indeed inverse boundedness on the range gives one implication, and the lower bound turns a convergent sequence $Tz_n$ into a Cauchy sequence of representative preimages for the other. A closed-range assumption is therefore an analytic nondegeneracy condition, not a consequence of the lattice order alone.

Douglas's theorem \cite[Thm.~1]{HILL080} states that range inclusion for bounded operators $A,B$ is equivalent to operator majorization $AA^*\le \lambda^2 BB^*$ for some finite $\lambda$ and to factorization $A=BC$ with bounded $C$. The proof takes orthogonal preimages to construct the reduced solution and extends the map $B^*x\mapsto A^*x$ boundedly under majorization. Replacing \emph{actual} ranges by closed ranges would invalidate that factorization criterion. Fillmore and Williams \cite[Thms.~2.6--2.7]{HILL081} show that operator ranges in separable Hilbert spaces admit striking but conditional decompositions as algebraic sums or intersections of sums of closed subspaces. Both clarify the difference between exact vector decomposability and membership of a closed span.

Anderson and Schreiber \cite{HILL061} give a formula involving the generalized inverse of $P+Q$ for the projection onto the intersection when the relevant range is closed. This is not a finite pure ortholattice term in $P,Q$ using operator inversion; without closedness the bounded pseudoinverse may fail to exist. Klaja \cite{HILL050} relates the numerical range and spectrum of a product of two orthogonal projections to their geometric angle data. Knyazev, Jujunashvili and Argentati \cite{Angles} develop the infinite-dimensional angle spectrum systematically, including complements and gap metrics. Their work explains how the continuously varying angle operator of a generic pair can coexist with a fixed finite marked lattice diagram.

\subsection{Alternating projections and the endpoint obstruction}
The basic strong convergence theorem for alternating projections states that for every vector $x$,
\[
 (P_UP_V)^n x\longrightarrow P_{U\cap V}x .
\]
On a generic two-projection block the iteration is governed by powers of a positive contraction whose spectrum may approach one without containing an eigenvector at one. If there is a strict spectral gap away from one on the residual sector, the convergence has a uniform geometric bound. In general, arbitrarily slow convergence can occur. Badea, Grivaux and M\"{u}ller \cite{HILL037} and Badea and Seifert \cite{HILL038} develop the dichotomy between exponential convergence under closedness/angle conditions and arbitrarily slow convergence, for multiple subspaces and Ritt-operator methods under their stated hypotheses. Mesland and Rennie \cite{HILL039} extend angle and alternating-projection analysis to Hilbert $C^*$-modules, where orthogonal complementability itself needs care. None of these results makes the strong limit a finite lattice term or proves a dimension-independent finite exact witness.

There is a particularly transparent obstruction. Take $U_n=\operatorname{span}(e_1)$ and $V_n=\operatorname{span}(e_1+n^{-1}e_2)$ in a fixed two-dimensional Hilbert space. Their projections converge in norm to the same projection $P$. Each meet is zero, but their limiting meet is $P$. Each join is full, but their limiting join is $P$. Thus even compact perturbations and norm convergence of the generators do not ensure termwise continuity. The example also shows how a projection norm gap in a final identity differs from a gap at all of its intermediate nodes. The stronger angle-gap counterexample supplied earlier shows that controlling positive gaps at every syntactic node of one infinite-dimensional witness still does not guarantee the existence of a finite-dimensional exact witness with those gaps; local stability cannot replace global simultaneous realization.

\subsection{Metric ultraproducts and algebraic ultraproducts}
The continuous model theory of Hilbert spaces with bounded operators supplies sophisticated approximation tools. Hirvonen and Hyttinen \cite{HILL079} use suitable finite approximants for a unitary operator with a cyclic vector and recover an isometric representation of $L^2$ of a spectral measure from an ultraproduct. Their construction is not generally an elementary embedding of all operator structures. Berenstein, Cuervo Ovalle and Goldbring \cite[Thm.~3.10]{HILL082} characterize elementary equivalence of Hilbert spaces expanded by a bounded normal operator through the operator spectrum and isolated eigenspace multiplicities (finite counts or infinite). In the separable case this is equivalent to approximate unitary equivalence. The proof identifies approximate eigenvalues and near orthogonal families by existential formulas and uses approximation of the isolated spectral projections. Their Theorem~3.13 describes spectral data under ultralimits. This is a continuous language containing an operator, not the discrete language of all exact closed-subspace operations.

The mismatch with a lattice ultraproduct is readily seen in the preceding converging-lines example. Coordinatewise $U_n\cap V_n=0$ for all $n$, so the algebraic lattice ultraproduct has meet zero. In the metric Hilbert ultraproduct, the associated projections are both $P$, giving a nonzero meet. The map from coordinate projections to metric ultraproduct projections can therefore fail to preserve meets even when all factors are the same finite-dimensional Hilbert lattice. Algebraic \L{}o\'{s} transfer for pure equations remains correct on the algebraic ultraproduct; the obstruction is that its natural projection map need not preserve the entire lattice signature.

This is the context for the exact spectral-defect calculus presented earlier. It distinguishes an intrinsic near-one spectral defect at a given raw coordinatewise node from propagated defects at descendants. Characterizing these errors in a \emph{given} approximation sequence is not the same as constructing a sequence with no errors for an arbitrary infinite-dimensional term valuation. A positive approximation theorem must address the latter existence issue.

\section{Strong and weak representation: exact diagram obligations}
\label{s:representations}
\subsection{Three notions and their common fixed-dimensional test}
Let $A$ be a finite OML and $B$ a finite OMP. A strong embedding of $A$ into $\Latt(H)$ is an injective map preserving $0,1,\perp,\wedge,\vee$. A weak representation of an OMP may require only preserving orthogonal sums and complementation; depending on the problem, it need not reflect order or be injective. A ray representation may additionally constrain every marked atom to dimension one. These notions are not interchangeable.

A fixed-dimensional strong embedding is characterized by a finite first-order real algebraic formula in the entries of projection matrices. It includes self-adjoint idempotent constraints, all pairwise meet and join equalities, complement and constant constraints, and inequations distinguishing every distinct element of the given operation table. Weak representability can omit the nonorthogonal meet and join constraints, and ray representability adds rank-one conditions. Every strong embedding gives a weak representation, but the converse fails if the weak map identifies elements. If the ambient space is finite-dimensional, a nonmodular OML cannot be strongly embedded because modularity is an identity valid in the ambient lattice and hence in its sublattices. This necessary condition holds independently of any recent conjecture about its sufficiency.

For general infinite-dimensional strong embedding, even an injective assignment of the right projection ranks and pairwise orthogonal sums is insufficient. The original join equality between two noncommuting elements is a closed-span condition and the meet equality an exact intersection condition. In particular one may have no legal witness that realizes all equations at once, despite the existence of separate witnesses for individual constraints.

\subsection{Recent preprints: explicit version and scope}
The author's early December preprint \cite[Thm.~1.1]{HILL072} claims non-recursive-enumerability and consequent undecidability of positive strong Hilbert recognition for finite height-four OML operation tables in a specified class. Its proof uses group words, high-girth parity contexts and exact join perturbations. It is not a theorem of lightface analytic completeness in that exact version. The later comprehensive P7 manuscript \cite[Thms.~2.3,6.1]{P7}, version 0.3, develops coherent Gram-row and coordinate-budget criteria and claims $\Sigma^1_1$-completeness for a prescribed height-four class. The two versions have different theorem statements. The analytic-completeness claim requires independent checking of the full coding and promise conditions; it is not presented here as a classical externally certified theorem.

Sun's preprint \cite{SunEmbed} claims height-three strong and weak representation undecidability results of different complexity and input scope. The difference of height is substantive: the earlier higher-height claim does not settle a restricted-height problem, and a restricted-height arithmetical classification does not automatically establish the broader analytic classification. The exact promised class, preservation requirements and quantification over fields and dimensions must be compared. Similarly, the recent claim on free-word undecidability for general OMLs \cite{H-word} is a claim about all OML evaluations; it does not follow that the same identity is refutable in a Hilbert lattice.

The moving-polynomial preprint \cite{HILL073} studies the free OML question through universally compatible terms and centralizer-generated varieties. Its revision-v4 Theorem~9.1 proves constancy in a variety generated by external $MO_2$ centralizers; Theorem~10.1 relates equality with all OMLs to injectivity of a natural three-generator map. The latter property would suffice for a negative solution of the original uncountable-Boolean-subalgebra question; it is not assumed to be equivalent to that entire problem. The pure Hilbert lattice case admits an external diagonal doubling, as described above, but the arbitrary-OML doubling is not supplied by an operator construction. This is another reason Hilbert lattice representation problems and Problem~4 on free OML cannot be identified.

\begin{question}[Uniform exact approximation of embeddings]
Starting from the coherent Gram-row and single coordinate-budget equivalence claimed in \cite[Thm.~2.3]{P7}, develop an effective construction or verification procedure for exact strong representations of finite OML diagrams. Determine when finite moment approximants admit a common coherent choice with uniform non-identification and exact closed-sum persistence. The task is not to restate the existing criterion; quantify the finite-input conditions, effective budget and actual realization algorithm separately for fixed finite height and varying height. The preprint equivalence is not itself independently certified here.
\end{question}
The P7 manuscript \cite[Thm.~6.1]{P7} claims lightface $\Sigma^1_1$-completeness on finite simple nonmodular height-four OMLs with four-member maximal orthogonal sets of atoms and a state taking the value $1/4$ on every atom. The height-three case is not a consequence. Sun \cite[Thms.~1.2--1.3]{SunEmbed} claims $\Pi^0_1$-complete strong embeddability on a decidable class of finite simple nonmodular height-three OMLs, and $\Pi^0_1$-complete weak embeddability (and model existence) on another decidable class of height-three OMLs. The weak problem in some finite dimension is claimed $\Sigma^0_1$-complete. These are preprint claims, not independent certification.
\begin{question}[Dimension complexity of representations]
For finite OMLs admitting strong finite-dimensional real or complex Hilbert embeddings, characterize the exact least dimension, and seek sharp structural or asymptotic bounds in the size of the operation table. A separate question asks for explicit structural classifications of unrestricted-dimensional strong embeddings at prescribed finite height.
\end{question}
Sun also claims in Proposition~3.3 of \cite{SunEmbed} that finite-dimensional strong embeddability of a finite OML is equivalent to modularity. If that statement is validated, a computable dimension bound in size follows immediately by enumerating the finitely many tables up to a size bound, deciding modularity, and then searching dimensions of the positive cases using real algebraic decision. Thus mere computability is not the intended novelty of the dimension question; exact and useful quantitative structure is. Even a decidability theorem for pure infinite-dimensional identities would not alone decide the unrestricted-dimensional embedding question: finite operation-table embeddings include many premises and simultaneous non-identification requirements. An effective procedure must demonstrably preserve all entries of the table.

A separate result (FRT023), proved in the accompanying proof appendix \cite[Part VI, Thms.~2.3 and 3.3]{proofappendix}, gives the exact all-matrix-state distinction for finite nontrivial OMPs, not full OML embeddings. Write $P$ for a sharp representation preserving orthosums and reflecting order, $E$ for an effect-valued assignment preserving orthosums and separating labels, and $M_\infty$ (respectively $M_{\rm fin}$) for a faithful unital complete-order realization of the canonical event span determined by all normalized matrix states on an arbitrary (respectively one finite-dimensional) complex Hilbert carrier. The theorem states
\[
P\Longrightarrow E\Longleftrightarrow M_\infty,\qquad
M_{\rm fin}\Longleftrightarrow(E\text{ and the scalar-state polytope is a simplex}).
\]
The minimum finite carrier dimension in the latter case equals the number of simplex vertices. The finite-level criterion invokes the established Fritz--Netzer--Thom theorem \cite[Thm.~4.7]{FNT} on minimal operator systems over polyhedral cones; it is not a new general operator-system theorem. The explicit 66-element OMP example, whose atoms are indexed by $j\in\{-16,\ldots,-1,1,\ldots,16\}$ and whose 31 Boolean triples are specified in Part VI, formula (3.1), has all size-$d$ states parameterized by $E_{a_j}=I_d/3+jT$ and their complements $2I_d/3-jT$, with $-I_d/48\le T\le I_d/48$ and fixed zero and unit. It has $E$ and $M_{\rm fin}$ with least finite complete-order carrier dimension two but no unital sharp Hilbert representation at all, even without injectivity. The paper resolves these implication predicates, not arbitrary strong Hilbert lattice embeddings or the additional local-extension problem for all matrix states. The complete proofs and exact finite-diagram certificate are supplied in Part VI and its associated reproducibility script. Original novelty is not asserted.

The challenge is not to state another condition that is merely the existence of a Hilbert representation in different notation. A useful criterion must either give a constructive realization mechanism or a verifiable obstruction, with a precise complexity bound if effective. The known finite-dimensional algebraic test provides the baseline; state feasibility, orthogonality graph realization and moment feasibility each supply necessary but generally weaker constraints.

\section{States on Hilbert lattices}
\label{s:state}
A state on the projection lattice is a function $s:\mathcal P(H)\to[0,1]$ with $s(I)=1$, additive on orthogonal pairs; a normal state is countably additive on orthogonal sequences (for separable Hilbert spaces). The distinction is important in infinite dimension: finite additivity permits states with no density-operator representation. A state on the concrete Hilbert lattice and a state on an abstract finite OML table answer different questions. In a separable infinite-dimensional Hilbert space singular finitely additive states can arise by composing a state on the Calkin algebra with the quotient map; such a state vanishes on every finite-rank projection.

\begin{theorem}[Gleason, 1957]
For separable real or complex Hilbert spaces of dimension at least three, every probability measure on the closed-subspace lattice, countably additive on orthogonal closed subspaces, is of the form
\[
 s(U)=\operatorname{Tr}(\rho P_U)
\]
with a positive trace-one operator $\rho$.
\end{theorem}
The classical proof is not a mere consequence of algebraic compatibility. On the unit sphere it studies nonnegative frame functions whose sums on orthonormal bases are constant. Gleason \cite{HILL043} derives the quadratic-form representation from conditions linking different orthonormal bases, and the measure extends by orthogonal decompositions. Cooke, Keane and Moran \cite{HILL046} present an elementary real three-dimensional proof, clarifying how bounded frame functions are controlled by geometric propagation. The restriction to dimension at least three cannot be omitted. For a real or complex two-dimensional Hilbert lattice choose one ray from each complementary pair, assign it value one and the other value zero. This defines a two-valued finitely and countably additive measure in that dimension, which cannot have the usual continuous quadratic form. In higher dimensions, Kochen--Specker finite configurations make such two-valued assignments impossible in the full lattice. The 18-vector construction in dimension four of Cabello, Estebaranz and Garc\'{i}a-Alcaine \cite{HILL044} uses parity of orthogonality contexts: each basis must contain exactly one value-one ray while summing over the nine contexts counts every ray twice, an impossibility.

\begin{proposition}
In $\Latt(H)$ the family of vector states is order-determining, and it satisfies the stronger property: for $U\not\subseteq V$, a vector state takes value one at $U$ and value strictly less than one at $V$.
\end{proposition}
\begin{proof}
Choose a unit vector $v\in U$ not contained in $V$. The vector state $s_v(W)=\|P_Wv\|^2$ takes value one on $U$. Since the orthogonal component of $v$ outside $V$ is nonzero, it takes value strictly less than one on $V$. This proves both assertions.
\end{proof}
A finite sublattice of $\Latt(H)$ inherits a strong set of states by restriction. The converse is not automatic. In an abstract OML, state constraints can be inconsistent or have many solutions without a family of operators realizing all nonorthogonal meets. The equations studied by Megill and Pavi\v{c}i\'{c} \cite{HILL004,HILL008} partly exploit the existence of strong state families. Mayet's state-defined equational classes \cite[Thms.~1,3]{HILL075} show how compactness and carefully chosen closed sets of allowed state values can yield varieties and continuum-many distinct identity classes. The existence of a normalized state is far weaker than the existence of all vector states of a faithful representation. Symmetric difference identities related to two-valued states, such as those of Matou\v{s}ek and Pt\'{a}k \cite{HILL012}, must therefore be interpreted at the correct algebraic level.

A finite collection of Hilbert projections can also constrain a state through its diagonal entries in a chosen orthonormal basis. Kadison's two papers \cite{HILL053,HILL059} identify exact conditions for a sequence in $[0,1]$ to be the diagonal of a projection, with a finite integer trace condition and in the infinite discrete case a dichotomy involving sums over small and large diagonal entries. Bownik and Jasper \cite{HILL060} extend this type of problem to self-adjoint operators with finite spectrum. The proofs combine dimension/counting constraints with operator construction. The diagonal sequence of a projection is not itself a lattice invariant: changing basis changes the diagonal, and a projection's trace in a type $\mathrm{II}_1$ factor has different semantics from the unnormalized rank in a finite-dimensional matrix algebra. Nonetheless, these problems are valuable models for identifying the numerical content that extra marked operators add to lattice data.

\section{Born probabilities and contextual structure}
For a unit vector $\psi$ and a ray $p=\mathbb K u$ with $\|u\|=1$, the probability of the corresponding sharp event is $|\langle u,\psi\rangle|^2$. Transition probabilities between two rays are not fixed by the abstract order on the finite sublattice they generate. In a two-dimensional Hilbert space, any two distinct nonorthogonal rays generate the same six-element OML irrespective of the nonzero angle between them. The geometry of compatibility is therefore distinct from the numerical values of probabilities.

Contextuality asks whether assignments on classical measurement contexts can be combined consistently. A finite orthogonality graph $G$ records only selected orthogonality relations among rays or higher-rank projections. Its independent-set and fractional-colouring polytopes are classical constraints; a Hilbert representation provides additional geometry. Cabello, Severini and Winter \cite{HILL054} compare classical and quantum bounds via independence and Lov\'{a}sz theta. Cabello, Kleinmann and Budroni \cite{HILL057} characterize state-independent contextuality through a positive weighted combination of projections and an independent-set inequality. The specific model, ranks, weights and normalization matter: there are graphs with ray realizations that are not state-independent contextual examples. Xu, Chen and G\"{u}hne \cite{HILL042} resolve a Peres contextuality conjecture using a carefully analysed configuration. Such finite proofs are not proofs of consistency or inconsistency for arbitrary lattice diagrams, since the latter impose prescribed meets and joins beyond pairwise orthogonality. Brunet \cite{HILL036} instead develops the impossibility of certain a priori knowledge assignments using projective geometry; this recovers geometric information not encoded by a merely Boolean event labelling.

For arbitrary affiliated observables $X_1,\ldots,X_n$ in a von Neumann algebra, the spectral projections generate an additional lattice of propositions. Ozawa \cite[Thm.~5.2]{HILL101} distinguishes simultaneous determinateness in a density state $\rho$ from simultaneous measurability. The following are equivalent under the stated hypotheses: the commutator projection of the spectral projections has probability one, the family admits a joint distribution with the appropriate meet-event marginals, and the associated cyclic sector is a commuting sector. The proof uses the identity
\[
 \|P\sqrt\rho-\sqrt\rho\|_{HS}^2=1-\operatorname{Tr}(P\rho)
\]
for a projection $P$, followed by the normal abelian GNS representation on the relevant cyclic sector. The probability-one condition can hold on a particular sector even when the observables fail to commute globally. This provides a rigorous example of why a relative compatibility result is not a general operator compatibility theorem.

The related quantum set-theoretic transfer theorem \cite[Thm.~4.6]{HILL100} works with bounded $\Delta_0$ ZFC formulas in a projection-valued universe. A ZFC theorem has truth value at least the commutator of the supports of its parameters; the restriction to the commuting sector permits Boolean-valued transfer. In \cite[Thm.~2.7]{HILL101}, the generated complete logic decomposes into a largest Boolean factor and a complementary factor with no nontrivial Boolean direct factor. Neither assertion gives universal transfer at truth value one in an arbitrary noncommuting situation. This is a valuable discipline in formulating open questions about quantum logic: a theorem proved only after restricting to a possibly zero Boolean sector cannot by itself establish the desired general theorem.

\section{Measurement, sequential products and dynamical information}
An $m$-outcome sharp measurement is a family of nonzero pairwise orthogonal projections $P_i$ summing to $I$. It is represented by the atoms of its finite Boolean context. A positive operator-valued measure (POVM) is a family of effects $0\le E_i\le I$ summing to $I$, not necessarily idempotent. Busch's extension of Gleason's theorem \cite{HILL041} concerns effects of complex Hilbert spaces, with additivity under finite or countable outcome decompositions as appropriate; the stronger effect-domain assumption remedies the two-dimensional obstruction for projection-valued frame functions. This is not an exemption from the dimension restriction in the classical projection-only theorem.

For a projection $P$, the selective L\"{u}ders state update is $\rho\mapsto P\rho P/\operatorname{Tr}(P\rho)$ when the denominator is nonzero. The corresponding Heisenberg action on another projection $Q$ is the effect $PQP$. Its support is the orthogonal projection onto $\overline{P\operatorname{ran}Q}$, i.e. the Sasaki image $\pi_P(Q)$ in the lattice. To prove this, let $T=PQ$: the support of $TT^*=PQP$ is the orthogonal complement of $\ker T^*$, which equals $\overline{\operatorname{ran}T}$. Thus the logical operation only retains the support, not the complete outcome probability.

\begin{proposition}
There are noncommuting projections $P,Q$ for which $PQP$ is not a projection, whereas $\pi_P(Q)$ is a projection.
\end{proposition}
\begin{proof}
Take $P$ onto the horizontal line of $\mathbb R^2$ and $Q$ onto a line at angle $\theta\in(0,\pi/2)$. Then $PQP=\cos^2\theta\,P$, with eigenvalue strictly between zero and one on $P$, while $\pi_P(Q)=P$.
\end{proof}
Consequently lattice theory alone does not preserve the numerical conditional action of an instrument. This explains why terms constructed from lattice Sasaki projection must be distinguished from operators constructed from multiplication.

Gudder \cite[Thm.~3.1, Exs.~6--7]{HILL093} studies sequential products of operations and instruments in finite-dimensional complex Hilbert spaces. When the first instrument is L\"{u}ders, the observable measured by a sequential composition agrees with the natural operator-effect product; general instruments with a fixed output state violate this formula. For effects the usual sequential product is $A^{1/2}BA^{1/2}$. Liu and Wu \cite[Thm.~4.3]{HILL094}, however, exhibit a different product,
\[
 A\circ B=A^{1/2}A^{i}BA^{-i}A^{1/2},
\]
where the powers are defined by Borel functional calculus with value zero on the kernel. In finite dimension, the five sequential-effect axioms hold. Their key step is that equality of the two reversed sequential products forces $A$ and $B$ to commute: spectral eigenvalue ordering and invariant subspace induction recover every spectral projection. The formula can differ from L\"{u}ders on noncommuting nontrivial effects, but for a projection $A$ the phase disappears. This is a case of a resolved uniqueness question for richer structures that is invisible in the pure projection signature.

The operational algebra associated with the logical connectives should likewise not be mistaken for another lattice. Megill and Pavi\v{c}i\'{c} \cite[Thm.~2.9]{HILL095} show by explicit $MO_2$ failures that replacing ordinary joins and meets with several quantum disjunctions/conjunctions does not preserve all lattice axioms, despite corresponding term representations of two-variable expressions. The classical order and operation signature must be stated before comparing equations. In particular associativity of composition of instruments does not imply associativity of the binary Sasaki term.

\section{Composition and independent systems}
Let $H_1,H_2$ be nonzero complex Hilbert spaces. The tensor product carries embedded copies of their projection lattices via $P\mapsto P\otimes I$ and $Q\mapsto I\otimes Q$. These copies commute. But the ambient space has entangled rays: a closed subspace of $H_1\otimes H_2$ need not be spanned by product vectors. Thus the direct product of two event lattices, the lattice of product tests, the separated-product construction, and the full tensor-product Hilbert lattice are different objects.

Lattice-theoretic independence has a rigorous no-go result in Ischi's work \cite{HILL018,HILL019}. When the only atoms of a putative composite are product states, suitable locality and symmetry conditions force a separated-product closure relation and constrain the possibility of an orthocomplemented, orthomodular composite. The separated product takes orthogonality of pairs whenever one component is orthogonal; its closure lattice typically fails the desired Hilbert lattice axioms. These results do not prohibit the usual Hilbert tensor product: the tensor product has entangled atoms, so it violates the product-atom assumption. Nor do they rule out the diagonal doubling described above.

\begin{proposition}
If $\dim H_1,\dim H_2\ge2$, the full Hilbert tensor product contains a ray that is not a product ray and contains no nonzero product vector.
\end{proposition}
\begin{proof}
Take orthonormal pairs $e_1,e_2\in H_1$ and $f_1,f_2\in H_2$. The vector $e_1\otimes f_1+e_2\otimes f_2$ has a two-by-two coefficient matrix of rank two in these bases. Every product vector has rank one, including after restriction to these coordinates. A nonzero multiple of the displayed vector has the same rank two.
\end{proof}
The geometric classification of unextendible product bases is a useful finite analogue. DiVincenzo and collaborators \cite[Thm.~2]{HILL099} prove that a family of orthogonal bipartite product states whose every single-element deletion can be completed in the original or locally extended space is distinguishable by a separable measurement. The proof combines projectors onto complements of each deleted family, decomposed into separable positive sums, with projections onto the original rays, obtaining a resolution of identity. This does not say that separable measurements are always implementable by local operations and classical communication.

Frembs and D\"{o}ring \cite{HILL040} examine Gleason-type reconstruction for composite systems. The key new issue is positivity on product contexts versus positivity on all entangled effects. Requiring consistency of probabilities only on local commuting tests does not by itself specify the full operator product, and additional time/measurement orientation data can matter. Heunen's categorical complementarity \cite{HILL011} links commutative operator subalgebras, classical structures and Boolean subalgebras through copyability. The exact hypotheses on copyability and completeness are indispensable: a pure equation in an OML cannot encode all the information present in the monoidal dagger structure.

These observations suggest an instructive test for proposed algebraic tensor products. It must first state whether its morphisms preserve all finite joins, only orthogonal joins, or arbitrary joins, then whether the composite includes nonproduct atoms, and finally whether its universal property describes underlying lattices or physical operator systems. A construction with one of these universal properties cannot be granted the others without proof.

\section{Quantum information and complexity interfaces}
\subsection{Orthogonality ranks versus lattice-embedding dimensions}
For a finite graph $G$, an orthogonal representation assigns nonzero vectors to vertices so that adjacent vertices are orthogonal. Its least complex dimension is the orthogonal rank. A projective representation assigns equal-rank projections $P_v\in M_d(\mathbb C)$ with $P_vP_w=0$ for adjacent vertices; the infimum of $d/r$ is the projective rank $\xi_f(G)$. This quotient of dimension by rank is scale invariant under orthogonal direct sum, unlike the least Hilbert dimension of a strong lattice embedding. Man\v{c}inska and Roberson \cite[Thms.~6.4,6.6]{HILL098} show that the complement Lov\'{a}sz number lower bounds projective rank and that projective rank is monotone under finite-dimensional quantum graph homomorphisms. Their tensor-product proof places a projection sum $\sum_y E_{xy}\otimes P_y$ at each vertex, the zero-product constraints ensuring both orthogonality and fixed trace rank. This is a genuine algebraic composition but not a general construction respecting prescribed nonorthogonal meets and joins.

Hogben, Palmowski, Roberson and Severini \cite[Thm.~3.21]{HILL096} identify projective rank with fractional minimum PSD rank of the complement graph. Their Lemma~3.20 gives a simple and effective device: to a $d/r$ representation append one faithful rank-one representation of dimension $b$ and repeat the first representation $k$ times. The new ratio is $(kd+b)/(kr+1)$ and tends to $d/r$. Faithful orthogonality reflection in the graph sense is thereby obtained at asymptotically negligible relative cost. This is not faithful embedding of arbitrary lattice terms. In particular, distinguishing all pairs of graph vertices need not distinguish all products of meets and joins.

Wocjan and Elphick \cite[Thms.~1--3]{HILL097} derive spectral inertia lower bounds for orthogonal and projective rank. For adjacency matrix inertia $(n_+,n_0,n_-)$ the fractional projective rank is bounded below by
\[
 1+\max\left\{\frac{n_+}{n_-+n_0},\frac{n_-}{n_++n_0}\right\}
\]
when the denominators are positive. The proof uses PSD decomposition of the adjacency matrix, orthogonality encoded by Schur products, and rank inequalities on projection compressions. Lower bounds for a graph do not provide an algorithm recognizing all strong OML embeddings.

A historically important source on lattice equations and incidence graphs is Pavi\v{c}i\'{c}, McKay, Megill and Fresl \cite[Thms.~II.9--II.13]{HILL078}. Their finite Greechie diagram tests compare higher orthoarguesian laws and ray realizations. When interpreting their nonrepresentation result, it is essential to keep the proof's hypothesis that source atoms correspond to ambient one-dimensional rays. A bounded lattice embedding need not preserve that rank. Accordingly we do not infer an unrestricted strong-nonembeddability theorem from that ray-specific argument.

\subsection{Zero-error channels and noncommutative graphs}
Duan, Severini and Winter \cite{DSW} associate a noncommutative graph to a finite-dimensional quantum channel and formulate the quantum Lov\'{a}sz number. Its multiplicative bound on entanglement-assisted independence-type quantities (in particular Corollaries~10 and 13 of the examined version) yields an upper bound on zero-error capacity after base-two logarithm. Beigi \cite{HILL031} supplies a related entanglement-assisted graph bound for classical-graph channels. The operator system is a complex linear subspace of matrix operators closed under adjoint and containing $I$; its Hilbert--Schmidt orthogonal complement, not merely orthogonality of ray atoms in a lattice, governs the corresponding zero-error condition.

A marked lattice diagram can be mapped to such an operator system by taking the linear span of its projection values. But that span is generally not the unital associative $*$-algebra generated by the same projections. For two nonorthogonal rank-one qubit projections, the generated matrix algebra is already the full matrix algebra, whereas the linear span of the generated six-element lattice projections has dimension at most three. The earlier communication-invariant examples therefore exploit a meaningful distinction rather than a paradox: two exactly isomorphic marked event lattices can supply inequivalent operator systems. The calculation does not show that arbitrary quantum communication parameters are independent of the ambient Hilbert metric.

\subsection{Nonlocal games and logical decision problems}
A perfect quantum strategy for a finite nonlocal game can be encoded by families of projections obeying polynomial equations, with additional bipartite or commuting representation assumptions depending on the strategy model. Slofstra \cite{HILL055,HILL056} constructs solution-group representations that separate finite-dimensional from more general models and proves that the finite-dimensional quantum correlation set is not closed. This is a fundamental caution for Hilbert lattice approximation: arbitrarily good finite approximants need not satisfy exact finite constraints. Paddock, Russo, Silverthorne and Slofstra \cite{HILL058} study graph-minor phenomena for linear system nonlocal games, illustrating the power of special combinatorial sufficient conditions and also their restricted scope.

Fritz's result \cite{Fritz} imports a representation-theoretic undecidability mechanism into universal quantum logic with implications. The fact that a finite presentation can have no deciding procedure for whether an operator satisfying constraints exists does not entail undecidability of every fixed-signature pure identity fragment. The two problems differ by premise elimination. This is also why the recent preprint claim on pure infinite-dimensional identities, discussed above, is not immediately contradicted by Fritz's established quasi-identity result. Any reduction between them needs exact treatment of nontriviality, idempotents, orthogonality, and the repeated-variable constraint.

The broad significance for quantum complexity theory is structural: if a proof reduces a computational problem to Hilbert-lattice equations, it must specify the encoding (tree versus shared circuits), the ambient dimension and field, the kind of representation (exact versus approximate), and the quantified assertion. The unbounded dimension of a possible counterexample by itself establishes neither a Turing-undecidability result nor a separation between standard complexity classes.

\section{Research priorities and dependency map}
\label{s:roadmap}
We distinguish established results, internally verified results whose priority remains unsettled, recent preprint claims, and unresolved obligations relative to the cited literature. The corpus comprises individually checked theorem and proof passages from one hundred relevant specialist papers plus comparative sources. This is not a claim that every proof has been independently verified line by line.

\subsection{A structural crosswalk}
\begin{table}[!ht]
\centering\small
\begin{tabular}{p{.29\linewidth}p{.58\linewidth}}
\toprule
Algebraic theme & Scope for Hilbert lattices\\
\midrule
Definitions and independent axioms & Closed-span join, orthomodularity, modularity, geometric reconstruction\\
Models and countermodels & Real, complex, quaternionic, nonclassical Hermitian; finite/infinite and factors\\
Subalgebras and embeddings & Projection preservation, rank restrictions, orthosets, strong versus weak tests\\
Homomorphisms and quotients & Pure homomorphism versus orthogonality map; reducing-subspace restriction\\
Free objects and generators & Arity-bounded identities in generated varieties; marked diagrams\\
Products, coproducts and amalgams & Reducing products, doubling, tensor/separated products; no canonical coproduct assumed\\
Centers and decomposition & Four commuting corners, generic two-projection factor, central commutator\\
Representation and duality & Orthoset closure, Jordan reconstruction, dagger kernel and categorical field reconstruction\\
Equations and quasi-equations & Fixed dimension, common finite, infinite, arity and premise distinction\\
Classification & Subspace systems, Grassmannians, full versus marked rigidity, rank minima\\
Finite properties and completeness & Closed-range assumptions, finite witnesses, operator ultraproduct defects\\
Decision and complexity & Real polynomial feasibility, fixed/varying dimension, syntax representation, constrained undecidability\\
Other algebraic systems & OML, MOL, AW$^*$, effect algebras, operator systems, quantum set models\\
Duality and category & Orthosets, Galois closure and categorical reconstructions\\
Unresolved problems & Precise questions and evidence requirements below\\
\bottomrule
\end{tabular}
\caption{Crosswalk of structural research topics. States, probabilities, measurement, composition and information are treated separately above.}
\end{table}

The class of full Hilbert lattices is not closed under products as full lattices. For nonzero $H,K$, a product $\Latt(H)\times\Latt(K)$ has a nontrivial central element, while the full lattice of a nonzero classical Hilbert space has trivial center. Hence a free Hilbert algebra must be specified relative to an appropriate generated variety. Free three-generated modular lattices, studied classically by Birkhoff \cite{HILL067}, concern a different signature without orthocomplementation and cannot be substituted for free MOLs or OMLs. The editorial comparison of Dunn, Moss and Wang \cite{HILL083} provides historical context; the primary finite-dimensional work supplies the theorem statements above.

Harding and Kornell \cite{HILL006} study completely hereditarily atomic OMLs, rather than atomicity of the ambient algebra alone. A type $\mathrm{II}_1$ factor has no minimal projections, yet its pure equational theory is the common finite-dimensional one; full infinite Hilbert lattices are atomic but nonmodular. Harding and Lindenhovius \cite{HILL003} relate orthogeometries built from Boolean contexts to AW$^*$-algebras, showing how context data reconstruct projection structure under appropriate hypotheses. Reconstruction of a context poset is not automatically reconstruction of associative multiplication; Hamhalter's generalized tripotent theorem \cite[Thm.~6.5]{HILL087} uses additional orthogonality, supremum and sign conditions for compatible local Jordan maps.

\subsection{Exact questions and feasible initial steps}
\begin{question}[Shortest field separators]
For each $n\ge3$, determine the smallest complex counterexample dimension of an $n$-variable pure identity whose real minimum is strictly larger, and separately the least minimum for which the full factor-two separation is attained.
\end{question}
The current explicit examples give complex minima $30$ (ternary) and $3$ (five-variable). They do not prove global minimality. The two-generator decomposition excludes separators at arity at most two. A lower bound for all terms needs a structural comparison of the ternary relatively free algebras in the indicated dimensions, not finite enumeration of a chosen grammar.

\begin{question}[Succinctness of finite witness dimensions]
Determine sharp growth of the minimal finite counterexample dimension as a function of formula-tree or shared-circuit encoding length and variable count, conditional on a finite counterexample existing.
\end{question}
The classical finite-tree bound and FRT001 depth construction provide useful endpoints. FRT002 shows a rank-exact constraint in all guard assignments. Since copying terms as trees can exponentially expand their encodings, comparisons with standard computational complexity classes must specify the encoding.

\begin{question}[Effective exact certificates]
Determine whether exact infinite-dimensional pure lattice countervaluations admit finite verifiable certificates of bounded or computably bounded complexity, respecting fixed repeated input subspaces and closed-span membership.
\end{question}
Sun's syntax-tree preprint claims a real-algebraic certificate; independently verify the simultaneous realization lemma before using it. Even after a decision procedure, witness production and compressed syntax remain separate.

\begin{question}[Finite-vs-infinite identity separation]
Characterize beyond the signed-closure result when a pure term disequality in $\Latt(\ell^2)$ necessarily admits a finite-dimensional countermodel; identify minimal syntactic or semantic obstructions.
\end{question}
Unrestricted transfer is false, and angle gaps at all nodes of one witness do not ensure finite realization. A positive result must provide a simultaneous realization invariant rather than a different statement of local norm convergence.

\begin{question}[Global essential-index transport]
Classify integer assignments at all nodes of a fixed finite ortholattice-term tree arising from compactly related evaluations whose corresponding term projections differ compactly.
\end{question}
The pairwise Fredholm index is classical (Avron, Seiler and Simon \cite{HILL045}). FRT005 supplies a local four-integer realization theorem; it leaves global realization under repeated variables open. Agreement at each local node is not a proof of a common assignment.

\begin{question}[Operator-system reconstruction from lattice terms]
For a fixed marked pure Hilbert-lattice diagram classify possible operator systems spanned by its projection values, and separately their generated associative $*$-algebras. Determine invariants constant among these realizations.
\end{question}
FRT019 provides exact capacity variation for a marked qubit projection span. The general associative-algebra classification remains unresolved. FRT018 already establishes exact scalar-order versus associative-algebra separation for two marked projections, with minimum common dimension six, and completeness of matrix order through level two for the two-generator case. The remaining classification problem concerns three or more arbitrary projections and their extra associative relations.

\begin{question}[Coherent representation complexity]
For varying finite OML or OMP tables at fixed height, establish exact classifications for strong, injective weak, and potentially noninjective weak representations under explicitly specified promises.
\end{question}
The height-four preprints and Sun's height-three claims use different complexity and promise classes. Verification requires the coding map, all prescribed table entries, nondegeneracy and each reduction direction, not just an orthogonality graph assignment.

\begin{question}[Composition under pure lattice morphisms]
Fix classes of Hilbert-representable OMLs and morphisms preserving all finite operations. Does a coproduct-like composite with commuting faithful copies exist? How does it compare with the projection lattice of a Hilbert tensor product?
\end{question}
Separated-product no-go results and doubling provide boundary cases. A noncircular construction must create the additional nonproduct atoms and preserve the prescribed operations, rather than assuming a Hilbert realization in advance.

\subsection{Research status matrix}
\begin{table}[htbp]
\centering\small
\begin{tabular}{p{.30\linewidth}p{.20\linewidth}p{.38\linewidth}}
\toprule
Target & Status & Evidence or missing step\\
\midrule
Fixed and common finite Eq & Established & Real algebraic encoding plus finite dimension bound\\
Ternary dimension spectrum & Verified internal & FRT001 minimal dimensions; priority unresolved\\
Sharp factor-two thresholds & Verified internal & FRT002 rank-exact decoder; not global minimality\\
Infinite field/dimension independence & Proved & Reducing subspaces and realification\\
Finite basis for ternary infinite Eq & Preprint negative claim & Full original proof not reverified\\
Infinite pure Eq decidability & Preprint positive claim & Common-input realization audit essential\\
Raw-only NNF transfer & Refuted internally & Closed-sum counterexample\\
All-node angle-gap transfer & Refuted internally & FRT004 graph/shift obstruction\\
Signed NNF finite witness & Verified internal & Finite span of leaf witnesses; limited hypothesis\\
Compact local index and ultraproduct errors & Verified internal & FRT005/008; not global approximation existence\\
Marked spectral/capacity invariance & Refuted internally & FRT006/019 and FRT018; larger associative classification open\\
Strong representation & Partial results/claims & Exact classes, height and field matter\\
Named complete Hilbert axiom family & Open & Compare entire stipulated families\\
\bottomrule
\end{tabular}
\caption{Evidence-scoped status. Verified internal refers to checked proof records, not external peer review or priority.}
\end{table}

\section{Conclusion}
The finite-dimensional equational theory has an effective common intersection and an exact dimension hierarchy. Much of this theory is shared by modular continuous geometries and finite factors, even though their underlying lattices differ substantially. The real--complex minimum-dimension comparison and fixed three-variable constructions show that variable count and witness cost are meaningful refinements of the finite-dimensional theory. The infinite-dimensional theory, however, cannot be recovered merely by passing to lattice operations on finite coordinate approximations, because closure and principal angle defects may change them. The angle-preserving approximation obstruction, residual reconstruction, certificate complexity and axiomatization questions formulated here concern these precise boundaries. They remain distinct from the recent proposed resolution of the infinite-dimensional pure word problem, which requires independent verification before being used as an established theorem.


\begin{thebibliography}{999}
\setlength{\itemsep}{1pt}
\bibitem{AA} I. Amemiya and H. Araki, A remark on Piron's paper, Publ. Res. Inst. Math. Sci. Ser. A \textbf{2} (1966), 423--427.
\bibitem{BvN} G. Birkhoff and J. von Neumann, The logic of quantum mechanics, Ann. of Math. (2) \textbf{37} (1936), 823--843, \href{https://doi.org/10.2307/1968621}{doi:10.2307/1968621}.
\bibitem{DHMW} J. M. Dunn, T. J. Hagge, L. S. Moss and Z. Wang, Quantum logic as motivated by quantum computing, J. Symbolic Logic \textbf{70} (2005), 353--369.
\bibitem{BS} A. B\"ottcher and I. M. Spitkovsky, A gentle guide to the basics of two projections theory, Linear Algebra Appl. \textbf{432} (2010), 1412--1459, \href{https://doi.org/10.1016/j.laa.2009.11.002}{doi:10.1016/j.laa.2009.11.002}.
\bibitem{DSW} R. Duan, S. Severini and A. Winter, Zero-error communication via quantum channels, noncommutative graphs, and a quantum Lov\'asz number, IEEE Trans. Inform. Theory \textbf{59} (2013), 1164--1174, \href{https://arxiv.org/abs/1002.2514}{arXiv:1002.2514v2}.
\bibitem{Fritz} T. Fritz, Quantum logic is undecidable, Arch. Math. Logic \textbf{60} (2021), 329--341, \href{https://arxiv.org/abs/1607.05870}{arXiv:1607.05870v5}.
\bibitem{Hagge} T. J. Hagge, QL($\mathbb C^n$) determines $n$, J. Symbolic Logic \textbf{72} (2007), 1194--1196, \href{https://arxiv.org/abs/math/0604373}{arXiv:math/0604373}.
\bibitem{Halmos} P. R. Halmos, Two subspaces, Trans. Amer. Math. Soc. \textbf{144} (1969), 381--389, \href{https://doi.org/10.1090/S0002-9947-1969-0251519-5}{doi:10.1090/S0002-9947-1969-0251519-5}.
\bibitem{HW} J. Harding and Z. Wang, Logical aspects of quantum structures, in \emph{Financial Econometrics: Bayesian Analysis, Quantum Uncertainty, and Related Topics}, Springer, 2022, 85--104; \href{https://arxiv.org/abs/2108.09819}{arXiv:2108.09819v1}.
\bibitem{Herrmann2010} C. Herrmann, On the equational theory of projection lattices of finite von Neumann factors, J. Symbolic Logic \textbf{75} (2010), 1102--1110, \href{https://doi.org/10.2178/jsl/1278682219}{doi:10.2178/jsl/1278682219}.
\bibitem{Herrmann} C. Herrmann, Modular ortholattices and the ``third life of quantum logic'', \href{https://arxiv.org/abs/1908.02639}{arXiv:1908.02639v3} (2019).
\bibitem{HZ} C. Herrmann and M. Ziegler, Computational complexity of quantum satisfiability, \href{https://arxiv.org/abs/1004.1696}{arXiv:1004.1696v2}.
\bibitem{H-word} J. R. Higuchi, The free word problem for orthomodular lattices is undecidable, \href{https://arxiv.org/abs/2612.25060}{arXiv:2612.25060v1} (2026).
\bibitem{integrated} J. R. Higuchi, Structural limits of equational Hilbert-lattice theory: three-variable nonfinite axiomatizability, finite witnesses, and closed-sum obstructions, version 0.1.1 (2026), \href{https://hexagonmath.org/pdf/2612.07242v1}{Hexagon 2612.07242v1}.
\bibitem{Core} J. R. Higuchi, Finite witnesses and noncomputable depth bounds for Hilbert-lattice cores, \href{https://doi.org/10.5281/zenodo.25175123}{doi:10.5281/zenodo.25175123} (2026); source included in \cite{integrated}.
\bibitem{Rows} J. R. Higuchi, When closed sums require infinite dimension in three-layer Hilbert-lattice terms, \href{https://doi.org/10.5281/zenodo.25548265}{doi:10.5281/zenodo.25548265} (2026); source included in \cite{integrated}.
\bibitem{R19} J. R. Higuchi, No finite set of Hilbert lattice identities entails all its three-variable identities, \href{https://doi.org/10.5281/zenodo.25548068}{doi:10.5281/zenodo.25548068} (2026); source included in \cite{integrated}.
\bibitem{P7} J. R. Higuchi, Strong Hilbert representations of orthomodular lattices: criteria, complexity, and the geometry of witnesses, author manuscript version 0.3 (2026), public record \href{https://hexagonmath.org/pdf/2612.06982v2}{Hexagon 2612.06982v2}.
\bibitem{KL} V. Kaftal and J. Loreaux, Kadison's Pythagorean theorem and essential codimension, \href{https://arxiv.org/abs/1609.06754}{arXiv:1609.06754v1}.
\bibitem{Angles} A. Knyazev, A. Jujunashvili and M. Argentati, Angles between infinite dimensional subspaces with applications to the Rayleigh--Ritz and alternating projectors methods, J. Funct. Anal. \textbf{259} (2010), 1323--1345, \href{https://arxiv.org/abs/0705.1023}{arXiv:0705.1023}.
\bibitem{LN} J. Loreaux and P. W. Ng, Remarks on essential codimension, \href{https://arxiv.org/abs/1902.09367}{arXiv:1902.09367v1}.
\bibitem{Mayet} R. Mayet, Equations and Hilbert lattices, in \emph{Handbook of Quantum Logic and Quantum Structures}, Elsevier, Amsterdam, 2007, pp. 525--554.
\bibitem{MP} N. D. Megill and M. Pavi\v{c}i\'c, Hilbert lattice equations, Ann. Henri Poincar\'e \textbf{10} (2010), 1335--1358, \href{https://arxiv.org/pdf/0912.1461}{examined primary version}.
\bibitem{Sun} Z. Sun, Deciding identities in infinite-dimensional Hilbert lattices, \href{https://aixiv.online/pdf/2612.07495}{aiXiv:2612.07495} (2026; preprint).
\bibitem{SunEmbed} Z. Sun, Hilbert embeddings of finite orthomodular lattices and posets, \href{https://aixiv.online/pdf/2612.09656}{aiXiv:2612.09656} (2026; preprint).
\bibitem{FRT001} An exact three-variable dimension spectrum for Hilbert lattices, proof record FRT-001, version 0.1, 25 December 2026; proof reproduced in this survey.
\bibitem{FRT002} Sharp real--complex dimension separation by a three-variable Hilbert-lattice identity, proof record FRT-002, version 0.1, 25 December 2026; proof reproduced in this survey.
\bibitem{proofappendix} J. R. Higuchi, \emph{Proof appendix to Equations of Hilbert lattices: dimension, field, closure and spectral obstructions}, companion to version 0.4.4 (2026), Parts I--VI, supplied together with the present survey.
\bibitem{FRT004} A uniform angle gap does not imply a finite Hilbert-lattice witness, proof record FRT-004, version 0.1, 25 December 2026; proof reproduced in this survey.




\bibitem{FNT} T. Fritz, T. Netzer and A. Thom, Spectrahedral containment and operator systems with finite-dimensional realization, SIAM J. Appl. Algebra Geometry \textbf{1} (2017), 556--574, \href{https://doi.org/10.1137/16M1100642}{doi:10.1137/16M1100642}, \href{https://arxiv.org/abs/1609.07908}{arXiv:1609.07908}.

\bibitem{FRT003} Signed closure-defect detection for Hilbert-lattice equations, proof record FRT-003, version 0.1, 25 December 2026; proof reproduced in this survey.
\bibitem{HILL003} J. Harding and B. Lindenhovius, Orthogeometries and AW*-algebras, Houston Journal of Mathematics \textbf{48}(1) (2022), 33--58, \href{https://arxiv.org/abs/1908.11401}{arXiv:1908.11401}.
\bibitem{HILL004} N. D. Megill and M. Pavi\v{c}i\'c, Mayet--Godowski Hilbert lattice equations, 2006, \href{https://arxiv.org/abs/quant-ph/0609192}{arXiv:quant-ph/0609192}.
\bibitem{HILL006} J. Harding and A. Kornell, Completely hereditarily atomic OMLS, Mathematica Slovaca \textbf{74}(5) (2024), 1107--1126, \href{https://doi.org/10.1515/ms-2024-0080}{doi:10.1515/ms-2024-0080}.
\bibitem{HILL007} B. Lindenhovius and T. Vetterlein, A Characterisation of Orthomodular Spaces by Sasaki Maps, International Journal of Theoretical Physics \textbf{62}(3) (2023), 59, \href{https://doi.org/10.1007/s10773-022-05261-0}{doi:10.1007/s10773-022-05261-0}, \href{https://arxiv.org/pdf/2207.09148}{primary text}.
\bibitem{HILL008} N. D. Megill and M. Pavi\v{c}i\'{c}, Equations, state, and lattices of infinite-dimensional Hilbert spaces, International Journal of Theoretical Physics \textbf{39} (2000), 2337--2379, \href{https://doi.org/10.1023/A:1026461417704}{doi:10.1023/A:1026461417704}, \href{https://arxiv.org/pdf/quant-ph/0009038v3}{examined version}.
\bibitem{HILL009} J. Paseka and T. Vetterlein, Linear Orthosets and Orthogeometries, International Journal of Theoretical Physics \textbf{62}(3) (2023), 55, \href{https://doi.org/10.1007/s10773-023-05282-3}{doi:10.1007/s10773-023-05282-3}, \href{https://www.flll.jku.at/sites/default/files/u24/Linear-orthosets-and-orthogeometries.pdf}{primary text}.
\bibitem{HILL010} I. Chajda and H. L\"anger, Orthogonality and complementation in the lattice of subspaces of a finite vector space, Mathematica Bohemica \textbf{147}(2) (2022), 141--153, \href{https://doi.org/10.21136/MB.2021.0042-20}{doi:10.21136/MB.2021.0042-20}, \href{https://arxiv.org/pdf/2002.00368}{examined version}.
\bibitem{HILL011} C. Heunen, Complementarity in Categorical Quantum Mechanics, Foundations of Physics \textbf{42}(7) (2012), 856--873, \href{https://doi.org/10.1007/s10701-011-9585-9}{doi:10.1007/s10701-011-9585-9}, \href{https://arxiv.org/pdf/1009.2007v2}{primary text}.
\bibitem{HILL012} M. Matou\v{s}ek and P. Pt\'ak, Symmetric difference on orthomodular lattices and $\mathbb{Z}_2$-valued states, Comment. Math. Univ. Carolin. \textbf{50} (2009), \href{https://dml.cz/dmlcz/137444}{DML-CZ}.
\bibitem{HILL013} C. Herrmann and M. S. Roddy, Proatomic modular ortholattices: Representation and equational theory, 1999, \href{https://arxiv.org/pdf/1501.02477v1}{primary text}.
\bibitem{HILL014} C. Herrmann and N. Niemann, Representations of *-regular rings and their ortholattices of projections, Acta Scientiarum Mathematicarum \textbf{86}(1-2) (2020), 105--115, \href{https://doi.org/10.14232/actasm-019-837-x}{doi:10.14232/actasm-019-837-x}, \href{https://arxiv.org/pdf/1908.00304v2}{primary text}.
\bibitem{HILL015} K. Emir, J. Paseka and T. Vetterlein, Finitary Prelinear and Linear Orthosets, International Journal of Theoretical Physics \textbf{62}(6) (2023), 123, \href{https://doi.org/10.1007/s10773-023-05356-2}{doi:10.1007/s10773-023-05356-2}, \href{https://www.flll.jku.at/sites/default/files/u24/Finitary-linear-and-prelinear-orthosets.pdf}{primary text}.
\bibitem{HILL016} M. Janowitz, Quantifiers and orthomodular lattices, Pacific Journal of Mathematics \textbf{13}(4) (1963), 1241--1249, \href{https://doi.org/10.2140/pjm.1963.13.1241}{doi:10.2140/pjm.1963.13.1241}, \href{https://msp.org/pjm/1963/13-4/pjm-v13-n4-p17-s.pdf}{primary text}.
\bibitem{HILL017} D. J. Foulis, Semigroups Co-Ordinatizing Orthomodular Geometries, Canadian Journal of Mathematics \textbf{17} (1965), 40--51, \href{https://doi.org/10.4153/cjm-1965-005-4}{doi:10.4153/cjm-1965-005-4}.
\bibitem{HILL018} B. Ischi, Property lattices for independent quantum systems, 2003, \href{https://arxiv.org/pdf/quant-ph/0204095}{primary text}.
\bibitem{HILL019} B. Ischi, A characterization of the Aerts product of Hilbertian lattices, 2005, \href{https://arxiv.org/pdf/math-ph/0405048}{primary text}.
\bibitem{HILL020} C. Herrmann, On the complexity of equational decision problems for finite height complemented and orthocomplemented modular lattices, Algebra universalis \textbf{83}(1) (2022), 5, \href{https://doi.org/10.1007/s00012-021-00760-3}{doi:10.1007/s00012-021-00760-3}, \href{https://arxiv.org/pdf/1811.07846}{primary text}.
\bibitem{HILL031} S. Beigi, Entanglement-assisted zero-error capacity is upper bounded by the Lov\'{a}sz theta function, Physical Review A \textbf{82} (2010), 010303(R), \href{https://doi.org/10.1103/PhysRevA.82.010303}{doi:10.1103/PhysRevA.82.010303}, \href{https://arxiv.org/pdf/1002.2488v2}{examined version}.
\bibitem{HILL032} S. S. Holland Jr., Orthomodularity in infinite dimensions; a theorem of M. Soler, Bull. Amer. Math. Soc. (N.S.) \textbf{32} (1995), 205--234, \href{https://arxiv.org/pdf/math/9504224v1}{examined version}.
\bibitem{HILL033} M. Pankov and  T. Vetterlein, A geometric approach to Wigner-type theorems, Bull. Lond. Math. Soc. \textbf{53}(6) (2021), 1653--1662, \href{https://doi.org/10.1112/blms.12517}{doi:10.1112/blms.12517}, \href{https://arxiv.org/pdf/2012.02063v1}{examined version}.
\bibitem{HILL034} T. Vetterlein, Transitivity and homogeneity of orthosets and inner-product spaces over subfields of $\mathbb R$, Geometriae Dedicata \textbf{216} (2022), article 36, \href{https://doi.org/10.1007/s10711-022-00696-5}{doi:10.1007/s10711-022-00696-5}, \href{https://arxiv.org/pdf/2111.01438v1}{examined version}.
\bibitem{HILL035} C. Heunen, Quantifiers for quantum logic, arXiv:0811.1457v3 (2009), \href{https://arxiv.org/pdf/0811.1457v3}{examined version}.
\bibitem{HILL036} O. Brunet, A priori knowledge and the Kochen-Specker theorem, Physics Letters A \textbf{365}(1-2) (2007), 39--43, \href{https://doi.org/10.1016/j.physleta.2006.12.062}{doi:10.1016/j.physleta.2006.12.062}, \href{https://arxiv.org/pdf/quant-ph/0610066v3}{examined version}.
\bibitem{HILL037} C. Badea, S. Grivaux, V. M\"{u}ller, The rate of convergence in the method of alternating projections, St. Petersburg Mathematical Journal \textbf{23}(3) (2012), 413--434, \href{https://doi.org/10.1090/s1061-0022-2012-01202-1}{doi:10.1090/s1061-0022-2012-01202-1}, \href{https://arxiv.org/pdf/1006.2047}{examined version}.
\bibitem{HILL038} C. Badea, D. Seifert, Ritt operators and convergence in the method of alternating projections, Journal of Approximation Theory \textbf{205} (2016), 133--148, \href{https://doi.org/10.1016/j.jat.2016.02.001}{doi:10.1016/j.jat.2016.02.001}, \href{https://arxiv.org/pdf/1510.04560}{examined version}.
\bibitem{HILL039} B. Mesland, A. Rennie, The Friedrichs angle and alternating projections in Hilbert C*-modules, J. Math. Anal. Appl. \textbf{516}(1) (2022), 126474, \href{https://doi.org/10.1016/j.jmaa.2022.126474}{doi:10.1016/j.jmaa.2022.126474}, \href{https://arxiv.org/pdf/2112.03822v2}{examined version}.
\bibitem{HILL040} M. Frembs, A. D\"{o}ring, Gleason's theorem for composite systems, Journal of Physics A: Mathematical and Theoretical \textbf{56}(44) (2023), 445303, \href{https://doi.org/10.1088/1751-8121/acfbcb}{doi:10.1088/1751-8121/acfbcb}, \href{https://arxiv.org/pdf/2205.00493}{examined version}.
\bibitem{HILL041} P. Busch, Quantum States and Generalized Observables: A Simple Proof of Gleason's Theorem, Physical Review Letters \textbf{91}(12) (2003), 120403, \href{https://doi.org/10.1103/physrevlett.91.120403}{doi:10.1103/physrevlett.91.120403}, \href{https://arxiv.org/abs/quant-ph/9909073v3}{arXiv:quant-ph/9909073v3}.
\bibitem{HILL042} Z.-P. Xu, J.-L. Chen, O. G\"{u}hne, Proof of the Peres conjecture for contextuality, Physical Review Letters \textbf{124}(23) (2020), 230401, \href{https://doi.org/10.1103/physrevlett.124.230401}{doi:10.1103/physrevlett.124.230401}, \href{https://arxiv.org/pdf/2001.07656v2}{examined version}.
\bibitem{HILL043} A. M. Gleason, Measures on the closed subspaces of a Hilbert space, J. Math. Mech. \textbf{6} (1957), 885--893, \href{https://doi.org/10.1512/iumj.1957.6.56050}{doi:10.1512/iumj.1957.6.56050}.
\bibitem{HILL044} A. Cabello, J. M. Estebaranz and G. Garc\'{i}a-Alcaine, Bell--Kochen--Specker theorem: a proof with 18 vectors, Physics Letters A \textbf{212} (1996), 183--187, \href{https://doi.org/10.1016/0375-9601(96)00134-x}{doi:10.1016/0375-9601(96)00134-x}.
\bibitem{HILL045} J. Avron, R. Seiler and B. Simon, The index of a pair of projections, J. Funct. Anal. \textbf{120}(1) (1994), 220--237, \href{https://doi.org/10.1006/jfan.1994.1031}{doi:10.1006/jfan.1994.1031}, \href{https://phsites.technion.ac.il/avron/wp-content/uploads/sites/3/2013/05/J_Func_Anal_120_220_1994_index_pair.pdf}{examined text}.
\bibitem{HILL046} R. Cooke, M. Keane, W. Moran, An elementary proof of Gleason's theorem, Mathematical Proceedings of the Cambridge Philosophical Society \textbf{98}(1) (1985), 117--128, \href{https://doi.org/10.1017/s0305004100063313}{doi:10.1017/s0305004100063313}, \href{https://rogermcooke.net/rogermcooke_files/Elementary\%20Proof\%20of\%20Gleasons\%20Theorem.pdf}{examined version}.
\bibitem{HILL047} M. Pankov, Orthogonality preserving transformations of Hilbert Grassmannians, Linear Algebra and its Applications \textbf{605} (2020), 180--189, \href{https://doi.org/10.1016/j.laa.2020.07.019}{doi:10.1016/j.laa.2020.07.019}, \href{https://arxiv.org/pdf/2001.06883}{examined version}.
\bibitem{HILL048} M. Pankov, Geometric version of Wigner's theorem for Hilbert Grassmannians, Journal of Mathematical Analysis and Applications \textbf{459}(1) (2018), 135--144, \href{https://doi.org/10.1016/j.jmaa.2017.10.065}{doi:10.1016/j.jmaa.2017.10.065}, \href{https://arxiv.org/pdf/1707.00327}{examined version}.
\bibitem{HILL049} M. Pankov, Order preserving transformations of the Hilbert Grassmannian, arXiv:math/0605363v1 (2006), \href{https://arxiv.org/pdf/math/0605363v1}{examined version}.
\bibitem{HILL050} H. Klaja, The numerical range and the spectrum of a product of two orthogonal projections, Journal of Mathematical Analysis and Applications \textbf{411}(1) (2014), 177--195, \href{https://doi.org/10.1016/j.jmaa.2013.09.024}{doi:10.1016/j.jmaa.2013.09.024}, \href{https://arxiv.org/pdf/1212.1996}{examined version}.
\bibitem{HILL053} R. V. Kadison, The Pythagorean theorem I: The finite case, Proceedings of the National Academy of Sciences \textbf{99}(7) (2002), 4178--4184, \href{https://doi.org/10.1073/pnas.032677199}{doi:10.1073/pnas.032677199}, \href{https://www.mi.uni-koeln.de/~xfang/Kadison.pdf}{examined version}.
\bibitem{HILL054} A. Cabello, S. Severini, A. Winter, Graph-Theoretic Approach to Quantum Correlations, Physical Review Letters \textbf{112}(4) (2014), 040401, \href{https://doi.org/10.1103/physrevlett.112.040401}{doi:10.1103/physrevlett.112.040401}, \href{https://arxiv.org/pdf/1401.7081}{examined version}.
\bibitem{HILL055} W. Slofstra, The set of quantum correlations is not closed, Forum of Mathematics, Pi \textbf{7} (2019), e1, \href{https://doi.org/10.1017/fmp.2018.3}{doi:10.1017/fmp.2018.3}, \href{https://arxiv.org/pdf/1703.08618}{examined version}.
\bibitem{HILL056} W. Slofstra, Tsirelson's problem and an embedding theorem for groups arising from non-local games, Journal of the American Mathematical Society \textbf{33}(1) (2019), 1--56, \href{https://doi.org/10.1090/jams/929}{doi:10.1090/jams/929}, \href{https://arxiv.org/pdf/1606.03140}{examined version}.
\bibitem{HILL057} A. Cabello, M. Kleinmann, C. Budroni, Necessary and sufficient condition for quantum state-independent contextuality, Phys. Rev. Lett. \textbf{114} (2015), 250402, \href{https://doi.org/10.1103/PhysRevLett.114.250402}{doi:10.1103/PhysRevLett.114.250402}, \href{https://arxiv.org/pdf/1501.03432v2}{examined version}.
\bibitem{HILL058} C. Paddock, V. Russo, T. Silverthorne, W. Slofstra, Arkhipov's theorem, graph minors, and linear system nonlocal games, Algebraic Combinatorics \textbf{6}(4) (2023), 1119--1162, \href{https://doi.org/10.5802/alco.292}{doi:10.5802/alco.292}, \href{https://arxiv.org/pdf/2205.04645v2}{examined version}.
\bibitem{HILL059} R. V. Kadison, The Pythagorean theorem II: The infinite discrete case, Proceedings of the National Academy of Sciences \textbf{99}(8) (2002), 5217--5222, \href{https://doi.org/10.1073/pnas.032677299}{doi:10.1073/pnas.032677299}, \href{https://www.isibang.ac.in/~soumyashant/misc/collected-works-of-kadison/2000s/2002_ThePythagoreanTheoremII.TheInfiniteDiscreteCase.pdf}{examined version}.
\bibitem{HILL060} M. Bownik, J. Jasper, The Schur-Horn theorem for operators with finite spectrum, Transactions of the American Mathematical Society \textbf{367}(7) (2015), 5099--5140, \href{https://doi.org/10.1090/s0002-9947-2015-06317-x}{doi:10.1090/s0002-9947-2015-06317-x}, \href{https://arxiv.org/pdf/1302.4757}{examined version}.
\bibitem{HILL061} W. N. Anderson and M. Schreiber, The infimum of two projections, Acta Sci. Math. (Szeged) \textbf{33} (1972), 165--168, \href{https://acta.bibl.u-szeged.hu/14352/1/math_033_fasc_003_004_165-168.pdf}{original paper}.
\bibitem{HILL062} M. Enomoto, Y. Watatani, Relative position of three subspaces in a Hilbert space, Acta Scientiarum Mathematicarum \textbf{85}(3-4) (2019), 519--537, \href{https://doi.org/10.14232/actasm-018-821-x}{doi:10.14232/actasm-018-821-x}, \href{https://arxiv.org/pdf/1407.6852}{examined version}.
\bibitem{HILL063} M. Enomoto, Y. Watatani, Relative position of four subspaces in a Hilbert space, Advances in Mathematics \textbf{201}(2) (2006), 263--317, \href{https://doi.org/10.1016/j.aim.2005.02.004}{doi:10.1016/j.aim.2005.02.004}, \href{https://arxiv.org/pdf/math/0404545}{examined version}.
\bibitem{HILL064} M. Enomoto, Y. Watatani, Exotic indecomposable systems of four subspaces in a Hilbert space, Integral Equations and Operator Theory \textbf{59}(2) (2007), 149--164, \href{https://doi.org/10.1007/s00020-007-1512-2}{doi:10.1007/s00020-007-1512-2}, \href{https://arxiv.org/pdf/math/0607085}{examined version}.
\bibitem{HILL065} A. Dong, W. Wu, W. Yuan, On small subspace lattices in Hilbert space, Journal of the Australian Mathematical Society \textbf{96}(1) (2013), 44--60, \href{https://doi.org/10.1017/s1446788713000384}{doi:10.1017/s1446788713000384}, \href{https://doi.org/10.1017/S1446788713000384}{examined version}.
\bibitem{HILL066} K. Kli\'{s}-Garlicka and V. M\"uller, Non-operator reflexive subspace lattice, Integral Equations Operator Theory \textbf{62} (2008), 595--599, \href{https://users.math.cas.cz/~muller/operrefl2.pdf}{author version}.
\bibitem{HILL067} G. Birkhoff, On the structure of abstract algebras, Proc. Cambridge Philos. Soc. \textbf{31}(4) (1935), 433--454, \href{https://doi.org/10.1017/S0305004100013463}{doi:10.1017/S0305004100013463}.
\bibitem{HILL068} T. Vetterlein, Orthogonality Spaces Arising from Infinite-Dimensional Complex Hilbert Spaces, International Journal of Theoretical Physics \textbf{60}(2) (2020), 727--738, \href{https://doi.org/10.1007/s10773-019-04230-4}{doi:10.1007/s10773-019-04230-4}, \href{https://doi.org/10.1007/s10773-019-04230-4}{examined version}.
\bibitem{HILL069} C. Heunen, A. Kornell, Axioms for the category of Hilbert spaces, Proceedings of the National Academy of Sciences \textbf{119}(9) (2022), e2117024119, \href{https://doi.org/10.1073/pnas.2117024119}{doi:10.1073/pnas.2117024119}, \href{https://doi.org/10.1073/pnas.2117024119}{examined version}.
\bibitem{HILL070} C. Herrmann and  Y. Tsukamoto and  M. Ziegler, On the satisfiability problem for classes of structures related to finite dimensional vector spaces, 2016 author manuscript, \href{https://www2.mathematik.tu-darmstadt.de/~herrmann/sat8.pdf}{examined author version}.
\bibitem{HILL072} J. R. Higuchi, Undecidability of Hilbert lattice embeddability for finite orthomodular lattices, version 1.0 (12 December 2026), \href{https://doi.org/10.5281/zenodo.25133164}{doi:10.5281/zenodo.25133164}.
\bibitem{HILL073} J. R. Higuchi, Moving polynomials and uncountable Boolean subalgebras of free orthomodular lattices, revision-v4 (23 December 2026), \href{https://doi.org/10.5281/zenodo.25554813}{doi:10.5281/zenodo.25554813}.
\bibitem{HILL075} R. Mayet, Classes \'equationnelles de treillis orthomodulaires li\'ees aux \'etats, Publications du D\'epartement de math\'ematiques (Lyon), no. 2A (1983), 1--39, \href{https://www.numdam.org/item/PDML_1983___2A_A1_0/}{original text}.
\bibitem{HILL076} C. Heunen, A. Kornell, N. van der Schaaf, Axioms for the category of Hilbert spaces and linear contractions, Bulletin of the London Mathematical Society \textbf{56}(4) (2024), 1532--1549, \href{https://doi.org/10.1112/blms.13010}{doi:10.1112/blms.13010}, \href{https://arxiv.org/pdf/2211.02688}{examined version}.
\bibitem{HILL077} S. Lack, S. Tobin, A Characterisation for the Category of Hilbert Spaces, Applied Categorical Structures \textbf{33}(2) (2025), 13, \href{https://doi.org/10.1007/s10485-025-09805-3}{doi:10.1007/s10485-025-09805-3}, \href{https://researchers.mq.edu.au/files/423788914/s10485-025-09805-3.pdf}{examined version}.
\bibitem{HILL078} M. Pavi\v{c}i\'{c}, B. D. McKay, N. D. Megill, K. Fresl, Graph approach to quantum systems, Journal of Mathematical Physics \textbf{51}(10) (2010), 102103, \href{https://doi.org/10.1063/1.3491766}{doi:10.1063/1.3491766}, \href{https://openresearch-repository.anu.edu.au/bitstreams/a8189dc0-b09d-488e-9f9f-94401054874b/download}{examined version}.
\bibitem{HILL079} \r{A}. Hirvonen, T. Hyttinen, On ultraproducts, the spectral theorem and rigged Hilbert spaces, The Journal of Symbolic Logic (2024), 1--33, \href{https://doi.org/10.1017/jsl.2024.42}{doi:10.1017/jsl.2024.42}, \href{https://www.cambridge.org/core/journals/journal-of-symbolic-logic/article/on-ultraproducts-the-spectral-theorem-and-rigged-hilbert-spaces/B1C07B5A159712D878A461138A369EC9}{examined version}.
\bibitem{HILL080} R. G. Douglas, On majorization, factorization, and range inclusion of operators on Hilbert space, Proc. Amer. Math. Soc. \textbf{17} (1966), 413--415, \href{https://doi.org/10.1090/S0002-9939-1966-0203464-1}{doi:10.1090/S0002-9939-1966-0203464-1}, \href{https://home.agh.edu.pl/~rudol/Operat/DouglasFactorizationLemma.pdf}{original paper}.
\bibitem{HILL081} P. Fillmore, J. Williams, On operator ranges, Advances in Mathematics \textbf{7}(3) (1971), 254--281, \href{https://doi.org/10.1016/s0001-8708(71)80006-3}{doi:10.1016/s0001-8708(71)80006-3}, \href{https://home.agh.edu.pl/~rudol/Operat/FilmoreWilliams.pdf}{examined version}.
\bibitem{HILL082} A. Berenstein, N. Cuervo Ovalle, I. Goldbring, Model theory of Hilbert spaces expanded by normal operators, The Bulletin of Symbolic Logic (2026), 1--36, \href{https://doi.org/10.1017/bsl.2026.10176}{doi:10.1017/bsl.2026.10176}, \href{https://www.math.uci.edu/~isaac/Model_theory_of_normal_operators-2.pdf}{examined version}.
\bibitem{HILL083} J. M. Dunn, L. S. Moss, Z. Wang, Editors' Introduction: The Third Life of Quantum Logic: Quantum Logic Inspired by Quantum Computing, Journal of Philosophical Logic \textbf{42}(3) (2013), 443--459, \href{https://doi.org/10.1007/s10992-013-9273-7}{doi:10.1007/s10992-013-9273-7}, \href{https://web.math.ucsb.edu/~zhenghwa/data/research/pub/Thirdlife-13.pdf}{examined version}.
\bibitem{HILL084} G. Chevalier, Automorphisms of an orthomodular poset of projections, International Journal of Theoretical Physics \textbf{44}(7) (2005), 985--998, \href{https://doi.org/10.1007/s10773-005-7075-6}{doi:10.1007/s10773-005-7075-6}, \href{https://arxiv.org/pdf/math/0211461}{examined version}.
\bibitem{HILL085} O. Brunet, An intrinsic topology for orthomodular lattices, 2007, \href{https://doi.org/10.1007/s10773-007-9400-8}{doi:10.1007/s10773-007-9400-8}, \href{https://arxiv.org/pdf/quant-ph/0702025v1}{examined version}.
\bibitem{HILL086} C. Dietzel, W. Rump, The paraunitary group of a von Neumann algebra, Bulletin of the London Mathematical Society \textbf{54}(4) (2022), 1220--1231, \href{https://doi.org/10.1112/blms.12621}{doi:10.1112/blms.12621}, \href{https://doi.org/10.1112/blms.12621}{examined version}.
\bibitem{HILL087} J. Hamhalter, Dye's theorem for tripotents in von Neumann algebras and JBW*-triples, Banach Journal of Mathematical Analysis \textbf{15}(3) (2021), 49, \href{https://doi.org/10.1007/s43037-021-00134-w}{doi:10.1007/s43037-021-00134-w}, \href{https://arxiv.org/pdf/2101.08302v1}{examined version}.
\bibitem{HILL088} J. Hamhalter, Dye\'s theorem and Gleason\'s theorem for AW$^*$-algebras, J. Math. Anal. Appl. \textbf{422}(2) (2015), 1103--1115, \href{https://doi.org/10.1016/j.jmaa.2014.09.040}{doi:10.1016/j.jmaa.2014.09.040}, \href{https://arxiv.org/pdf/1408.4597}{examined version}.
\bibitem{HILL089} J. Paseka and T. Vetterlein, Categories of Orthosets and Adjointable Maps, International Journal of Theoretical Physics \textbf{64}(6) (2025), 164, \href{https://doi.org/10.1007/s10773-025-06031-4}{doi:10.1007/s10773-025-06031-4}, \href{https://arxiv.org/pdf/2501.04482}{primary text}.
\bibitem{HILL090} J. Paseka, T. Vetterlein, Dagger categories of orthosets and the complex Hilbert spaces, Journal of Mathematical Analysis and Applications \textbf{566}(1) (online 2026; assigned 2027 issue), 131050, \href{https://doi.org/10.1016/j.jmaa.2026.131050}{doi:10.1016/j.jmaa.2026.131050}, \href{https://arxiv.org/pdf/2510.24513}{examined version}.
\bibitem{HILL091} M. Mori, Isometries between projection lattices of von Neumann algebras, Journal of Functional Analysis \textbf{276}(11) (2019), 3511--3528, \href{https://doi.org/10.1016/j.jfa.2018.10.011}{doi:10.1016/j.jfa.2018.10.011}, \href{https://arxiv.org/pdf/1805.04660}{examined version}.
\bibitem{HILL092} C. Herrmann, Test sets for tautologies in modular quantum logic, arXiv:2002.12452v1 (2020), \href{https://arxiv.org/pdf/2002.12452v1}{examined version}.
\bibitem{HILL093} S. Gudder, Sequential products of quantum measurements, arXiv:2108.07925v1 (2021), \href{https://arxiv.org/pdf/2108.07925v1}{examined version}.
\bibitem{HILL094} W. Liu, J. Wu, The Uniqueness Problem of Sequence Product on Operator Effect Algebra E(H), J. Phys. A: Math. Theor. \textbf{42} (2009), 185206, \href{https://doi.org/10.1088/1751-8113/42/18/185206}{doi:10.1088/1751-8113/42/18/185206}, \href{https://arxiv.org/pdf/0812.0630v3}{examined version}.
\bibitem{HILL095} N. D. Megill and M. Pavi\v{c}i\'{c}, Deduction, ordering, and operations in quantum logic, Foundations of Physics \textbf{32} (2002), 357--378, \href{https://doi.org/10.1023/a:1014857228326}{doi:10.1023/a:1014857228326}, \href{https://arxiv.org/pdf/quant-ph/0108074}{primary text}.
\bibitem{HILL096} L. Hogben, K. Palmowski, D. Roberson, S. Severini, Orthogonal representations, projective rank, and fractional minimum positive semidefinite rank: connections and new directions, The Electronic Journal of Linear Algebra \textbf{32} (2017), 98--115, \href{https://doi.org/10.13001/1081-3810.3102}{doi:10.13001/1081-3810.3102}, \href{https://arxiv.org/pdf/1502.00016}{examined version}.
\bibitem{HILL097} P. Wocjan, C. Elphick, Spectral lower bounds for the orthogonal and projective ranks of a graph, The Electronic Journal of Combinatorics \textbf{26}(3) (2019), P3.45, \href{https://doi.org/10.37236/8183}{doi:10.37236/8183}, \href{https://arxiv.org/pdf/1806.02734}{examined version}.
\bibitem{HILL098} L. Man\v{c}inska, D. E. Roberson, Quantum homomorphisms, Journal of Combinatorial Theory, Series B \textbf{118} (2016), 228--267, \href{https://doi.org/10.1016/j.jctb.2015.12.009}{doi:10.1016/j.jctb.2015.12.009}, \href{https://arxiv.org/pdf/1212.1724}{examined version}.
\bibitem{HILL099} D. P. DiVincenzo, T. Mor, P. W. Shor, J. A. Smolin, B. M. Terhal, Unextendible product bases, uncompletable product bases and bound entanglement, Commun. Math. Phys. \textbf{238} (2003), 379--410, \href{https://doi.org/10.1007/s00220-003-0877-6}{doi:10.1007/s00220-003-0877-6}, \href{https://arxiv.org/pdf/quant-ph/9908070v3}{examined version}.
\bibitem{HILL100} M. Ozawa, Transfer principle in quantum set theory, Journal of Symbolic Logic \textbf{72}(2) (2007), 625--648, \href{https://doi.org/10.2178/jsl/1185803627}{doi:10.2178/jsl/1185803627}, \href{https://arxiv.org/pdf/math/0604349v2}{examined version}.
\bibitem{HILL101} M. Ozawa, Quantum set theory extending the standard probabilistic interpretation of quantum theory, New Generation Computing \textbf{34}(1-2) (2016), 125--152, \href{https://doi.org/10.1007/s00354-016-0205-2}{doi:10.1007/s00354-016-0205-2}, \href{https://arxiv.org/pdf/1504.06838v3}{examined version}.
\bibitem{HILL102} C. Heunen and B. Jacobs, Quantum Logic in Dagger Kernel Categories, Order \textbf{27}(2) (2010), 177--212, \href{https://doi.org/10.1007/s11083-010-9145-5}{doi:10.1007/s11083-010-9145-5}, \href{https://arxiv.org/pdf/0902.2355}{primary text}.
\bibitem{HILL103} J. Paseka, T. Vetterlein, Adjointable maps between linear orthosets, Journal of Mathematical Analysis and Applications \textbf{550}(1) (2025), 129494, \href{https://doi.org/10.1016/j.jmaa.2025.129494}{doi:10.1016/j.jmaa.2025.129494}, \href{https://arxiv.org/pdf/2501.06105}{examined version}.
\end{thebibliography}
\end{document}


\maketitle
\begin{abstract}
This companion supplies explicit arguments for six groups of results summarized in the Hilbert-lattice survey. The parts concern respectively compact perturbations, marked angle measures, ultraproduct defects, exact marked operator-algebra reconstruction, entanglement-assisted zero-error capacities of qubit measurement spans, and finite orthomodular-poset representation levels. The local theorem numbering is retained within each part. The elementary finite-witness and dimension-spectrum proofs in the survey itself are not repeated. Background theorems and limitations are stated explicitly; no claim of priority for the underlying classical results is made.
\end{abstract}
\noindent\textbf{Usage.} Cite the survey together with this companion, specifying the part and local theorem or section number. In Part VI the finite example is accompanied by an exact enumeration and rank-verification script.
\setcounter{tocdepth}{1}
\tableofcontents

\clearpage
\part{Compact perturbations and essential codimension}\label{part-005}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}

\paragraph{Summary.}
For two valuations of arbitrary finite ortholattice terms on a separable infinite-dimensional complex Hilbert space, assume corresponding input projections differ by compact operators. Compactness at every subterm is equivalent to explicit two-sided alignment of positive spectral windows tending to zero at the binary nodes. This criterion is necessary and sufficient even in the absence of closed algebraic sums. For compactly related subterms we derive a Fredholm-index transport formula in terms of the polar partial isometries of addition maps, without requiring the complementary lattice operation to be compactly related. If both meet and join are compactly related, closed sums force additivity of their essential codimensions. We prove this is the only universal local integer constraint in the closed case, while in the nonclosed case every quadruple of input and output codimensions is realizable even with compact preservation of every two-variable lattice term. Equal scalar angle spectra do not replace the alignment condition.

\section{Conventions and scope}
Let $H=\ell^2(\mathbb C)$, identifying it freely with an orthogonal sum of finitely or countably many Hilbert spaces of the same total Hilbert dimension. All projections are orthogonal; we write their ranges and their projections interchangeably for lattice operations: meet is intersection, join is the \emph{closed} linear span and complement is orthogonal complement. We write $P\sim_c\bar P$ for $P-\bar P\in\K$. The essential norm is distance to $\K$. No congruence property of $\sim_c$ is presumed.

For compactly related projections write
\[
 e(P,\bar P)=\ind(\bar P|_{\ran P}:\ran P\longrightarrow\ran\bar P).
\]
This is the Brown--Douglas--Fillmore (BDF) essential codimension with the indicated orientation. It is defined whenever $P\sim_c\bar P$, including finite-dimensional and zero ranges. The index is kernel dimension minus cokernel dimension. In particular it is $\rank P-\rank\bar P$ in finite dimension. The compressions $P|_{\ran\bar P}$ and $\bar P|_{\ran P}$ are inverses modulo compact operators, so these maps are Fredholm.

The task is to give exact angle or closed-range conditions under which compactly related input valuations have compactly related values at \emph{all} subterms, and to determine what child and parent essential codimensions are constrained by the input integers. We give a recursive local criterion and integer transport rule, and sharp realizability showing precisely the universal binary-node index restrictions. Special identities between particular terms can, of course, impose additional global constraints.

\section{An operator model for essential angles}
Fix any free ultrafilter $\omega$ on $\mathbb N$. Let $H^\omega$ be the Hilbert-space ultrapower, the bounded sequences modulo those whose norms have ultralimit zero, with inner product the ultralimit of inner products. Write $H_\#=H^\omega\ominus H$, where $H$ is embedded by constant sequences; thus the elements of $H_\#$ are classes $[x_n]$ of bounded sequences weakly converging to zero along $\omega$. Every constant bounded operator $T\in B(H)$ induces $T_\#$ on $H_\#$, since both $T$ and its adjoint preserve this subspace.

\begin{lemma}\label{p005-essrep}
The map $T\mapsto T_\#$ is a unital $*$-homomorphism with kernel $\K$, and
\[
 \|T_\#\|=\|T\|_\ess.
\]
\end{lemma}
\begin{proof}
All algebra operations follow from application to representatives. A finite-rank operator takes bounded weakly null sequences along $\omega$ to norm-null sequences along $\omega$; approximation gives the same for every compact operator. Thus the norm is at most $\|T\|_\ess$. Fix finite-rank projections $F_n$ onto the spans of the first $n$ vectors of an orthonormal basis. Since $TF_n$ is compact, $\|T(I-F_n)\|\ge\|T\|_\ess$. Choose unit vectors $x_n\in\ran(I-F_n)$ with $\|Tx_n\|\ge\|T\|_\ess-1/n$. This is a weakly null sequence and its class has norm one. The reverse bound follows. The compact ideal is norm closed.
\end{proof}

\section{Exact compactness gate at a binary node}
Suppose now $P\sim_c\bar P$ and $Q\sim_c\bar Q$. Define
\[
 L=I-PQP,\quad \bar L=I-\bar P\bar Q\bar P,
 \qquad M=P\wedge Q,\quad \bar M=\bar P\wedge\bar Q.
\]
Here $M$ projects onto $\ker L$: a vector fixed by $PQP$ belongs to both projection ranges, by equality in the projection norm inequality. Both $L$ and $\bar L$ are positive, and $L-\bar L$ is compact by multiplication of bounded operators. For $k\ge2$ put
\[
 A_k=\mathbf1_{(0,1/k)}(L),\qquad B_k=\mathbf1_{(0,1/k)}(\bar L).
\]
These spectral windows exclude the exact nullspaces. They isolate the positive squared sines of the small principal angles; in particular $P^\perp H$, where $L=I$, does not contribute.

\begin{theorem}[Necessary and sufficient two-sided tail alignment]\label{p005-compactgate}
$M\sim_c\bar M$ holds if and only if for every integer $l\ge2$ both
\begin{align}
 \lim_{k\to\infty}\|(I-B_l)A_k\|_\ess&=0,\label{p005-gatea}\\
 \lim_{k\to\infty}\|(I-A_l)B_k\|_\ess&=0.\label{p005-gateb}
\end{align}
Replacing $P,Q,\bar P,\bar Q$ by their complements gives exactly the criterion for $P\vee Q\sim_c\bar P\vee\bar Q$. The two conditions compare the directions of the tails, not just their individual spectral sets.
\end{theorem}
\begin{proof}
In the essential ultrapower define
\[
 D=\bigcap_{k\ge2}\ran(A_k)_\#,
 \qquad
 \bar D=\bigcap_{k\ge2}\ran(B_k)_\# .
\]
The identities
\[
 \mathbf1_{[0,1/k)}(L)=M+A_k,\quad
 L\ge k^{-1}(I-M-A_k),\quad 0\le LA_k\le k^{-1}A_k
\]
hold by spectral calculus. Passing them to $H_\#$ (only via the operator homomorphism, not an interchange of discontinuous spectral functions) gives
\[
 \ker L_\#=\ran M_\#\oplus D.
\]
The barred version is identical. Since $L_\#=\bar L_\#$, the decomposition is inside the same kernel subspace, and Lemma~\ref{p005-essrep} implies
\[
 M-\bar M\in\K\quad\Longleftrightarrow\quad D=\bar D.
\]

We prove that $D\subseteq\bar D$ is equivalent to \eqref{p005-gatea}. If the condition holds, then for $x\in D$ and fixed $l$,
\[
 \|(I-B_l)_\# x\|
 \le\|(I-B_l)A_k\|_\ess\|x\|\to0,
\]
so $x\in\ran(B_l)_\#$ for every $l$. Conversely suppose the condition fails for some $l$. The essential norms on the left are decreasing in $k$ since the $A_k$ are nested; hence they have a common positive lower bound $\delta$ for all $k$. Let $e_1,e_2,\ldots$ be an orthonormal basis. For each $k$ choose a unit $y_k$ orthogonal to $\operatorname{span}\{A_ke_1,\ldots,A_ke_k\}$ such that
\[
 \|(I-B_l)A_k y_k\|\ge\delta/2.
\]
This choice exists because restriction away from any finite-dimensional subspace does not decrease the essential norm. Put $x_k=A_k y_k$, so $x_k$ is bounded, orthogonal to the first $k$ basis vectors, and belongs to $\ran A_k$. Its class is in $D$ by nesting and weak nullity, but not in $\ran(B_l)_\#$, a contradiction to inclusion. The symmetric argument proves the other inclusion equivalent to \eqref{p005-gateb}. De Morgan and the fact that complementation negates projection differences give the assertion for joins.
\end{proof}

\begin{corollary}[Closed-sum status]\label{p005-closedgate}
$D=\{0\}$ if and only if $\ran P+\ran Q$ is algebraically closed, equivalently the cosine $c(P,Q)$ of the Friedrichs angle is strictly less than $1$. If the two input pairs have closed sums then their meets and joins are compactly related. If exactly one pair has closed sum, neither their meets nor their joins is compactly related.
\end{corollary}
\begin{proof}
The reduced product $PQP-M$ is positive on $M^\perp$ with norm $c(P,Q)^2$. Indeed it is $(P-M)(Q-M)(P-M)$, whose norm is the squared norm of $(Q-M)(P-M)$; the latter is the Friedrichs cosine by definition using the two reduced unit balls. The cosine is zero if a reduced subspace vanishes. Hence $c<1$ is equivalent to a gap of $L$ away from zero on $M^\perp$. In that case $A_k=0$ for large $k$ and $D=0$. Conversely if there is no gap, every positive window has infinite rank: finite rank for any one window would give a positive lower bound on that finite-dimensional strictly positive part and on the remaining spectral part. Choose a unit vector in each $\ran A_k$ perpendicular to the first $k$ basis vectors. Its class is nonzero and lies in every $\ran(A_k)_\#$, giving $D\ne0$.

To see the classical closed-sum equivalence directly, remove the common intersection and consider addition on the remaining two subspaces. The sum map is injective there. Its norm is bounded below exactly when $c<1$: the lower bound follows from
$\|u+v\|^2\ge(1-c)(\|u\|^2+\|v\|^2)$,
and if $c=1$ choose unit vectors with real inner product tending to $-1$ to disprove boundedness below. The bounded inverse theorem completes the assertion. Finally, the Friedrichs cosine of the complementary pair is the same: standard two-subspace decomposition into the four joint Boolean sectors and generic angle block gives the same reduced nonzero cosine-squared spectrum for both pairs. Thus Theorem~\ref{p005-compactgate} yields the meet and join assertions, for both closed and mixed status.
\end{proof}

\paragraph{Why separate angle signatures cannot work.}
On $K\oplus K$, $K=\ell^2$, take $P$ the horizontal axis. Let $D_0$ on $K$ vanish on the even basis vectors and multiply the $n$th odd basis vector by $1/n$; let $D_1$ be obtained from $D_0$ by swapping odd and even basis vectors. Set $Q_i$ to be the projection onto $\operatorname{graph}(D_i)$. Both $D_i$ are compact; the graph projection formula in Section~\ref{p005-examples} shows $Q_i-P$ compact, so $Q_0\sim_c Q_1$. The pair $(P,Q_0)$ is unitarily equivalent to $(P,Q_1)$ by the doubled permutation, so their individual angle spectra, multiplicities, signed-intersection dimensions and closed-sum status coincide. Yet their meets are the orthogonal infinite-dimensional even and odd subspaces inside the horizontal axis; the difference of these projections is not compact. Taking $Q_0$ in both valuations instead preserves all term values. Thus even complete separate angle data cannot decide the stability of the meet. The relative position in \eqref{p005-gatea}--\eqref{p005-gateb} is indispensable.

\section{Fredholm index transport without closed sums}
The following basic index rules will be used. Orthogonal sums of compactly related projections have additive essential codimensions: when $R_1R_2=\bar R_1\bar R_2=0$ and $R_i\sim_c\bar R_i$, the map $\bar R_1+\bar R_2$ restricted to $\ran(R_1+R_2)$ has compact off-diagonal blocks and Fredholm diagonal blocks. Thus its index is the sum. Complementation therefore changes the sign of the index. These arguments apply in a fixed ambient Hilbert space or an orthogonal direct sum.

For a pair $P,Q$, let
\[
 S=[P\quad Q]:H\oplus H\longrightarrow H,\qquad S(x,y)=Px+Qy.
\]
Let $V$ be its canonical polar partial isometry, so $S=V|S|$ with $\ker V=\ker S$. Put $J=P\vee Q$. The initial and final projections of $V$ are
\begin{equation}\label{p005-supports}
 R=V^*V=P\oplus Q-I_-MI_-^*,\qquad VV^*=J,
 \qquad I_-z=2^{-1/2}(z,-z).
\end{equation}
Indeed the kernel of the restricted addition on $\ran P\oplus\ran Q$ is precisely the anti-diagonal of the common intersection; its orthogonal complement is the initial space. The final space is the closure of the sum, whether or not that sum is closed.

Use barred letters for the other pair.

\begin{theorem}[Exact per-node index transport]\label{p005-transport}
Assume $P\sim_c\bar P$, $Q\sim_c\bar Q$ and write $a=e(P,\bar P)$, $b=e(Q,\bar Q)$.
If $M\sim_c\bar M$, the canonical map
\[
 T=\bar V V^*|_{\ran J}:\ran J\to\ran\bar J
\]
is Fredholm even when $J-\bar J$ is not compact, and
\begin{equation}\label{p005-meetindex}
 e(M,\bar M)=a+b-\ind T.
\end{equation}
If instead the join is compactly related, let $V_c,\bar V_c$ be the polar partial isometries of the complementary pairs' addition maps. Then
\begin{equation}\label{p005-joinindex}
 e(J,\bar J)=a+b+\ind\bigl(\bar V_c V_c^*|_{\ran M^\perp}:\ran M^\perp\to\ran\bar M^\perp\bigr).
\end{equation}
These formulas need no compactness assumption on the companion operation.
\end{theorem}
\begin{proof}
If the meets are compactly related, \eqref{p005-supports} gives $R\sim_c\bar R$. On initial and final spaces the restricted polar partial isometries are surjective isometries. Consequently $T$ is unitarily equivalent, with one unitary on each side, to $\bar R|_{\ran R}:\ran R\to\ran\bar R$. This is Fredholm with index $e(R,\bar R)$. By orthogonal additivity on the decomposition of $P\oplus Q$ in \eqref{p005-supports},
\[
 a+b=e(P\oplus Q,\bar P\oplus\bar Q)=e(R,\bar R)+e(M,\bar M).
\]
Here the fixed isometry $I_-$ identifies the anti-diagonal index with that of $M$. This proves \eqref{p005-meetindex}. Apply it to the complementary pair, whose meet is $J^\perp$ and whose join is $M^\perp$, and change the signs of the input indices and the output index to obtain \eqref{p005-joinindex}.
\end{proof}

\begin{corollary}[Joint index defect and its disappearance]\label{p005-joint}
If $M\sim_c\bar M$ and $J\sim_c\bar J$, then
\begin{equation}\label{p005-defect}
 e(M,\bar M)+e(J,\bar J)=a+b-\kappa,
 \qquad \kappa=\ind(J\bar V V^*|_{\ran J}:\ran J\to\ran J).
\end{equation}
If the two algebraic sums are closed, $\kappa=0$.
\end{corollary}
\begin{proof}
The displayed operator is the composition of $T$ with $J|_{\ran\bar J}$, whose index is $-e(J,\bar J)$. This gives \eqref{p005-defect} by additivity of Fredholm indices under composition. In the closed case both addition maps have closed range. Their positive operators $S^*S$ and $\bar S^*\bar S$ have a uniform positive gap away from zero on their initial spaces, by the bounded inverse theorem. Choose a single continuous function $f$ on the compact interval containing both spectra, equal to $t^{-1/2}$ on both positive spectra and with $f(0)=0$. Then $V=Sf(S^*S)$, $\bar V=\bar S f(\bar S^*\bar S)$. Since $\bar S-S$ is compact, polynomial approximation in continuous functional calculus gives $\bar V-V$ compact. Hence $J\bar V V^*|_{\ran J}$ is identity plus compact on $\ran J$, with zero index.
\end{proof}

\section{Sharp classification of the possible local integers}
\label{p005-examples}
\begin{theorem}\label{p005-sharp}
Write
\[
 (a,b,m,j)=(e(P,\bar P),e(Q,\bar Q),e(P\wedge Q,\bar P\wedge\bar Q),
 e(P\vee Q,\bar P\vee\bar Q)).
\]
Among valuations with compact preservation of \emph{all} finite two-variable lattice terms, the following classes occur exactly:
\begin{enumerate}[label=(\alph*)]
\item both algebraic sums closed: all $(a,b,m,j)\in\mathbb Z^4$ with $m+j=a+b$;
\item both algebraic sums nonclosed: all $(a,b,m,j)\in\mathbb Z^4$ without any integer restriction.
\end{enumerate}
In particular even in the closed case neither meet nor join index individually is determined by the input indices. No bound on the joint defect in the nonclosed case follows from the input indices, even if both input indices vanish.
\end{theorem}
\begin{proof}
Necessity in (a) follows from Corollary~\ref{p005-joint}. Mixed closed/nonclosed status is impossible by Corollary~\ref{p005-closedgate}.

For realizability in (a), first use disjoint finite-dimensional one-dimensional sectors. On the sectors for $a$, toggle $P$ from $1$ to $0$ or the reverse, with $Q=\bar Q=0$, using $|a|$ sectors and the sign prescribed by $a$. This contributes exactly $(a,0,0,a)$. Toggle $Q$ similarly with the other projection zero, achieving total $(a,b,0,a+b)$. In a two-dimensional sector take $P=\bar P$ a line, and $Q$ another (nonorthogonal) line, $\bar Q=P$. This gives $(0,0,-1,1)$ since the ranks of both inputs are unchanged, the meet gains a line, and the join loses a line. Reversing the two valuations gives $(0,0,1,-1)$. Add as many such sectors as required to achieve $m$, and therefore the specified $j=a+b-m$. Finally append an identical infinite-dimensional generic pair in both valuations, for example the horizontal axis and the graph of the identity on $\ell^2\oplus\ell^2$, so the ambient space is isomorphic to $H$ and both sums are closed. All terms are computed on reducing blocks; the difference is confined to the fixed finite-dimensional block.

For (b), on $K\oplus K$ with $K=\ell^2$ use again the horizontal projection $P=\bar P$ and graph projections $Q$ and $\bar Q$ of compact operators $D_{k,l}$ and $D_{k',l'}$ respectively. In chosen orthonormal bases $(e_i)$, $(f_i)$ of the domain and codomain, set
\[
 D_{k,l} e_i=0\ (1\le i\le k),\qquad
 D_{k,l}e_{k+n}=n^{-1} f_{l+n}\quad(n\ge1).
\]
Here $k,l$ are arbitrary nonnegative integers. The kernel has dimension $k$, the orthogonal complement to its range closure has dimension $l$, and its range is not closed. For any bounded $D$, the graph projection has matrix
\[
 Q_D=\begin{pmatrix}
 (I+D^*D)^{-1}&(I+D^*D)^{-1}D^*\\
 D(I+D^*D)^{-1}&D(I+D^*D)^{-1}D^*
 \end{pmatrix}.
\]
If $D$ is compact then $Q_D-P$ is compact. Moreover $e(Q_D,P)=0$: the horizontal-coordinate map from the graph to the horizontal axis is a bounded isomorphism. More explicitly, for any two compact $D,D'$ the map $Q_{D'}P|_{\ran Q_D}$ is the composition of bounded isomorphisms (the second is adjoint to the horizontal coordinate map of the second graph); it differs compactly from $Q_{D'}|_{\ran Q_D}$ because $(I-P)Q_D$ is compact. Hence $e(Q_D,Q_{D'})=0$.

The horizontal meet with the graph is $(\ker D)\oplus0$ and the join is $K\oplus\overline{\ran D}$. Thus for the two graph pairs the four indices are
\[
 (0,0,k-k',l'-l).
\]
Their meets and joins are automatically compactly related, and the sums are genuinely nonclosed. To check every finite term, the four signed intersections of each horizontal/graph pair give four mutually orthogonal reducing sectors: the two mixed-sign intersections vanish, and the other two have finite dimensions $k,l$. Their orthogonal complement reduces the pair and all four signed intersections there vanish. As a result the generic restrictions of the pair and their complements form the standard six-element $MO_2$ (any distinct middle elements have zero meet and full join). Both generic spaces are nonzero, indeed infinite-dimensional. The term table on each nonzero generic sector is therefore identical in the two valuations. Generic restrictions of the projections and of their relative complements differ compactly between the valuations, because removing the scalar sectors changes each projection only by finite rank. The same is true of the generic bounds. All finite term comparisons consequently differ compactly, after also accounting for the finite-dimensional scalar sectors. Finally append the finite-dimensional one-dimensional input toggles from the closed case to realize $a,b$. Choose the four nonnegative integers $k,k',l,l'$ with
$k-k'=m$ and $l'-l=j-a-b$.
Such choices exist for all $m,j,a,b\in\mathbb Z$. These toggles neither change the graph block's nonclosed-sum status nor disturb compact preservation of any term, completing (b).
\end{proof}

\section{Finite-term recursion and scope}
Given two valuations with compactly related corresponding generator projections, traverse any finite collection of term trees. Leaves and constants are compactly related by hypothesis; complementation preserves compactness and changes the sign of the index. At every binary node whose children are compactly related, Theorem~\ref{p005-compactgate} is an exact test in terms of those child projections, using the complementary pair for joins. If a node fails the gate, preservation of \emph{all} subterms has already failed. If it passes, Theorem~\ref{p005-transport} transports the two input indices and computes the new index using the displayed local Fredholm comparison, which is additional operator data, not determined by the input integers. This yields a necessary and sufficient criterion for preservation at every node and the exact index at each passing node, requiring neither numerical guesswork nor a Fredholm hypothesis on the other lattice operation. Theorem~\ref{p005-sharp} shows that no stronger universal local restrictions on the output integers exist in terms only of the input integers and the closed-sum status. This is not a claim that all syntactically related output indices in every term family can be chosen independently. It also does not give a terminating finite numerical algorithm for arbitrary operators; the criterion includes spectral projections and essential norms.

\paragraph{Related literature.}
The BDF invariant is classical~\cite[Definition 1.1]{p005-LN}; the Fredholm projection-pair formula and standard two-projection results are in Kaftal--Loreaux~\cite[Sect.~2, especially Prop.~2.6--2.7]{p005-KL}. The Friedrichs-angle norm identity and closed-sum threshold are classical~\cite[Theorems 2.14--2.15]{p005-angles}; the two-projection decomposition is Halmos's~\cite[Theorem 2]{p005-halmos}. These inputs concern one pair of projections; we do not claim priority for them. Here four input projections are compared through the two essential spectral tails, and the polar addition-map comparison gives the index-transport formula and exact realized quadruples.

Higuchi's earlier finite-perturbation theorem~\cite[Lemma~1, main theorem]{p005-finitepert} uses the different congruence of finite codimensional intersection; it does not identify compact perturbations with those finite perturbations. Its proof explicitly uses the two-generator Boolean and $MO_2$ decomposition that is also useful here. The actual-range paper~\cite[Theorem~1.1]{p005-ranges} treats fixed charts and qualitative projection tests, not this compact-perturbation gate or the essential-codimension transport. The comprehensive Hilbert-lattice manuscript (24 Dec.~2026, v0.1.1, Hexagon 2612.07242v1, especially Sects.~3--8 and its finite-perturbation discussion) likewise addresses different witness and finite-perturbation boundaries. Part III supplies a spectral-window ultraproduct method for coordinatewise discrepancies; the present theorem applies instead to the essential ultrapower of a fixed space to detect compactness and then introduces index transport. These are distinct mathematical statements. Global priority of the cross-tail formulation, polar index transport and sharp simultaneous classification has not been established by the checked literature.

\clearpage
\part{Marked lattice equivalence and angle measures}\label{part-006}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}

\paragraph{Summary.}
We construct irreducible triples of Hilbert-space projections realizing precisely the same marked ortholattice of closed subspaces. Their marked unitary-equivalence types encode every Borel probability measure on an interval. In particular, one designated pair can have simple purely absolutely continuous, singular continuous, or pure point angle spectrum on the very same interval. The statement concerns lattice operations, not equality of all tests in an enriched operator language.

\paragraph{Conjecture and conventions.} We ask whether genuinely three-generated marked Hilbert lattices can agree on the zero, equality and inclusion tests for \emph{all} finite ortholattice terms but disagree on the three spectral types of a designated angle operator, with the same common-atom and kernel conditions. A meet is intersection, a join is closed linear span and complement is orthogonal complement. We study the generic cosine-squared operator $PQP|_{PH}$, not $PQP$ on all of $H$, which has an extraneous zero eigenspace $P^\perp H$. The angle itself is obtained by the diffeomorphism $u\mapsto\arccos\sqrt u$ on the closed interval used below. Representations are on real or complex Hilbert spaces with linear isometries over the given field. Irreducibility means no nontrivial common \emph{reducing} subspace for the orthogonal projections; it does not mean transitivity of an arbitrary family of uncomplemented subspaces.

\begin{theorem}\label{p006-thm}
For every Borel probability $\mu$ on $[1,2]$ there is a triple $(P_\mu,Q_\mu,R_\mu)$ of orthogonal projections with these properties.
\begin{enumerate}[label=(\roman*)]
\item Their ranges generate the eight-element bounded ortholattice $MO_3$ (three complementary pairs). The labelled operation tables do not depend on $\mu$. Every pair of distinct noncomplementary proper elements is even a pair of algebraic direct-sum complements. None of the three labels belongs to the subortholattice generated by the other two.
\item The common commutant is the scalars. In particular the construction is not a direct sum of smaller three-projection representations.
\item On $P_\mu H$, the cosine-squared operator $P_\mu Q_\mu P_\mu$ has simple maximal spectral measure $g_*\mu$, where $g(t)=(1+t^2)^{-1}$. The four signed intersections of the designated pair are zero. The coordinate-axis dimensions match across the three infinite-dimensional examples below.
\item The labelled triples for $\mu,\nu$ are unitarily equivalent (orthogonally equivalent over the reals) if and only if $\mu=\nu$ as \emph{measures}, not just as measure classes.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $K=L^2([1,2],\mu)$, $H=K\oplus K$, $A=M_t$, $e(t)=1$ and $E$ the rank-one orthogonal projection onto $\mathbb Fe$. Put $B=4I+E$. Take $P,Q,R$ to be the orthogonal projections onto the horizontal axis, $\Gr A$ and $\Gr B$, respectively. Both $A$ and $B$ are bounded positive invertibles: $I\le A\le2I$, $4I\le B\le5I$. For each bounded selfadjoint invertible $S$, $\Gr(S)^\perp=\Gr(-S^{-1})$, by the inner-product equation defining orthogonality.

\smallskip\noindent\emph{Lattice calculation.}
The six signed ranges are the horizontal axis (slope 0), the vertical axis and graphs of $A,-A^{-1},B,-B^{-1}$. The four finite nonzero slopes lie, respectively, in the pairwise disjoint scalar order intervals
\[
 [1,2],\quad[-1,-1/2],\quad[4,5],\quad[-1/4,-1/5].
\]
Any two finite slopes (including 0) have difference bounded strictly above or below zero and hence invertible; commutation is not needed. If $S-T$ is invertible, solving $(x,Sx)+(y,Ty)=(h,k)$ gives $x=(S-T)^{-1}(k-Th)$ and $y=h-x$, so the two graphs have zero intersection and sum $H$. The vertical axis and any graph give the unique decomposition $(h,k)=(h,Sh)+(0,k-Sh)$. All six proper elements are distinct, and together with $0,H$ they form the claimed complement-closed operation table. Two marked generators and their complements give only six of the eight elements counting $0,H$; the third cannot be recovered. Induction on arbitrary lattice terms now proves equality of all named tests, including zero, order and orthogonality.

\smallskip\noindent\emph{Angle and intertwiners.}
Write $D=(I+A^2)^{-1}=g(A)$ and $J=AD$. The graph projection is
\[
 Q=\begin{pmatrix}D&J\\J&A^2D\end{pmatrix}.
\]
Indeed the nearest graph vector to $(h,k)$ is $(x,Ax)$ with $(I+A^2)x=h+Ak$. Thus $PQP|_{PH}=M_g$. The vector $e$ is cyclic for $M_g$: $g$ is a homeomorphism of $[1,2]$ onto $[1/5,1/2]$, polynomials in $g$ are uniformly dense in continuous functions there by Stone--Weierstrass, and continuous functions are dense in $L^2(\mu)$. Its scalar spectral measure at $e$ is exactly $g_*\mu$, which is therefore maximal, with multiplicity one.

For the full commutant, commuting with $P$ gives $T=\mathrm{diag}(U,V)$. Commuting with $Q$ gives $UD=DU$ and $UJ=JV$. Since $A=g^{-1}(D)$ by continuous functional calculus, $U$ commutes with $A$, hence with the invertible $J$. Thus $V=U$. Commuting with $R$ now implies invariance of $\Gr B$ and hence $UB=BU$, equivalently $UE=EU$. Therefore $Ue=ce$ for some scalar $c$. Cyclicity and $UA=AU$ force $U=cI$ on every polynomial in $A$ applied to $e$, hence on $K$. This proves (ii).

Finally if a unitary intertwines labelled triples with subscripts $\mu,\nu$, the same diagonal-block equations read $UD_\mu=D_\nu U$, hence $UA_\mu=A_\nu U$, and $UJ_\mu=J_\nu V$, whence $U=V$. Invariance of the labelled third graph gives $UE_\mu=E_\nu U$, so $Ue_\mu=\zeta e_\nu$ with $|\zeta|=1$. For every continuous function $f$ it follows that
\[
 \int f\,d\mu
 =\langle f(A_\mu)e_\mu,e_\mu\rangle
 =\langle f(A_\nu)e_\nu,e_\nu\rangle
 =\int f\,d\nu.
\]
Here real-valued $f$ suffice for both fields. Equality of Borel probability measures follows; the converse uses the identity. This also shows that the third label stores information absent from the two-projection classification.
\end{proof}

\begin{corollary}
The existence question has an affirmative solution, with identical spectral sets and all four common signed intersections zero.
\end{corollary}
\begin{proof}
Use normalized Lebesgue measure, a sum $\sum 2^{-n}\delta_{q_n}$ at a countable dense set in $[1,2]$, and a sum $\sum 2^{-n}\sigma_n$ of non-atomic middle-thirds Cantor probabilities supported on affine Cantor copies inside the $n$th member of a countable open basis of $[1,2]$ (indices start at 1). The last measure has no atoms and is carried by a countable union of Lebesgue null sets, yet gives positive mass to every nonempty relatively open set. All three have support $[1,2]$. Since $g$ and $g^{-1}$ are Lipschitz on their respective intervals, the pushforwards have the same three contrasting types and the very same spectrum $[1/5,1/2]$. The three separable spaces are infinite-dimensional and unitarily identifiable. The zero kernels of the cosine and sine on the generic component follow also from $1/5\le D\le1/2$. The angle operator itself preserves these types since the change of variable and its inverse have bounded derivatives here.
\end{proof}

\paragraph{Prior-art boundary (not a claim of novelty).} Halmos's \emph{Two subspaces}, Trans.\ Amer.\ Math.\ Soc.\ 144 (1969), 381--389, \href{https://doi.org/10.1090/S0002-9947-1969-0251519-5}{doi:10.1090/S0002-9947-1969-0251519-5}, Theorem 2 and the ensuing commutant calculation, supplies the two-projection model. The graph formula is a known ingredient. The author's \emph{One pair of Hilbert charts with unequal joint actual ranges and identical qualitative projection tests}, \href{https://doi.org/10.5281/zenodo.25552292}{Zenodo 25552292}, main theorem, controls a richer qualitative projection language but separates joint actual ranges, not the three angle types. The author's \emph{A ternary identity for finite perturbations of two-generator Hilbert sublattices}, \href{https://doi.org/10.5281/zenodo.25566216}{Zenodo 25566216}, main theorem, treats ternary identities on finite perturbations; its proof computes the generic two-generator region $MO_2$, not the irreducible triple above. An exhaustive priority determination has not been made; no assertion of a new theorem in the international literature is intended.

\clearpage
\part{Ultraproduct defects and signed propagation}\label{part-008}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}

\paragraph{Summary.}
Given an arbitrary finite lattice-term tree and a sequence of finite-dimensional Hilbert-space valuations, we classify precisely when its coordinatewise projection evaluations agree, at every node, with the evaluations in the Hilbert-space ultraproduct. A collapsing Friedrichs angle generates an extra intersection projection; spectral-window ranks determine its dimension, and a signed noncommutative correction formula propagates such defects through the whole tree, even when subsequent defects cancel or interact. The results apply to any finite number of marks over the real or complex field. No interchange of strong limits and ultraproducts, or finite decision algorithm, is assumed.

\section{Two evaluations of one term}
Fix a free ultrafilter $\omega$ on $\mathbb N$, a sequence of nonzero finite-dimensional Hilbert spaces $H_n$ over a fixed $\mathbb K\in\{\mathbb R,\mathbb C\}$, and any finite family of projections $P_{i,n}$ on $H_n$. Write $H_\omega$ for the Hilbert-space ultraproduct: bounded vector sequences modulo those with $\omega$-limit norm zero, with norm and inner product given by ultralimits. A uniformly bounded operator sequence $T_n$ induces the operator $\lift{T_n}$ acting on representatives. This construction preserves sums, products, adjoints and identities, and
\[
 \|\lift{T_n}\|=\lim_\omega\|T_n\|.
\]
The upper bound follows by application to bounded vector sequences; the reverse follows using a unit vector attaining the operator norm in each finite-dimensional coordinate.

For each node $v$ of a finite term in $(\wedge,\vee,{}^\perp,0,1)$, denote by $R_{v,n}$ the orthogonal projection onto the term value in $L(H_n)$. Put $R_v=\lift{R_{v,n}}$. Write $P_v$ for the projection onto the actual term value in $L(H_\omega)$ with input projections $\lift{P_{i,n}}$. Define the correction $E_v=P_v-R_v$; it need not be positive or itself a projection. The problem is to detect and track nonzero $E_v$ using finite-dimensional coordinate data.

\section{The intrinsic spectral defect at a binary node}
For a meet node $v=a\wedge b$, set
\[
 (A_n,B_n,M_n)=(R_{a,n},R_{b,n},R_{v,n}).
\]
For a join node $v=a\vee b$, set
\[
 (A_n,B_n,M_n)=(I-R_{a,n},I-R_{b,n},I-R_{v,n}).
\]
In either case $M_n$ projects onto $\ran A_n\cap\ran B_n$. The sign $\sigma_v$ is $+1$ for meet and $-1$ for join. Define
\[
 T_n=A_nB_nA_n-M_n,\qquad
 S_{k,n}=\mathbf1_{(1-1/k,\,1)}(T_n)\quad(k=2,3,\ldots).
\]
These are defined solely from the coordinate evaluation. In what follows $A=\lift{A_n}$, $B=\lift{B_n}$, $M=\lift{M_n}$, $T=\lift{T_n}$, $S_k=\lift{S_{k,n}}$. Let $c_n$ be the cosine of the Friedrichs angle of $\ran A_n,\ran B_n$, i.e. the supremum of $|\langle x,y\rangle|$ over their unit balls after removing the common intersection. This convention gives $c_n=0$ when one of these reduced spaces is zero. By the two-subspace decomposition, the cosine for a pair is unchanged on replacing both subspaces by their orthogonal complements: the four joint Boolean sectors contribute zero to the reduced product, and the generic two-dimensional angle blocks for the two pairs have the same nonzero angles. Thus the complement convention at joins gives the usual Friedrichs angle of the two coordinate child subspaces as well.

\begin{lemma}\label{p008-local}
There is an orthogonal projection $D_v$ such that
\begin{align}
 D_v&=\slim_{j\to\infty}T^j
       =\slim_{k\to\infty}S_k,\label{p008-defect}\\
 \operatorname{proj}(\ran A\cap\ran B)&=M+D_v,\label{p008-localmeet}\\
 D_v\ne0&\quad\Longleftrightarrow\quad\lim_\omega c_n=1.\label{p008-gap}
\end{align}
In particular $D_v\perp M$, and this is an exact local obstruction whether or not the child terms themselves already agree.
\end{lemma}
\begin{proof}
Each $M_n$ is below $A_n,B_n$. Hence
\[
 T_n=(A_n-M_n)(B_n-M_n)(A_n-M_n)\ge0,
 \qquad \|T_n\|=\|(B_n-M_n)(A_n-M_n)\|^2=c_n^2.
\]
There is no eigenvalue $1$ for $T_n$: such a vector lies in both projection ranges and is orthogonal to their intersection. Since the coordinate spaces are finite-dimensional, $\|T_n\|<1$. We have $0\le T\le I-M$ and $TM=0$. The eigenspace at $1$ of $ABA=M+T$ is exactly $\ran A\cap\ran B$: if $ABA x=x$, then $Ax=x$, and equality in $\langle Bx,x\rangle\le\|x\|^2$ implies $Bx=x$. The converse is immediate. The spectral theorem for positive contractions now gives the first strong limit in \eqref{p008-defect} and \eqref{p008-localmeet}, with $D_v$ the projection onto $\ker(I-T)$.

For the spectral-window equality, the $S_k$ form a decreasing sequence of projections commuting with $T$. The coordinate inequality $(I-T_n)S_{k,n}\le k^{-1}S_{k,n}$ and the inequality $I-T_n\ge k^{-1}(I-S_{k,n})$ hold because eigenvalue $1$ is absent. They pass to the operator ultraproduct. Thus a vector lying in every $\ran S_k$ belongs to $\ker(I-T)$, and the second inequality puts every element of that kernel in every $\ran S_k$. Decreasing orthogonal projections converge strongly to the projection on the intersection of their ranges, proving \eqref{p008-defect}.

If $\lim_\omega c_n<1$, then $\|T\|<1$, so $D_v=0$. Conversely if $\lim_\omega c_n=1$, choose unit eigenvectors $x_n$ for the largest eigenvalues of the finite positive matrices $T_n$. Their ultraproduct class has norm one and is fixed by $T$, giving $D_v\ne0$. No passage of a coordinate spectral projection through a discontinuous functional calculus has been assumed.
\end{proof}

\begin{theorem}[Sharp whole-tree criterion]\label{p008-criterion}
The raw and actual evaluations agree at every node of a given finite term tree if and only if $\lim_\omega c_n<1$ at each binary node, with the complement convention for joins above. Equivalently for each such node there exist $\epsilon>0$ and a set of coordinates in $\omega$ on which $c_n\le1-\epsilon$. In particular, at a minimal disagreeing node (whose descendant nodes all agree), the correction is exactly $E_v=\sigma_v D_v$.
\end{theorem}
\begin{proof}
At variables and constants the evaluations agree. Complements preserve agreement. Whenever both children agree, Lemma~\ref{p008-local} says that the correction is $D_v$ for a meet, and $-D_v$ for a join (apply De Morgan). The angle criterion therefore gives sufficiency by induction and, if all nodes agree, necessity at each node. Finiteness permits one uniform gap and one $\omega$-large set for the whole tree. The same argument applies to a finite family of trees.
\end{proof}

\section{The size of an intrinsic defect}
\begin{theorem}[Exact rank profile]\label{p008-rank}
For every positive integer $r$,
\[
 \dim\ran D_v\ge r
 \iff
 \forall k\ge2:\ \{n:\rank S_{k,n}\ge r\}\in\omega.
\]
A defect has either finite dimension or dimension $2^{\aleph_0}$. The latter occurs exactly when the condition on the right holds for every $r$. All these possibilities, including every finite positive dimension, occur for pairs of finite-dimensional projections.
\end{theorem}
\begin{proof}
For fixed $k$, if the coordinate ranks are less than $r$ on an $\omega$-large set, they are at most $r-1$ there. Choose orthonormal bases for these ranges and pad them with zero vectors to length $r-1$. On the $\omega$-large set these span each range. Bounded vectors in the ranges have bounded coordinates in those bases, and the finitely many scalar coordinates admit ultralimits. Consequently $\ran S_k$ has dimension at most $r-1$ and so does $\ran D_v\subseteq\ran S_k$.

For the reverse, choose $k(n)$ tending to infinity along $\omega$ with $\rank S_{k(n),n}\ge r$ on an $\omega$-large set. For example take the largest $k\le n$ satisfying this bound, if it exists. This works because the sets of indices for each fixed $k$ are $\omega$-large and $\omega$ is free. Choose $r$ orthonormal vectors of this range at each such coordinate, zero elsewhere. For each fixed $k$ the vectors belong to $\ran S_{k,n}$ on an $\omega$-large set, by nesting. Their classes are orthonormal elements of every $\ran S_k$, hence of $\ran D_v$.

If the dimension is infinite, repeat the diagonal choice with the bound $\rank S_{k(n),n}\ge 2^{k(n)}$, possible by the first assertion. Choose that many orthonormal vectors indexed by binary strings of length $k(n)$. Each infinite binary string determines a unit vector class by taking its $k(n)$-prefix. Distinct strings yield orthogonal classes since their prefixes differ on an $\omega$-large set. All classes belong to the defect. There are at most continuum many sequences in the countable product of finite-dimensional Hilbert spaces, so the Hilbert dimension is exactly continuum.

For realization, take $d_n$ orthogonal copies of a plane, with $A_n$ the sum of the first coordinate lines and $B_n$ the sum of lines of slope $1/n$. Here $M_n=0$, and the only nonzero eigenvalue of $T_n$ is $(1+n^{-2})^{-1}$ with multiplicity $d_n$. Taking $d_n=r$ or $d_n=n$ realizes the finite dimension $r$ or continuum respectively. Taking fixed perpendicular lines gives zero defect.
\end{proof}

\section{Exact correction through arbitrary subsequent nodes}
The local projection $D_v$ measures the mismatch between combining the raw child ultraproducts and lifting the coordinate result; it need not equal the total correction once child corrections have appeared.

\begin{theorem}[Noncommutative signed propagation]\label{p008-propagate}
Every correction $E_v$ is obtained from the raw projected coordinate terms by the following recursion, which uses only bounded operator operations, spectral windows and strong limits. At variables/constants it is zero, at a complement node it is the negative of the child correction. At a binary node, use the notation above and set
\[
 \widetilde A=A+\sigma_v E_a,\qquad
 \widetilde B=B+\sigma_v E_b,\qquad
 C=ABA,\qquad \widetilde C=\widetilde A\widetilde B\widetilde A.
\]
Then
\begin{equation}\label{p008-propagation}
 E_v=\sigma_v\left[
 D_v+\slim_{j\to\infty}
 \sum_{i=0}^{j-1}\widetilde C^{\,i}(\widetilde C-C)C^{j-1-i}
 \right].
\end{equation}
The perturbation $\widetilde C-C$ is explicitly given by
\[
 (\widetilde A-A)\widetilde B\widetilde A
 +A(\widetilde B-B)\widetilde A+AB(\widetilde A-A).
\]
In particular no higher-term correction is inferred merely from the scalar sizes of earlier defects. Formula~\eqref{p008-propagation} tracks general interactions and cancellation through arbitrary finite terms, and $R_v+E_v$ is the true projection at every node.
\end{theorem}
\begin{proof}
Induct on the tree. The base and complement cases are immediate. By induction, $\widetilde A,\widetilde B$ are the actual child projections in the meet case and their complements in the join case. They are genuine orthogonal projections, so both $C$ and $\widetilde C$ are positive contractions. By the same eigenspace calculation as in Lemma~\ref{p008-local}, $\slim_j\widetilde C^j$ projects onto their common intersection. The uncorrected limit $\slim_j C^j=M+D_v$ follows from Lemma~\ref{p008-local}. For every positive integer $j$ the exact noncommutative telescoping identity
\[
 \widetilde C^j-C^j=
 \sum_{i=0}^{j-1}\widetilde C^i(\widetilde C-C)C^{j-1-i}
\]
holds. The strong limit of this sum exists since both powers have strong limits. The difference between the corrected intersection projection and $M$ is therefore the bracket in \eqref{p008-propagation}; taking its complement in the join case multiplies this difference by $-1$. Expanding the product replacement one factor at a time gives the displayed three-term expression. This proves the recursion with no commutativity assumption and no numerical-gate substitution.
\end{proof}

\paragraph{A cancellation check.}
On the constant plane over $\mathbb K$, take the lines $a_n=\mathbb K e_1$ and $b_n=\mathbb K(e_1+n^{-1}e_2)$. In $v=a\wedge b$ the raw projection is zero and the actual projection is onto $a$; hence $E_v=D_v=P_a$. At $w=v\vee c$, choose $c_n=a_n$ or choose $c_n=a_n^\perp$. In both cases the local defect at $w$ is zero, since its raw children are $0$ and $P_c$. In the first case $E_w=0$; in the second $E_w=P_a$. Thus even the same first defect and zero new intrinsic defect at the root do not determine root agreement from scalar defect information alone. The relative position of the third projection matters. The propagation formula supplies precisely this missing operator data.

\section{Related literature and scope}
The two-projection angle and alternating-projection ingredients are classical; see Knyazev--Jujunashvili--Argentati~\cite[Theorems 2.14--2.15 and Sect.~6]{p005-angles}, Halmos~\cite[Theorem 2]{p005-halmos}, and the survey of B\"ottcher--Spitkovsky~\cite[Example 3.10]{p008-survey}. The proofs here restate the necessary elementary facts independently. They use the Hilbert-space ultraproduct, not the algebraic ultraproduct of lattices; the latter obeys different preservation laws.

Higuchi's paper about actual ranges and simultaneous qualitative tests~\cite[Theorem 1.1]{p005-ranges} uses fixed Hilbert charts and finite operator languages, not this two-evaluation ultraproduct problem. The comprehensive Hilbert-lattice manuscript~\cite[Sects.~3--8, 14, 23]{p008-comprehensive} incorporates the finite-core witness theorem, the closed-sum obstruction and a quantification over finite sets of identities; in particular its cited closed-sum manuscript~\cite{p008-closed} supplies finite-witness and mutual-escape results for three-layer terms. None of these sections establishes the all-node ultraproduct criterion, the spectral-window rank profile or the above signed propagation statement. This result does not establish global priority: existing literature on ultraproducts of operators may contain related formulations. No equivalence with finite-witness existence for arbitrary infinite-dimensional identities is asserted. The recursion consists of exact operator limits, not a finite terminating numerical procedure. The first defect alone need not determine subsequent defects; the theorem transports it together with the remaining local operator data.

\part{Sharp measurement reconstruction and matrix-order thresholds}\label{part-018}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}

\paragraph{Summary.}
All scalar effects and all orders of standard sequential statistics fail to determine
even the C*-envelope of a finite-dimensional operator system: a marked Pauli system and
its transpose graph have nonisomorphic envelopes. We characterize exactly the additional
coherent-history data required for marked C*-reconstruction, using finite kernel saturation
when the generated algebra is finite dimensional, and a faithful norm profile in general.
There is no universal finite history threshold depending only on the dimension of the operator
system, even for two marked projections and faithfully separating states; a fixed
infinite-dimensional example can match every finite list of measurements in finite-dimensional
models. For arbitrary pairs of projections we give an explicit scalar-order classification,
determine precisely which spectral endpoints are masked, and prove full marked reconstruction
at matrix order two by a concrete separating pencil. The minimum common finite ambient
dimension for a scalar-order-equivalent but inequivalent two-projection system is six.
Prior C*-envelope, subhomogeneity and flat-extension theorems are explicitly credited.

\section{Model classes and statement of results}
We consider a finite-dimensional operator system with a family of completely positive
states. Given the full effect evaluations on designated sharp events and information from
sequential products of length at most \(r\), it asks for necessary and sufficient additional
data to reconstruct the smallest containing operator algebra and its measurement product.
Complete-order equivalence does not automatically identify all concrete C*-representations; the C*-envelope, multiplicative domains, and standard sequential products require separate treatment.

A concrete operator system is a unital complex selfadjoint vector subspace
\(S\subset B(H)\). Its containing generated algebra means \(A=C^*(S)\), with the inclusion
of the named elements of \(S\) fixed. This is the smallest norm-closed unital *-algebra
containing this particular concrete operator system. The intrinsic C*-envelope
\(C^*_{\rm e}(S)\) is the canonical smallest cover in the universal quotient sense, and is
determined by the full matrix order. The two coincide in particular when the system contains
unitaries generating \(A\) \cite[Prop.~5.6]{p018-Kav}. We do not conflate them for a general system.
Finite vector-space dimension of \(S\) does not imply finite dimension of \(A\).

A scalar state means a positive unital linear functional to \(\C\) (which is automatically
completely positive). A matrix state means a UCP map to \(M_n(\C)\); knowing all matrix
states at all levels is knowing substantially more than all scalar probability values.
The standard sequential effect product on a C*-algebra is
\[
                         a\circ b=a^{1/2}ba^{1/2}
                         \quad(0\le a,b\le1).
 \tag{1.1}
\]
We discuss this product, preserved by *-isomorphisms, not arbitrary axiomatic SEA
operations. 
All scalar evaluations of (1.1), including iterated products, are distinct from complex
associative moments and from the probabilities of coherent superpositions of histories.

Our results are as follows.
\begin{enumerate}
\item Without extra data, all scalar probabilities and all standard sequential products can
agree, although even the intrinsic C*-envelopes differ, with three sharp generators (Section 2).
\item With two named projections, there is a complete scalar-order classifier by corner
characters and unmasked endpoints, and a concrete matrix-order-two reconstruction theorem.
The least common ambient dimension for inequivalent two-projection systems with identical
marked scalar orders is \(6\) (Section 3).
\item For every fixed finite history length, even faithful states separating a fixed
three-dimensional operator system do not determine its generated algebra. A single infinite
containing algebra has finite-dimensional models reproducing every specified finite set of
tests, and explicit distinct finite algebras can match arbitrarily many moments (Section 4).
\item Additional oriented coherent-history probabilities with a faithful test state permit
reconstructing the complete norm profile. This gives a necessary and sufficient invariant
for marked *-isomorphism in the whole class of generated algebras. If \(A\) has complex
dimension \(D<\infty\), a finite degree at most \(2D\) suffices for the interference moment
scheme described below: the first flat word-Gram rank gives finite normal forms, and equality
of the corresponding nullspace is equivalent to marked isomorphism even against an
infinite-dimensional candidate (Section 5).
\item Complete-order data already identify the intrinsic envelope; with marked sharp
generators the containing algebra agrees with it, by established theory.
Without that generating hypothesis even full matrix-order information need not determine
the larger concrete cover (Section 6).
\end{enumerate}
Thus the finite uniform-threshold assertion is false in its stated generality,
whereas the exact additional-data question has a positive necessary-and-sufficient answer
and a constructive finite stopping criterion for finite generated algebras.

\section{All scalar sequential data can miss the envelope}
Let \(X,Y,Z\) be the usual Pauli matrices with \(XY=\mathrm{i}Z\), and
\(p_U=(I+U)/2\) for \(U=X,Y,Z\).
Define \(A=M_2(\C)\), \(S_A=A\), and
\[
 B=M_2(\C)\oplus M_2(\C),\qquad
 S_B=\{j(a)=(a,a^{\mathsf T}):a\in M_2(\C)\}.
 \tag{2.1}
\]
Here transpose is complex-linear and preserves the adjoint operation. All three
\(j(p_U)\) are projections. The map \(j\) is a unital scalar-order isomorphism:
a Hermitian matrix is positive if and only if its transpose is positive.
All specified scalar states, and indeed the full scalar state spaces, correspond.
For a density \(\rho\) on \(M_2\), use the extension to \(B\)
\[
 \widetilde\omega_\rho(b,c)=\tfrac12\tr(\rho b)+\tfrac12\tr(\rho^{\mathsf T}c).
 \tag{2.2}
\]
On \(j(a)\) this agrees with \(\tr(\rho a)\). It is faithful when \(\rho>0\).
Conversely every state on \(B\) is a weighted mixture of states of its two summands;
its restriction to \(S_B\) corresponds to a density on \(M_2\) by transposing the
density in the second component. In both directions scalar restrictions give the same
state space on the marked linear system.

The standard sequential product itself is preserved on the entire effect intervals
in (2.1). Transpose reverses products, but
\[
 (a^{1/2}ba^{1/2})^{\mathsf T}
   =(a^{\mathsf T})^{1/2}\,b^{\mathsf T}\,(a^{\mathsf T})^{1/2}.
 \tag{2.3}
\]
The equality follows by the uniqueness of the positive square root, and the palindromic
order of the three factors. Consequently every sequential expression built out of any
effects of \(S_A\), with any bracketing and any length, matches under \(j\) the corresponding
effect expression of \(S_B\), and every corresponding scalar probability agrees.
This includes the named sharp events and their complements, not just selected histories.
The effect sets themselves are in scalar order isomorphism. Nevertheless
\[
 j(X)j(Y)-\mathrm{i}j(Z)=(0,-2\mathrm{i}Z).
 \tag{2.4}
\]
Multiplication by \(j(Z)\) produces \((0,-2\mathrm{i}I)\).
Thus the algebra generated by the sharp markers in \(B\) contains the two central
summand identities. Each component then contains its Pauli generators, so
\(C^*(S_B)=B\); of course \(C^*(S_A)=A\).
Both systems contain the corresponding generating unitaries \(X,Y,Z\) or their images,
hence by the enough-unitaries theorem their generated algebras are also their C*-envelopes.
They are nonisomorphic, with complex dimensions 4 and 8, respectively.

For clarity the matrix-order distinction already appears at level two.
Writing \(e_{ij}\) for the matrix units of \(M_2\), let
\[
       C=\sum_{i,j=1}^2 e_{ij}\otimes e_{ij}
       = (|00\rangle+|11\rangle)(\langle00|+\langle11|)\ge0 .
\]
Applying \(1\otimes j\) has first component \(C\) but second component the flip
\(\sum_{i,j}e_{ij}\otimes e_{ji}\), which sends the antisymmetric vector
\((|01\rangle-|10\rangle)/\sqrt2\) to its negative.
Thus the two marked systems are not 2-order equivalent. The scalar data in this construction
are as strong as possible without matrix or oriented associative information:
the counterexample matches all scalar states and all actual sequential expressions, not
just finitely many scalar moments. Transposition is a standard obstruction at matrix level two; the graph construction here has
different abstract containing algebras and envelopes, not only reversed products.
The distinction between a scalar-positive map and a UCP map is essential.

\section{Complete marked classification for two projections}
The C*-algebra generated by two projections is a classical object: Raeburn--Sinclair
\cite[Theorem~1.3]{p018-RS} reproduce Pedersen's universal algebra as
\(2\times2\) continuous matrix functions on \([0,1]\) with diagonal endpoint values,
and give its generators as the standard angle blocks. The general theorem that
the matrix order of level \(N\) determines an \(N\)-subhomogeneous operator system
is due to Kiri \cite[Theorems~4.2,4.11]{p018-Ki}. Our aim here is more explicit:
identify exactly which of those angle data disappear at scalar level, exhibit a single
pencil detecting any missing interior spectral point, and prove the minimum common
ambient finite dimension for a counterexample.

\subsection{All possible irreducible representations}
Let \(P,Q\) be arbitrary orthogonal projections on a nonzero complex Hilbert space,
with no dimension restriction. Write \(A=C^*(I,P,Q)\).
Define the central positive contraction
\[
 T=I-(P-Q)^2=PQP+P'Q'P',
 \qquad P'=I-P,\quad Q'=I-Q .
 \tag{3.1}
\]
The latter expression follows by expansion and is block diagonal relative to \(P\).
The symmetric expression \(QPQ+Q'P'Q'\) proves that \(T\) commutes with \(Q\)
as well; positivity and \(T\le I\) follow from the orthogonal \(P,P'\) corners.
In an irreducible representation of \(A\), centrality gives \(T=tI\)
with \(0\le t\le1\). If \(0<t<1\), relative to the range of \(P\) and of \(P'\)
the image of \(Q\) has diagonal entries \(t I\) and \((1-t)I\), respectively.
For its off-diagonal entry \(R=PQP'\), idempotency of \(Q\) gives
\[
             RR^*=t(1-t)P,\qquad R^*R=t(1-t)P'.
 \tag{3.2}
\]
Neither corner is zero, since otherwise \(Q=tI\) or \(Q=(1-t)I\) would not be a
projection. Dividing \(R\) by \(\sqrt{t(1-t)}\) identifies the second corner unitarily
with the first, and gives the representation
\[
       P(t)=\begin{pmatrix}1&0\\0&0\end{pmatrix},
       \qquad Q(t)=
       \begin{pmatrix}t&\sqrt{t(1-t)}\\\sqrt{t(1-t)}&1-t\end{pmatrix}
       \tag{3.3}
\]
tensored with the identity on a common Hilbert space. Irreducibility forces that space
to be one dimensional: otherwise projection onto a proper nonzero subspace of
the common factor commutes with both generators. Conversely the displayed matrices
generate \(M_2\), by extracting their nonzero off-diagonal corner, and are irreducible.

For \(t=0,1\), (3.2) gives zero off-diagonal entry. At zero \(Q=P'\),
at one \(Q=P\); irreducibility leaves a one-dimensional character.
In the sign notation \(X=2P-I,Y=2Q-I\), these are the characters
\[
                \Gamma\subseteq\{(-1,-1),(-1,1),(1,-1),(1,1)\}.
 \tag{3.4}
\]
Let \(K\) be the set of \(t\in(0,1)\) occurring in irreducible representations (3.3).
The set \(K\) is closed relative to \((0,1)\).
Indeed for a sequence \(t_n\) of these parameters converging to \(t_0\), evaluation of
every *-polynomial \(f\) in the displayed matrices is continuous in \(t\), and
\[
             \|f(P(t_0),Q(t_0))\|
                    \le\|f(P,Q)\|.
 \tag{3.5}
\]
This follows by contractivity in each representation at \(t_n\), then taking a limit.
Hence the evaluation at \(t_0\) descends to a well-defined contractive map on
the *-algebra of polynomials in the original pair and extends multiplicatively and
*-preservingly by continuity to \(A\).
When \(t_0\) is interior its image is all of \(M_2\); if \(t_0=0\) or \(1\),
its image is the two-dimensional diagonal algebra since \(P(t_0)\) still has both
diagonal entries 0 and 1. Thus at an endpoint accumulation both corresponding
characters necessarily occur in \(\Gamma\), not only one.

As for any unital C*-algebra, its irreducible representations separate elements
and determine the C*-norm: take the direct sum of irreducible GNS representations
of pure states (a norm of a positive element can be attained by a pure state).
This is an injective *-homomorphism, hence isometric, also at all matrix levels.
By the preceding classification all such norms for marked polynomials are the
suprema of the corresponding character and \(2\times2\) evaluations over precisely
\((\Gamma,K)\). Consequently the ordered pair of data \((\Gamma,K)\) is a complete
invariant for marked *-isomorphism of \(C^*(P,Q)\):
if the data coincide every polynomial norm coincides, so polynomial evaluation
gives an isometric *-isomorphism on the dense *-algebras and their completions.
The converse follows by transporting irreducible representations and the marked
central element (3.1). Multiplicities in a particular Hilbert representation are
irrelevant to this C*-isomorphism. We claim no unitary equivalence of representations.

\subsection{Exactly the scalar-order information}
Let \(S=\operatorname{span}_\C\{I,X,Y\}\).
Scalar order of this marked span, including its possible linear dependencies, is encoded
by the largest spectral value
\(h(b,c)=\max\sigma(bX+cY)\) for real \(b,c\).
Indeed positivity of \(aI+bX+cY\) is equivalent to \(a\ge h(-b,-c)\).
The simultaneous positivity of this pencil and its negative detects all real linear
relations (and the complex ones follow by separating real and imaginary parts).
The corresponding support function of the scalar state set is also \(h\);
this follows since the maximum state expectation of a selfadjoint element is its
largest spectral value, and states on \(S\) extend to \(A\).

For \(t\in K\), put \(u=2t-1,\ v=2\sqrt{t(1-t)}=\sqrt{1-u^2}\) and
\[
     X=Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
     Y=uZ+vW,\qquad W=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Then \(bX+cY\) has eigenvalues \(\pm\sqrt{b^2+c^2+2bc(2t-1)}\).
By the irreducible description,
\[
 h(b,c)=
 \max\left\{
   \max_{(\epsilon,\delta)\in\Gamma}(b\epsilon+c\delta),\
   \sup_{t\in K}\sqrt{b^2+c^2+2bc(2t-1)}
 \right\},
 \tag{3.6}
\]
omitting any empty set of terms. Formula (3.6) handles all commutative/degenerate
corners and all infinite angle spectra.

\begin{theorem}\label{p018-scalar}
For arbitrary two marked projection pairs, their systems
\(\operatorname{span}\{I,P,Q\}\) are marked scalar-order isomorphic if and only if the
following conditions hold.
\begin{enumerate}
\item Their character subsets \(\Gamma\) agree.
\item If \(\Gamma\) is the full four-corner set, there is no further condition.
Otherwise their generic parts are either both absent or both present.
\item If the generic part is present, write \(\alpha=\inf K,\ \beta=\sup K\).
Their values of \(\beta\) must agree unless both same-sign characters \((1,1),(-1,-1)\)
belong to \(\Gamma\). Their values of \(\alpha\) must agree unless both opposite-sign
characters \((1,-1),(-1,1)\) belong to \(\Gamma\).
\end{enumerate}
No other features of \(K\) are reflected by scalar order.
\end{theorem}
\begin{proof}
The character \((\epsilon,\delta)\) occurs precisely when
\(h(\epsilon,\delta)=2\). The forward direction is immediate.
For the converse all other characters contribute at most zero, so if this character
is absent but this maximum is 2, the generic supremum in (3.6) must reach 2.
That forces an accumulation of \(K\) at 1 for same signs or at 0 for opposite signs,
by the explicit square-root formula. These accumulations force the indicated
character by (3.5), a contradiction. Hence \(\Gamma\) is recovered exactly in all cases.

If all four corners are present, they give \(h(b,c)=|b|+|c|\), which is also an upper
bound for all generic terms, so no \(K\) information remains.
If some corner is missing, use \((b,c)\) equal to that corner. In the absence of
a generic part, (3.6) is then at most zero. In its presence the generic term is strictly
positive (it is \(2\sqrt t\) for same signs, \(2\sqrt{1-t}\) for opposite signs).
This detects presence of the generic part. In the same-sign missing-corner direction,
the value of \(h\) is exactly \(2\sqrt{\beta}\), recovering the upper endpoint. For a
missing opposite-sign corner it is \(2\sqrt{1-\alpha}\), recovering the lower endpoint.

Conversely assume the listed data agree. If a generic part is absent, the character
formula suffices, and the all-four case was settled above.
Suppose it is present. When \(bc=0\), the generic term is \(|b|+|c|\), independent of
\(K\). If \(bc>0\), it is a monotone increasing function of \(t\); its supremum depends
only on \(\beta\).
When both same-sign corners are present, the desired-sign one always contributes
\(|b|+|c|\) and masks that endpoint. Otherwise that \(\beta\) was required to coincide.
For \(bc<0\), the generic term is monotone decreasing and its supremum depends only
on \(\alpha\). Both opposite-sign corners, if present, mask it in just the same way;
otherwise the required values of \(\alpha\) agree.
Thus (3.6) is identical in every direction, including zero coefficients.
It determines the marked cone and linear relations as stated.
\end{proof}

\subsection{An explicit detecting pencil at matrix order two}
\begin{theorem}\label{p018-matrix}
Two arbitrary marked two-projection systems have the same matrix order through level
two if and only if their marked generated C*-algebras are *-isomorphic.
The invariant \((\Gamma,K)\) is recovered at level two, not merely up to spectral extrema.
\end{theorem}
\begin{proof}
Marked *-isomorphism preserves all matrix cones. Conversely \(\Gamma\) is
known from scalar order by Theorem~\ref{p018-scalar}.
For any interior parameter \(t_0\in(0,1)\), set
\[
 c_0=u_0+\mathrm{i}\sqrt{1-u_0^2},\qquad u_0=2t_0-1,\qquad |c_0|=1 .
\]
At an interior representation with parameter \(t\), use the preceding matrices \(X,Y\).
Since \(XY+YX=2uI\) and the commutator has eigenvalues \(\pm2\mathrm{i}v\),
the squared operator norm satisfies
\[
 \|X+c_0Y\|^2
 =2+2\bigl(u u_0+\sqrt{1-u^2}\sqrt{1-u_0^2}\bigr).
 \tag{3.7}
\]
Indeed multiply \((X+\overline{c_0}Y)(X+c_0Y)\) and take its largest eigenvalue.
The expression in parentheses is the dot product of two unit vectors in the upper
half-circle, and equals 1 exactly at \(u=u_0\).
For a one-dimensional character \((\epsilon,\delta)\), the squared norm is
\(2+2\epsilon\delta u_0<4\); this is also the endpoint specialization of (3.7).

If \(t_0\) occurs, the norm in \(A\) is 2. If it does not, the norm is strictly less
than 2: the closure of \(K\) in \([0,1]\) is compact and by (3.5) does not contain
this interior point; the continuous formula (3.7) is strictly smaller than 4 on it,
and there are only four possible character terms, each strictly smaller as well.
The emptiness of \(K\) presents no difficulty.
The matrix pencil
\[
       L_\lambda=
       \begin{pmatrix}
            \lambda I & X+c_0Y\\
            X+\overline{c_0}Y & \lambda I
       \end{pmatrix}\in M_2(S)
 \tag{3.8}
\]
for \(\lambda>0\) is positive if and only if \(\|X+c_0Y\|\le\lambda\).
This follows, for example, by taking the Schur complement of its positive
scalar diagonal block.
Therefore the complete set of level-two positivity tests tells whether this norm
is 2, and hence whether \(t_0\in K\). If two systems have an unequal \(K\), choose
a parameter occurring in one and missing in the other and a \(\lambda<2\)
strictly above the smaller norm to separate their level-two cones.
Equality at level two thus implies equality of both \(\Gamma,K\), which
implies marked *-isomorphism by Section 3.1.
\end{proof}

\begin{corollary}[Sharp minimum common ambient dimension]\label{p018-min}
The smallest common dimension in which two pairs of projections can have
marked scalar-order-equivalent spans \(S\) but inequivalent marked generated algebras is
\(6\). The same bound holds for the minimum of the maximum of the two ambient dimensions,
if they are not required to be equal.
\end{corollary}
\begin{proof}
In ambient dimension \(d<\infty\) a faithful concrete representation of a finite-dimensional
C*-algebra contains at least one copy of each of its inequivalent irreducible representations.
Consequently the invariant of any pair satisfies
\[
                           |\Gamma|+2|K|\le d .
 \tag{3.9}
\]
If both dimensions are at most five, Theorem~\ref{p018-scalar} gives the same \(\Gamma\).
For \(|\Gamma|\le1\), at most two interior parameters occur, both endpoints are unmasked,
and generic presence and both extrema recover \(K\) exactly.
For \(|\Gamma|=2\) or \(3\), at most one interior parameter occurs.
At least one endpoint is unmasked, generic presence is detected, and if the single
parameter occurs the unmasked endpoint recovers it.
For \(|\Gamma|=4\), there is no room for any interior parameter by (3.9).
Thus equality of scalar orders forces equality of the full marked invariants in every
case with both dimensions at most five.

For dimension six take three two-dimensional generic blocks, with
\[
 K_A=\{1/4,3/4\}\ \text{(repeat the \(3/4\) block in the representation)},\qquad
 K_B=\{1/4,1/2,3/4\}.
\]
They have no characters, the same endpoint spectrum and the same marked scalar order.
The first contains a repeated representation block but the same algebra in that block,
so its generated C*-algebra is \(M_2\oplus M_2\), while the second has three summands.
Theorem~\ref{p018-matrix} provides the explicit separation:
take \(t_0=1/2\), \(c_0=\mathrm{i}\), and \(\lambda=39/20\) in (3.8).
The two endpoint blocks of the first have squared norm \(2+\sqrt3\) by (3.7);
the middle block of the second has norm 2.
Here \((39/20)^2>2+\sqrt3\) (squaring \(721/400>\sqrt3\) is exact),
and \(39/20<2\). Thus the pencil is positive in the first system but not the second.
Both pairs' named projections have rank three in the common representation, so the
distinction is not a trivial rank difference.
In fact all distinct nonzero proper labels among \(P,P',Q,Q'\) have intersection zero and
join the whole carrier in both examples: each generic two-dimensional block has this property,
and intersections and joins operate componentwise. The two marked generated projection
lattices are each the six-element horizontal sum of two four-element Boolean algebras.
This verifies the qualitative projection-lattice agreement as well.
\end{proof}

\section{No uniform finite history horizon}
The full scalar-sequential obstruction of Section 2 is already stronger than any
finite-order insufficiency claim for those data. We now show that even adding faithful
complex coherent moment data up to any prescribed finite degree does not give a
uniform algebra reconstruction horizon, as the dimension of \(S\) alone places no such bound.
The first construction works with two distinct finite algebras and three fixed separating states.
The second keeps an infinite-dimensional generated algebra fixed and matches any finite list of tests.

For a compact set \(J\subset[1/4,3/4]\) containing both endpoints let
\[
         A_J=C(J,M_2),\quad P(t)=\operatorname{diag}(1,0),\quad Q(t)\text{ as in (3.3)} .
\]
These functions generate \(A_J\): by (3.1), \(T=t I\) gives all continuous scalar functions
via continuous functional calculus, while
\(PQ P'=\sqrt{t(1-t)}\,e_{12}\); the scalar coefficient has a continuous inverse on \(J\).
Thus both off-diagonal matrix units and then all matrix units are generated.
For finite \(J\) this is the full direct sum of \(|J|\) matrix blocks.
By Theorem~\ref{p018-scalar}, the marked scalar order of the three-dimensional span of \(I,P,Q\)
depends only on the two endpoints, and is the same in every such \(J\).
For any probability measure \(\mu\) of full support on \(J\) let
\[
 \omega_0(f)=\int_J\tau(f(t))\,d\mu(t),\quad
 \omega_X(f)=\int_J\tau((I+\eta X(t))f(t))\,d\mu(t),\quad
 \omega_Y(f)=\int_J\tau((I+\eta Y(t))f(t))\,d\mu(t), \tag{4.1}
\]
where \(\tau=\tr/2\), \(0<\eta<1\), \(X=2P-I\) and \(Y=2Q-I\).
The matrices used as densities have normalized trace one and are at least
\((1-\eta)I>0\). The trace identity $\tau(D f)=\tau(D^{1/2}fD^{1/2})$ for positive $f$ establishes positivity of the two density-weighted functionals; all have value one at $I$. Thus these are scalar states, each faithful on \(A_J\):
a nonzero positive continuous function has strictly positive normalized trace on
a nonempty relatively open subset of \(J\), which has positive measure.
They separate \(S\). In the basis \(I,X,Y\), the expectation pairs for these three
states are \((0,0)\), \((\eta,\eta m)\), \((\eta m,\eta)\),
where \(m=\int(2t-1)d\mu\in(-1,1)\); the two difference vectors have determinant
\(\eta^2(1-m^2)>0\). Thus their linear functionals distinguish every selfadjoint element
of \(S\), and by complex linearity every element of \(S\).

\subsection{Explicit finite models with matching bounded-degree moments}
Fix any integer \(n\ge1\), put \(M=2n+2\) and use the \(M+1\) distinct nodes
\[
                       t_j=\frac13+\frac{j}{3M}
                            \quad(0\le j\le M).
\]
For any polynomial \(g\) of degree less than \(M\), its \(M\)-th finite difference vanishes,
so
\(\sum_{j=0}^M(-1)^j\binom Mj g(t_j)=0\).
Define two probability measures with common masses \(1/4\) at each endpoint
\(1/4,3/4\); for the interior weights distribute \(\binom Mj/2^M\)
on the even \(j\) for the first measure, and the same formula on the odd \(j\)
for the second. The interior masses each sum to \(1/2\)
by the even/odd binomial identities. Both measures are faithful on their
respective finite supports and agree on all polynomial integrals of degree at
most \(2n+1=M-1\). Their supports have respectively \(n+4\) and \(n+3\) points.
Hence the two generated C*-algebras have different dimensions.

For any word in \(P,Q\), the normalized block trace is a polynomial of
degree at most its length: cancel adjacent repeated idempotents; trace cyclicity
also merges equal first and last factors. This leaves either \(I,P,Q\) or an
alternating even word \((PQ)^s\) (possibly after a cyclic interchange with \(QP\)),
whose ordinary trace is \(t^s\) because \(PQ\) has rank one and trace \(t\).
Thus the normalized trace is \(t^s/2\). The same degree bound holds for words
in \(X,Y\) and in the sharp complements by linear expansion.
Inserting the density \(I+\eta X\) or \(I+\eta Y\) in (4.1) increases word
length by at most one. The moment equality just proved therefore yields equality
of all complex word moments of lengths \(\le2n\) for the three marked states (4.1).
In particular their scalar effect evaluations on \(S\) agree (by linearity, for
all its effects); the usual right-nested yes-effect probabilities of all sharp
histories of length \(\le n\) agree because those palindromic products have length
at most \(2n-1\). All coherent Gram data between words of length at most \(n\)
also agree. This gives, for every \(n\), two inequivalent finite algebras with
the same bounded-degree full complex moment table and faithful, separating named states.
Their scalar state spaces as whole ordered systems also coincide by their common endpoints.
The argument concerns a fixed list of projection generators, not an assertion that an
uncountable family of all possible effect square-root expressions at length one is a finite list.

\subsection{A fixed infinite countermodel to any finite list of measurements}
Set \(J_\infty=[1/4,3/4]\) and fix the measure
\(\mu=\frac14(\delta_{1/4}+\delta_{3/4})+\frac12\,\nu\), where
\(\nu\) is normalized Lebesgue measure on the interval.
In \(A_{J_\infty}\) fix the states (4.1); this is one fixed system and state family.
Take any finite list of measurements, i.e. evaluations of finitely many specified continuous
operator expressions at these states, including any number of chosen finite sequential or coherent
tests. Continuous functional calculus for positive square roots and finite algebra operations
ensures that every expression from such a test is a continuous matrix function on the interval.
Also include evaluations on the basis of \(S\).
The real and imaginary parts of the finitely many functions
\(t\mapsto \tau(D(t) f(t))\) appearing here, for \(D=I,I+\eta X,I+\eta Y\),
form a single continuous vector-valued map \(F:J_\infty\to\R^N\).
The vector \(\int F\,d\nu\) lies in the convex hull of its compact image:
finite Riemann-sum approximations are convex combinations, and the convex hull of a compact
set in \(\R^N\) is compact by Carath\'eodory's theorem.
Thus some finite convex combination of actual \(F(t)\)'s represents this vector exactly.
Replace \(\nu\) by the corresponding finite atomic measure; discard zero weights, combine
coincident points, and retain the common masses at both endpoints. Its finite support
\(J_{\rm fin}\) has the same extrema, and its atomic measure is faithful there.
All specified probabilities at all three given states, including linear basis evaluations,
match exactly. Yet \(A_{J_{\rm fin}}\) is finite dimensional and \(A_{J_\infty}\) is not.
The scalar orders of \(S\) coincide by Theorem~\ref{p018-scalar}.
Any finite adaptive experiment also has only a finite list of tested functions on this fixed
reference, to which the same argument applies.

This shows that merely assuming \(S\) finite dimensional cannot guarantee a finite determination
threshold for measurement values, even if all finitely many extra tests are taken exactly
and include complex coherent data at a faithful state.
If instead the stipulated data include all matrix cones, or an entire continuous family of
tests rather than finitely many specified values, they are a different information resource.
For the overall scalar-sequential problem even the full infinite data remain insufficient
by Section 2.

\section{Exact additional data and reconstruction}
\subsection{Obtaining complex coherent moments}
Let \(S\) be an arbitrary finite-dimensional unital operator system, with a fixed
selfadjoint complex-linear spanning list \(I,x_1,\ldots,x_g\) (one can choose a real basis
of its selfadjoint part). Mark all these elements in the reconstruction; if specified
sharp events do not span or generate \(S\), measurements restricted to those events alone
need not reconstruct \(C^*(S)\). Extra selfadjoint generators can be rescaled to effects
using their order-unit interval bounds. The unital C*-algebra \(A=C^*(S)\) is separable,
generated by this finite list, but may be infinite dimensional.

An additional measurement resource that avoids the orientation loss of Section 2 is the
probability of a coherent superposition of two history words: for a faithful test state
\(\omega\) on \(A\), write \(q(w)=\omega(w^*w)\), and obtain
\[
             q(u),\quad q(v),\quad q(u+v),\quad q(u+\mathrm{i}v).
 \tag{5.1}
\]
If effects rather than unnormalized positive expectations are desired, divide the
superposed amplitude by a known bound on its operator norm (2 suffices for words in
contractions), and multiply the measured probability by the square of that bound.
This is an additional coherent experiment, not claimed derivable from the
original sequential observations. For any words \(u,v\), polarization gives
\[
 \begin{split}
 2\operatorname{Re}\omega(u^*v)&=q(u+v)-q(u)-q(v),\\
 2\operatorname{Im}\omega(u^*v)&=q(u)+q(v)-q(u+\mathrm{i}v).
 \end{split}
 \tag{5.2}
\]
Indeed the imaginary cross term in \(q(u+\mathrm{i}v)\) is
\(\mathrm{i}\omega(u^*v)-\mathrm{i}\omega(v^*u)=-2\operatorname{Im}\omega(u^*v)\).
Thus full coherent pair data provide all complex word moments by taking the first
word to be \(I\).

Faithfulness of the additional state is explicit; it is not inferred from a state
being separating on \(S\). A faithful state exists on any nonzero separable unital C*-algebra:
select a dense list of positive norm-one elements \(h_j\), a state \(\omega_j\) attaining
\(\omega_j(h_j)=1\), and take \(\omega=\sum_j2^{-j}\omega_j\).
Every nonzero positive \(h\) has normalized \(h/\|h\|\) within distance \(1/2\)
of some \(h_j\), so some summand is positive on \(h\), giving faithfulness.
Without such a hypothesis, a state can ignore a hidden direct summand of the generated
algebra. One can instead obtain norm or zero-probability tests over a norming or jointly
faithful family on the generated algebra, rather than asserting that one observed state
is faithful. This is a condition on the extra data and its provenance, not a claim that
faithfulness is necessary for every possible alternative reconstruction method.

\subsection{The unrestricted exact invariant}
\begin{theorem}[Full coherent data and the marked norm profile]\label{p018-all}
Let \(A=C^*(I,x_1,\ldots,x_g)\) and \(B=C^*(I,y_1,\ldots,y_g)\) with marked
selfadjoint generators, with each algebra equipped with a faithful test state.
Their full complex word moments (which arise from (5.1)) recover the complete norm profile
of the marked algebra. Equality of the recovered norm profiles is necessary and sufficient
for a marked *-isomorphism, which then identifies the standard sequential products.
Equality of the raw state moments is sufficient but not necessary if preservation
of the extra state is not requested.
\end{theorem}
\begin{proof}
For a noncommutative *-polynomial \(f\) in the marked generators, let \(h=f^*f\ge0\).
The full word moments determine each \(\omega(h^n)\) by finite expansion.
They determine the norm by
\[
                      \|f\|=\lim_{n\to\infty}
                              \omega(h^n)^{1/(2n)}. \tag{5.3}
\]
The upper bound follows from \(h^n\le\|h\|^n I\).
For \(\|h\|>0\) and \(0<\varepsilon<\|h\|\), choose a continuous function \(g\)
on \(\sigma(h)\), taking values in \([0,1]\), supported on
\([\|h\|-\varepsilon,\|h\|]\), with \(g(\|h\|)=1\).
Then \(g(h)\) is nonzero positive, and faithfulness gives \(\omega(g(h))>0\).
The inequality \(h^n\ge(\|h\|-\varepsilon)^n g(h)\) yields the matching lower root limit
after \(\varepsilon\downarrow0\).
This proves (5.3), including the zero case.

Given equality of the norm profile for all formal *-polynomials,
the map \(f(x)\mapsto f(y)\) is well defined on the norm-dense polynomial *-algebras:
two polynomials have equal evaluations if and only if the norm of their difference is zero.
It preserves sums, products, adjoints, and norms, by formal substitution,
and is surjective onto the other polynomial algebra. It extends uniquely by completion
to an isometric *-isomorphism \(A\to B\). The converse is immediate because
a marked *-isomorphism preserves all polynomial norms.
The positive square root is given by continuous functional calculus, so (1.1)
is preserved on the full effect intervals. If the state must also be identified,
require equality of the full word moments for the named states; their continuous
extensions then agree under the same marked isomorphism.
\end{proof}
In the infinite-dimensional case mere equality of all polynomial zero relations
does not suffice, since completing a *-algebra also requires the norm.
For instance the same polynomial algebra in a coordinate admits norms from different
infinite compact spectra without acquiring new polynomial zero relations.
Equation (5.3) supplies that missing norm explicitly.
The counterexamples of Section 4 explain why there cannot be a universal finite
number of degrees that always gives this full invariant for finite-dimensional
operator systems. The theorem states a necessary-and-sufficient information profile: any data which determine the marked concrete generated algebra must determine these norms, and these norms suffice. It does not say that every individual experiment of (5.1) is indispensable, or that one uniquely minimal list of numerical experiments exists.

\subsection{Finite stopping and exact finite comparison}
For each nonnegative integer \(s\), use the formal complex vector space \(W_s\)
whose basis is the finite set of words of length at most \(s\) in the \(g\)
selfadjoint generator symbols, including the empty word.
With a faithful state \(\omega\) on the generated algebra, its Hermitian word Gram matrix
and nullspace are
\[
 G_s=(\omega(u(x)^*v(x)))_{u,v\in W_s\text{ basis}},\qquad
                       N_s=\ker G_s .
 \tag{5.4}
\]
Here \(N_s\) is a subspace of the formal word space.
Since \(\omega(f^*f)=0\) exactly when \(f=0\), we have
\[
  N_s=\ker(W_s\to A),\qquad
  \operatorname{rank}G_s=\dim_\C V_s,\qquad
  V_s=\operatorname{span}\{w(x):|w|\le s\}.
 \tag{5.5}
\]
All these are computable from (5.1)--(5.2) using words of length at most \(s\),
thus from the associated complex moments of degree at most \(2s\).
Evaluation zeros can equivalently be supplied directly by norm tests rather than a
single faithful state.

\newpage
\begin{theorem}[Finite certificate, including arbitrary competing covers]\label{p018-flat}
If a reference marked algebra has a faithful observed Gram matrix with
\[
                       \operatorname{rank}G_{r+1}=\operatorname{rank}G_r,
 \tag{5.6}
\]
then \(A=V_r\) is finite dimensional. For any competing marked C*-algebra \(B\),
finite dimensional or not, measured with a faithful test state, the following
are equivalent:
\begin{enumerate}
\item \(B\) is *-isomorphic to \(A\) by the designated generator correspondence.
\item Its formal word nullspace \(N_{r+1}\) equals that of the reference.
\end{enumerate}
The common nullspace gives finite normal forms, from which the entire algebra
multiplication, involution and standard sequential effect product are reconstructed.
If \(\dim_\C A=D<\infty\), the first such \(r\) is at most \(D-1\);
degree-\(2D\) coherent moment data therefore suffice and the procedure stops.
With a faithful test state, an infinite-dimensional \(A\) never has a flat step.
\end{theorem}
\begin{proof}
By (5.5), (5.6) implies \(V_r=V_{r+1}\). Left multiplication by any generator
carries \(V_r\) into \(V_{r+1}=V_r\), and \(I\in V_r\). By induction on word length
every word lies in \(V_r\). This subspace is finite dimensional and norm closed,
so it is precisely \(A\).

If the marked algebras are isomorphic, every polynomial zero relation is preserved,
and for faithful test states their nullspaces are exactly those relations by (5.5).
Conversely suppose the stated nullspaces coincide. Intersecting with the formal
\(W_r\) also gives equality of \(N_r\); hence the competing Gram ranks at these two
levels coincide with the reference ranks, and it too is flat and finite dimensional.
Choose words \(w_1=I,w_2,\ldots,w_D\) of length at most \(r\) whose evaluations are a
basis of \(V_r\). The equal nullspaces make the same list a basis in \(B\).
For every generator and basis element, there is a unique relation
\[
                       x_i w_j(x)=\sum_{\ell=1}^D c_{ij\ell}w_\ell(x).
 \tag{5.7}
\]
It belongs to \(N_{r+1}\), so the identical coefficients hold for \(y_iw_j(y)\).
These coefficients are obtained concretely by expressing the \(x_iw_j\) columns
modulo the nullspace in the indicated word basis.

The linear basis correspondence maps \(I\) to \(I\) and intertwines left
multiplication by each generator. Induction gives the correspondence for all words
of arbitrary length, hence for every polynomial. As both entire algebras are spanned
by those words, polynomial evaluation proves multiplication and involution preservation
and bijectivity. This is a marked *-isomorphism of finite-dimensional C*-algebras,
and continuous functional calculus recovers the effect product.
The coordinates \(c_{ij\ell}\) determine all products by repeated generator
multiplication; the adjoint of a basis word is its reversed word and is reduced
using the same table. This is a finite algebra construction, not just an identity
of dimensions.

Finally \(V_0\) is one-dimensional. If no equality occurs through a step,
dimensions increase by at least one at each step. In a \(D\)-dimensional algebra
there must be equality at a step \(r\le D-1\); at worst \(V_{D-1}=A\).
The largest needed word length in the Gram matrix is then \(D\) and the largest
complex moment degree \(2D\). If the actual algebra is infinite dimensional,
the first argument of the proof excludes any flat step.
\end{proof}
If \(A\subset M_d\) is concrete then \(D\le d^2\).
For a smaller finite certificate, instead of retaining all \(N_{r+1}\), keep the
word basis with its independence test and the \(gD\) normal-form relations (5.7).
Precisely, for a competing algebra it is necessary and sufficient that these
residuals vanish and that the named basis words remain linearly independent.
Necessity holds for every marked isomorphism. For sufficiency the residual relations
make their span invariant under generator multiplication and contain \(I\);
induction gives the whole algebra as their span. Independence then gives the same
basis isomorphism just proved. A faithful Gram test can certify both the residual zeros
and the positive-definite basis Gram matrix. This is an explicit finite recording
format for multiplication, not a claim of globally minimum test count.
Nor is flatness claimed necessary for a particular system to be identified by some
different source-specific relations; it is the exact stopping criterion of this
faithful word-span method.

The use of flat moments and GNS is well established:
see Pironio--Navascu\'es--Ac\'in \cite[Theorem~2]{p018-PNA} for rank-loop extraction,
and Burgdorf--Klep \cite[Theorem~3.18 and Corollary~3.19]{p018-BK} for tracial flat
extensions. Our result presupposes actual faithful state data in the reference and
candidate, not merely a positive truncated pseudo-moment matrix.
Its direct normal-form proof compares all faithful concrete models with the given
data and recovers the marked algebra, not just some optimizing representation.
This avoids conflating the well-known extraction theorem with a uniform reconstruction
degree for arbitrary finite-dimensional operator systems.

\section{Which matrix-order data already suffice?}
When equality of the full matrix cones of marked operator systems is known, the
C*-envelopes are *-isomorphic under the system correspondence. This is the usual
universal minimality of the envelope. If the systems contain named projections
\(p_i,q_i\) generating their respective containing algebras, a marked complete-order
isomorphism already extends to a *-isomorphism of those algebras: extend the map
to a completely positive unital map into a faithful representation by Arveson's
extension theorem. Projection images are projections, hence the equalities
\(\Phi(p_i^*p_i)=\Phi(p_i)^*\Phi(p_i)\), and their adjoint counterparts, put
each generator in its multiplicative domain. The extension is therefore
multiplicative on the generated algebra. Applying the same argument to the
inverse yields the inverse *-homomorphism. This is established machinery,
and can alternatively be derived from
Kavruk \cite[Prop.~5.6]{p018-Kav} or Kiri \cite[Theorems~4.9,4.11]{p018-Ki} with
the unitary symmetries \(2p_i-I\).

If \(S\) is not generated as an algebra by marked sharp elements, even its full
matrix-order data need not identify an arbitrary containing concrete algebra.
For example let \(A=C([0,1])\oplus\C\) with
\[
                   S=\{(a+bt,c):a,b,c\in\C\}.
\]
Evaluation at the endpoints in its first component and the scalar second component
is a complete-order isomorphism from \(S\) onto \(\C^3\):
a Hermitian matrix-valued affine function is positive on the interval precisely
when both endpoint matrices are positive, since every intermediate value is a convex
combination of the endpoints. At all matrix levels the independent final scalar
component is likewise unchanged. The nontrivial sharp projection \((0,1)\)
is preserved, and its specified sharp sequential histories are trivial and the same.
Yet \(S\) generates \(A\) concretely (the coordinate generates \(C([0,1])\)),
whereas the comparison system generates \(\C^3\).
The latter is the intrinsic envelope in both representations. Thus complete order
does reconstruct the universal minimal envelope, but does not reconstruct all
larger concrete covers of \(S\). The extra coherent-history criterion of Section 5
addresses the latter ambiguity as well by including a generating list of \(S\).

For the intrinsic-envelope interpretation, equality of the full marked matrix order is
itself necessary as well as sufficient for an envelope isomorphism preserving the embedded
system: necessity is restriction of such an isomorphism, and sufficiency is the defining
universality of the C*-envelope. This is weaker than requiring the whole marked
containing-algebra norm profile to agree when the cover is not its envelope.
One may specify the entire matrix state space as the additional invariant in that interpretation.
In the finite generated-algebra case the above reconstruction also provides a finite-level criterion
to determine the envelope of the recovered system, without assuming generating projections.
Indeed, write the reconstructed finite-dimensional algebra as a direct sum of full
matrix algebras. It has finitely many closed ideals. For each quotient, test whether
its restriction to the marked system is a complete-order embedding (including injectivity).
If the largest sizes of the full matrix blocks of the original algebra and quotient are
at most \(b\), it suffices to test the order isomorphism on its image through level \(b\):
a \(b\)-positive map into a matrix algebra of size at most \(b\) is completely positive.
To see this, compress any violating vector for a matrix test in a larger level onto its
first-factor Schmidt support, whose dimension is at most the size of the target matrix;
that produces a violating test at a level at most \(b\).
Applying this to every coordinate block gives complete positivity into the direct sum,
and similarly for the inverse of the quotient's marked restriction. Thus finite matrix
cones of the reconstructed data decide whether an ideal is a boundary ideal.
The largest boundary ideal exists by C*-envelope theory; quotienting by it yields the envelope. The finitely many level tests are quantified tests over finite matrix coefficient spaces, not a finite collection of individual sampled matrices. For algebraic matrix data these are semialgebraic tests with effective real quantifier elimination; no computability promise is made for arbitrary unknown real coefficients.
This paragraph employs the established envelope theorem and is not a new formula for
the envelope of arbitrary infinite-dimensional covers. In particular no recovery of
multiplicities of a Hilbert-space representation is asserted.

\section{Scope and related literature}
The universal two-projection algebra and the finite-level threshold for
subhomogeneous systems are established results. The transpose obstruction
to complete positivity and flat-extension theory are also classical.
The preceding explicit scalar visibility classifier, common-dimension-six
bound with a detecting pencil, sequential-data graph example, and
faithful norm-profile theorem give precise refinements and examples.
Particular priority is not asserted beyond these mathematical statements.

Higuchi's Problem 8 manuscript \cite[Theorems~2.1 and 3.1]{p018-H8}
has a full word-moment test and bounded-order insufficiency for the
projection embedding of an OMP, not reconstruction of a concrete
C*-algebra from finite data. The results here distinguish the containing
algebra from the intrinsic C*-envelope of a marked system and do not
prescribe arbitrary axiomatic sequential-effect-algebra operations.
No universal finite history length depending only on the dimension of
the system suffices in general. Faithful norm profiles give an exact
criterion with a finite stopping rule for finite generated algebras.

\part{Qubit marked lattices and assisted zero-error capacity}\label{part-019}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}

\paragraph{Summary.}
A fixed canonical linear span of projection events converts a marked Hilbert sublattice into a noncommutative graph. We show that its Duan--Severini--Winter quantum Lov\'asz number and entanglement-assisted zero-error capacity are not invariants of the marked ortholattice. The sharp minimal common Hilbert dimension is two and the sharp minimal number of marks in that dimension is three. More generally the full range of these values is determined for every finite horizontal sum of four-element Boolean algebras faithfully represented on a qubit. The two models have identical labelled finite lattice-term equalities, inclusions and orthogonalities and are both irreducible. The DSW framework supplies the underlying graph-parameter bounds; the issue here is their variation under exact lattice equivalence.

\paragraph{Conventions and the question.}
For a finite family of orthogonal projections $\mathbf P=(P_1,\ldots,P_m)$ in $M_d(\mathbb C)$ let $L_{\mathbf P}$ be the bounded ortholattice generated by their ranges. The projection onto $U\in L_{\mathbf P}$ is denoted $P_U$. Use the following single, representation-independent choice of word-span prescription:
\[
 \mathcal S(\mathbf P)=\spanC\{P_U:U\in L_{\mathbf P}\}.
\]
It is an operator system (a complex linear subspace closed under adjoint and containing $I$), hence a noncommutative graph. This is the span of projections of all finite \emph{lattice} words, not of all associative products of the projections. The latter can produce a strictly larger space. The question is whether two models with the same labelled lattice-word equalities, inclusions and orthogonalities can give different graph parameters for a fixed projection-word span, and for a minimum example. We fix both ambient dimensions equal to rule out spurious differences due to ampliation or unused dimensions.

The symbol $\thq(S)$ denotes specifically the stabilized quantum Lov\'asz number of Duan--Severini--Winter~\cite[Def.~5, Eq.~(7)]{p019-dsw}, namely
\[
 \thq(S)=\sup_{r\ge 1}\max\left\{\|I_{dr}+W\|:
  W\in S^\perp\otimes M_r(\mathbb C),\ I_{dr}+W\succeq0\right\},
\]
with orthogonality in the Hilbert--Schmidt inner product. The constraint entails $W=W^*$. We use base-two logarithms for the entanglement-assisted zero-error classical capacity $C_0^E(S)$; this differs from unaided classical zero-error capacity $C_0(S)$ and from zero-error quantum capacity.

\section{The general qubit classification}
Let $X,Y,Z$ be the Pauli matrices, with $X=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$, $Y=\left(\begin{smallmatrix}0&-i\\i&0\end{smallmatrix}\right)$ and $Z=\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)$. For a real unit Bloch vector $v\in\mathbb R^3$, put
\[
 P_v=\tfrac12(I+v_1X+v_2Y+v_3Z).
\]
Every rank-one projection in $M_2(\mathbb C)$ has this form; $I-P_v=P_{-v}$. A rank-zero or rank-two projection is $0$ or $I$. Let $k$ be the dimension of the real span of the Bloch vectors of the rank-one marks of a finite projection family, with $k=0$ if there are none.

\begin{lemma}\label{p019-span}
For any qubit family, its lattice is the set of $0,I$ and the distinct rank-one marked projections and their complements. Consequently
\[
 \mathcal S(\mathbf P)=\spanC\{I,P_i:1\le i\le m\},
 \qquad \dim_{\mathbb C}\mathcal S(\mathbf P)=1+k.
\]
\end{lemma}
\begin{proof}
Every distinct pair of lines in $\mathbb C^2$ has intersection zero and join the whole space, whereas orthogonal complementation replaces a line's Bloch vector by its negative. Thus the indicated finite set is closed under all lattice operations, and no others are needed. The complex dimension assertion follows because the Pauli matrices are complex-linearly independent and the Bloch vectors are real; subtracting $I/2$ from each nontrivial projection gives exactly the direction span.
\end{proof}

\begin{theorem}[Exact parameter values]\label{p019-parameter}
For every finite family of qubit projections, in the above convention
\[
\begin{array}{c|ccc}
k&0&1,2&3\\ \hline
\thq(\mathcal S(\mathbf P))&4&2&1\\
C_0^E(\mathcal S(\mathbf P))&2&1&0
\end{array}
\]
\end{theorem}
\begin{proof}
For $k=3$ the graph is $M_2$, so its orthogonal complement is zero and $\thq=1$. For $k=2$ that complement is $\mathbb C U$ for a traceless self-adjoint unitary $U=v\cdot(X,Y,Z)$ with $v$ a unit normal to the directions. For any extension dimension $r$, $W=U\otimes B$ for some Hermitian $B\in M_r$, and the $+1,-1$ eigenspaces of $U$ identify $I+W$ with $(I+B)\oplus(I-B)$. Positivity is equivalent to $\|B\|\le1$, and the largest possible norm is $2$, attained already for $r=1,B=1$. For $k=1$, unitary diagonalization puts the graph in diagonal form. Its orthogonal complement in the tensor expression consists of off-diagonal blocks $W=\left(\begin{smallmatrix}0&B\\B^*&0\end{smallmatrix}\right)$. Positivity then gives $\|B\|\le1$ by the singular-value decomposition, and the largest norm is again $2$.

For $k=0$, $S=\mathbb C I$. A feasible positive matrix $A=I+W$ has partial trace over the qubit equal to $2I_r$. Write its blocks as $A_{ij}$. For vectors $x_1,x_2$, positivity and Cauchy--Schwarz for the positive form of $A$ give
\[
 \langle A x,x\rangle
 \le \left(\sum_i\sqrt{\langle A_{ii}x_i,x_i\rangle}\right)^2
 \le 2\sum_i\langle A_{ii}x_i,x_i\rangle
 \le 4\sum_i\|x_i\|^2.
\]
The bound $4$ is attained with $r=2$ and $A=2|\Phi\rangle\langle\Phi|$ where $\Phi=e_1\otimes e_1+e_2\otimes e_2$ is unnormalized: its partial trace is $2I$ and its norm is $4$.

For the entanglement-assisted lower bound in the cases $k=1,2$, take a traceless self-adjoint unitary $U$ in $S^\perp$ and the state $\rho=I/2$. The two unitary encodings $I,U$ have cross products $I\rho U^*$ and $U\rho I^*$ in $S^\perp$, hence transmit two zero-error messages with entanglement assistance by the DSW independent-set characterization~\cite[Sect.~III]{p019-dsw}. In the scalar case the four Pauli encodings $I,X,Y,Z$ similarly give four messages. For $k=3$ only one message is possible. Tensor these codes over repeated channel uses. The upper bound for every tensor power is the corresponding power of $\thq$, by DSW Lemma~7 and Corollary~10, so the resulting capacities are exactly the logarithms in the table.
\end{proof}

\section{The separation, its minimality, and its scope}
Write $MO_m$ for the bounded ortholattice with $m$ complementary pairs of atoms (the horizontal sum of $m$ four-element Boolean algebras). Its nonzero proper elements are $2m$ distinct lines in any faithful qubit representation. The labels select one member of each complementary pair. By Lemma~\ref{p019-span}, any $m$ unit Bloch vectors with no equal or antipodal pair give a faithful marked representation.

\begin{theorem}[Sharp minimal separation]\label{p019-separation}
The following two triples on the same $\mathbb C^2$ have exactly the same marked ortholattice of all lattice-word values:
\[
 \begin{aligned}
 \mathbf P&=\bigl(P_{(1,0,0)},P_{(0,0,1)},P_{(3/5,0,4/5)}\bigr),\\
 \mathbf Q&=\bigl(P_{(1,0,0)},P_{(0,0,1)},P_{(0,1,0)}\bigr).
 \end{aligned}
\]
Both generate $MO_3$, with all six rank-one values distinct. Their operator systems satisfy
\[
 \mathcal S(\mathbf P)=\spanC\{I,X,Z\},\qquad
 \mathcal S(\mathbf Q)=M_2(\mathbb C),
\]
and
\[
 (\thq,C_0^E)(\mathcal S(\mathbf P))=(2,1),\qquad
 (\thq,C_0^E)(\mathcal S(\mathbf Q))=(1,0).
\]
Both concrete triples generate $M_2$ as a unital associative $C^*$-algebra and have no nontrivial reducing subspace. The minimum common ambient Hilbert dimension for this graph-parameter separation is two, and within that dimension the minimum number of projection marks is three.
\end{theorem}
\begin{proof}
The six signed Bloch directions in either triple are pairwise distinct. Their corresponding six distinct lines have exactly the lattice relations in $MO_3$; orthogonality holds precisely for the complementary pairs. Every finite term is evaluated in those eight elements, with the same marked table in the two cases. Thus equality, inclusion and orthogonality agree for all terms, including terms using complements. Both sets contain the spectral projections of $X$ and $Z$, which generate $M_2$ because $XZ=-iY$. In particular the common commutant is scalar: the commutant of $Z$ is diagonal and commuting also with $X$ forces the diagonal entries equal. The third mark is genuinely new as a lattice generator since the first two and their complements form a six-element $MO_2$. The parameter values follow from Theorem~\ref{p019-parameter} using $k=2$ and $k=3$ respectively.

In dimension one all unital operator systems equal $M_1$, so separation is impossible. In dimension two, at most two marks yield $k\le2$. The question whether every mark is a scalar projection is a marked lattice-word property: each is equal to $0$ or $1$. If this property holds then $k=0$ in both models; otherwise $1\le k\le2$ in both. In either case Theorem~\ref{p019-parameter} gives identical parameter values. Three marks therefore are necessary and the examples attain this minimum.
\end{proof}

\begin{corollary}[All horizontal sums on a qubit]
For $m=1,2$ the stabilized Lov\'asz number of the graph obtained from any faithful qubit representation of $MO_m$ equals $2$ and its entanglement-assisted zero-error capacity equals $1$. For every $m\ge3$ both $(2,1)$ and $(1,0)$ occur, and these are the only possibilities.
\end{corollary}
\begin{proof}
If $m=1$ then $k=1$; if $m=2$, distinct non-antipodal directions force $k=2$. For $m\ge3$, choose all $m$ directions on one great circle, with no equal/antipodal pair, or choose three linearly independent directions and add any other distinct non-antipodal directions. These give $k=2$ or $3$ and exhaust the possibilities. Apply Theorem~\ref{p019-parameter}.
\end{proof}

\paragraph{Explicit channels (if desired).}
For any of these marked families of $m$ rank-one projections, write $v_{j,+},v_{j,-}$ for a complementary orthonormal basis of the $j$th context. The Kraus operators $K_{j,s}=m^{-1/2}|j,s\rangle\langle v_{j,s}|$, with orthonormal output flags and $s\in\{+,-\}$, satisfy $\sum_{j,s}K_{j,s}^*K_{j,s}=I$. Their pairwise products $K_{j,s}^*K_{l,t}$ vanish except for matching indices and otherwise equal $m^{-1}P_{j,s}$. Hence the associated channels have exactly the above confusability graphs. Both have three binary marked measurement contexts in the minimal example, not different output alphabets. Their exact assisted capacities differ. No distinction between their unaided capacities is claimed.

\section{Prior results and limitations}
The original DSW paper~\cite[Sects.~III, IV, VI; Def.~5, Lemma~7, Cor.~10]{p019-dsw} supplies the entanglement-assisted independent-set characterization, the quantum Lov\'asz upper bound and multiplicativity. The qubit parameter calculation used here is given in full above. The present claim is not priority for those parameter evaluations, the Pauli matrices, or the structure of $MO_m$. The distinct noncommutative Lov\'asz-type functions of Boreland--Todorov--Winter~\cite[Sects.~2, 4--5]{p019-btw} are not conflated with the DSW function used here.

Higuchi's actual-range separation theorem~\cite[Thm.~1.1]{p005-ranges} provides an earlier qualitative-versus-analytic separation in marked Hilbert charts, not these noncommutative graph capacities. The coordinate-equality mask paper~\cite[Thms.~A--B]{p019-mask} concerns residual finite-dimensionality of universal projection-partition $C^*$-algebras and the size of dominating rectangles, not the logical marked equivalence and quantum Lov\'asz problem. Part II concerns angle measures of irreducible $MO_3$ representations, not these operator-system spans or capacities. The contribution here is the simultaneous preservation of the entire generated marked lattice with sharp minimum and full qubit $MO_m$ classification. Global novelty of that combination is not established; the classical graph-parameter framework is explicitly credited. We do not claim a theorem for the span of products of two projection partitions, or a theorem for the span of all associative words.

\clearpage
\part{Three representation levels of finite orthomodular posets}\label{part-023}
\setcounter{section}{0}\setcounter{theorem}{0}\setcounter{equation}{0}
\numberwithin{theorem}{section}

\paragraph{Summary.}
We determine the implication diagram among order-reflecting sharp
representations, point-separating effect representations, and
faithful complete-order models of all matrix-valued states of a finite
orthomodular poset. The matrix-state operator system is the one with
the smallest matrix cones over the polyhedral event cone. Its
realizability in finite matrix dimension is characterized, by the
theorem of Fritz, Netzer, and Thom, by a simplex condition.
We construct a 66-element orthomodular poset whose entire scalar
state space is an interval and whose entire matrix-state system has
a faithful two-dimensional diagonal realization, yet which has
no unital sharp representation in any Hilbert space.
This example, its one-block augmentation, a Boolean algebra,
the six-element horizontal sum of two four-element Boolean algebras,
and a further horizontal sum realize all five possible truth patterns
of the three finite-carrier predicates. Within the simplex class,
we also characterize sharp order-reflecting representability by
order-determining binary states. All claims refer to the same marked
orthogonal-sum data. We distinguish the established implications
from the explicit constructions, and unrestricted Hilbert-space
carriers from finite matrix carriers.

\section{Target and precise representation levels}

We study the implication diagram among sharp projection-relation order reflection, effect-valued separation and complete-order reflection of matrix-valued states on the same finite OMP. We keep all orthogonal-sum relations and all distinct event labels fixed.

Let \(L\) be a finite OMP with \(0\ne1\), involution \(p\mapsto p'\)
and partial sum \(p\oplus q=p\vee q\) for \(p\le q'\).
An OMP map below always sends \(1\) to the unit and preserves all
defined orthogonal sums, including \(p\oplus p'=1\).
It sends \(0\) to zero, and it preserves order since
\(p\le q\) implies \(q=p\oplus r\) for some \(r\).
We use complex Hilbert spaces, not necessarily of finite dimension.
The specific sharp positive examples are also real, and the sharp
negative examples use only real linear identities.

\begin{definition}
The following predicates are on this fixed finite \(L\).
\begin{enumerate}[label=(\roman*)]
\item \(\Sharp(L)\): a sharp representation
  \(p\mapsto P_p\) by projections on a nonzero Hilbert space exists, 
  preserving orthogonal sums and reflecting order. In particular all
  distinct event labels stay distinct. Reflection of the complement
  relation automatically gives reflection of orthogonality. No
  preservation of arbitrary nonorthogonal joins is added.
\item \(\Pos(L)\): a representation by effects \(0\le E_p\le I\)
  exists, preserving orthogonal sums and separating all event labels.
  We require separation, not reflection of all ambient effect
  inequalities.
\item \(\Inf(L)\): the canonical ordered event span determined by
  all normalized matrix-valued states admits a concrete unital
  completely order-reflecting realization with distinct event labels.
  We specify its order in Section~2. Here the Hilbert carrier may be
  infinite-dimensional.
\item \(\Fin(L)\): the same condition as \(\Inf(L)\), now with a
  single finite-dimensional matrix carrier working at every matrix level.
\end{enumerate}
\end{definition}

Reflection in the third level concerns matrix order on the canonical
event \emph{span}, not merely positivity of each assigned effect.
We do not introduce a chosen operator multiplication, a prescribed
external operator system, or a different order on the source.
The separate local-extension question for matrix state restrictions is not addressed by this classification.

\section{The canonical matrix-state system}

Write \(e_p\) for the formal basis vector of an event \(p\) and set
\[
 V_0=\R^{L}/\langle e_0,\ e_{p\oplus q}-e_p-e_q:
                                      p\le q'\rangle_{\R},\qquad u=e_1.
\]
Use the same names for the quotient event vectors. Write
\[
 C_0=\operatorname{cone}\{e_p:p\in L\}.
\]
This is a closed finitely generated convex cone, not necessarily
pointed. It spans \(V_0\). Also \(u-e_p=e_{p'}\in C_0\), so \(u\)
is an order unit: for any finite linear combination \(v=\sum a_p e_p\),
both \((\sum |a_p|)u+v\) and \((\sum |a_p|)u-v\) belong to \(C_0\).

A scalar state is an orthogonal-sum-preserving \(s:L\to[0,1]\) with
\(s(1)=1\). These are exactly the positive functionals on \(V_0\)
normalized at \(u\). Likewise, a matrix state of size \(d\) gives a
positive unital real-linear map \(V_0\to M_d(\C)_{\rm sa}\), and the
correspondence is bijective. Positivity on \(C_0\) is equivalent to
positivity on each event, and \(u-e_p\in C_0\) enforces the upper
effect bound. The normalized scalar state space is a compact
polytope (possibly empty) in \([0,1]^L\).

Suppose first that scalar states exist. Let
\[
 N=C_0\cap(-C_0),\qquad V=V_0/N,\qquad
 C=C_0/N.
\]
The subspace \(N\) is the common kernel of scalar states: the dual
cone annihilates \(N\), and conversely the bipolar theorem gives
both \(v,-v\in C_0\) when all positive functionals vanish on \(v\).
Every nonzero positive functional can be normalized at \(u\), since
the order-unit property implies that a positive functional vanishing
at \(u\) is zero. The cone \(C\) is closed, generating, pointed and
polyhedral; \(u\) remains a nonzero order unit. Any positive map to
a matrix or to bounded self-adjoint operators annihilates \(N\)
because its target cone is pointed. Thus the quotient preserves the
entire matrix-state data, not simply one preferred scalar state.
If no scalar state exists, no unital effect or projection model
can exist (compose with a vector state). Neither faithful
matrix-state predicate holds; this case will always be counted
as all three false, not as a zero-dimensional realization.

\begin{lemma}\label{p023-lem:sep}
\(\Pos(L)\) holds if and only if scalar states separate all event
labels, if and only if the elements \(e_p\in V\) are pairwise
distinct (with nonempty state space). Whenever these conditions
hold a finite diagonal effect model exists.
\end{lemma}
\begin{proof}
For unequal self-adjoint effects \(E_p,E_q\), some unit-vector
expectations differ, by the polarization identity. These expectations
are scalar states. Conversely, if scalar states separate the finite
label set, choose finitely many states separating every pair and
take their diagonal sum. The common kernel construction above
gives the equivalence with distinct event vectors.
\end{proof}

The order associated to \emph{all} matrix states is not an arbitrary
selection of the largest or smallest matrix ordering. On \(V_\C\),
the complexification of \(V\), put
\[
 C^{\min}_d=\left\{\sum_{i=1}^{r}c_i\otimes A_i:
 A_i\in M_d(\C)^+ \right\},
 \qquad d\ge1,
 \tag{2.1}
\]
where \(c_1,\ldots,c_r\) are any finite list of nonzero ray
generators of \(C\). The set does not depend on this list. We use
the convention \(C^{\min}\) of Fritz--Netzer--Thom \cite{p023-FNT}:
smallest \emph{positive matrix cones}; in the OMIN/OMAX terminology
this is the maximal operator-system structure OMAX. The order
unit is \(u\), and the order unit at level \(d\) is \(u\otimes I_d\).

\begin{lemma}\label{p023-lem:os}
The cones (2.1) define an Archimedean operator system.
Its unital completely positive (UCP) maps to \(M_d(\C)\) are
exactly the matrix states of size \(d\) of \(L\) (via the event
vectors and complexification). Furthermore positivity at every
level is detected by all such matrix states.
\end{lemma}
\begin{proof}
The finite-dimensional pointed generating cone \(C\) has a
strictly positive linear functional \(f\) on \(C\setminus\{0\}\).
For a convergent sequence of sums in (2.1), the matrices
\(\sum f(c_i)A_i\) are bounded. Since each summand is positive
semidefinite, each \(A_i\) is bounded. A convergent subsequence
of the entire finite list yields a representation of the limit,
so (2.1) is closed. If \(Z,-Z\in C_d^{\min}\), evaluating any
scalar state on the first factor gives both a positive and
a negative semidefinite matrix, hence zero. The positive
functionals span \(V^*\) because \(C\) is pointed; therefore
\(Z=0\). Direct sums and matrix congruences preserve (2.1).
Any self-adjoint matrix over \(V_\C\) is a finite sum
\(\sum_j v_j\otimes B_j\) with \(v_j\in V\) and \(B_j=B_j^*\).
Take \(\lambda>0\) large enough that \(\lambda u\pm v_j\in C\)
and write \(B_j=B_j^+-B_j^-\) with \(B_j^\pm\ge0\).
Then
\[
 \sum_j v_j\otimes B_j+
             \lambda u\otimes\sum_j(B_j^++B_j^-)\ \in C_d^{\min}.
\]
Adding a further positive multiple of \(u\otimes I_d\)
minus the displayed order-unit term gives a scalar order-unit
bound. Closedness gives Archimedeanness. This proves the abstract
operator-system axioms.

For a positive unital map \(\phi:V\to M_d(\C)_{\rm sa}\),
its complex-linear extension sends every tensor
\(c_i\otimes A_i\) to \(\phi(c_i)\otimes A_i\ge0\). Thus it
is UCP; the converse follows already at level one.
The Choi--Effros representation theorem \cite{p023-CE,p023-FNT} realizes
our operator system as a unital concrete operator system in
\(B(H)\), with reflection of positivity at every level.
If a matrix \(Z\) is not positive there, take a vector in
a finite direct sum of copies of \(H\) witnessing a negative
quadratic form. The finite-dimensional span of its components
in \(H\) is nonzero, and compression of all operators to that
span is UCP and preserves this negative quadratic form.
Consequently some finite matrix state detects nonpositivity.
\end{proof}

This also explains the full joint-state meaning of the
complete-order condition. In any unital completely order-reflecting
realization \(S\subset B(H)\), every matrix state factors through
a UCP map on \(S\); it extends to \(B(H)\) by Arveson's extension
theorem \cite{p023-Arv}. Conversely, if a realization of the event span
into \(B(H)\) reproduces every matrix state by a UCP map from its
image, then positivity at any matrix level in its image implies
positivity under every matrix state and hence, by Lemma~\ref{p023-lem:os},
positivity in the canonical system. The map is already completely
positive by (2.1). In particular the universal joint-state property
includes all linear and matrix order, not just scalar separation.

\begin{theorem}\label{p023-thm:main}
For any finite nontrivial OMP \(L\):
\[
 \Sharp(L)\Longrightarrow\Pos(L)
 \quad\Longleftrightarrow\quad\Inf(L).
\]
Moreover
\[
 \Fin(L)\quad\Longleftrightarrow\quad
 \bigl(\Pos(L)\ \hbox{and the scalar-state polytope is a simplex}\bigr).
 \tag{2.2}
\]
The latter includes singleton state spaces as zero-dimensional
simplices, but never identifies distinct event labels. If \(\Fin(L)\)
holds, the minimum finite Hilbert carrier dimension equals the
number of vertices of the state simplex.
\end{theorem}
\begin{proof}
Sharp implies effect. Lemma~\ref{p023-lem:sep} and Lemma~\ref{p023-lem:os}
give \(\Pos\Rightarrow\Inf\), since an injective concrete realization
of the canonical span preserves distinct event vectors. The reverse
implication is immediate from the effect labels in a completely
order-reflecting model and is not a mere nonfaithful representation.

Fritz--Netzer--Thom, Theorem 4.7 in \cite{p023-FNT}, proves that over
a closed pointed polyhedral cone the smallest operator-system matrix
cones have a finite-dimensional concrete realization precisely for
a simplex cone. Its hypotheses hold for \(C\) above. A simplex
cone means that its generating extreme rays are linearly
independent; it is linearly isomorphic to an orthant.
Duality gives the same property for the dual cone. Intersecting
the latter with the hyperplane \(s(u)=1\), which cuts every
nonzero ray uniquely, gives a simplex of normalized states
if and only if \(C\) is a simplex cone. This gives (2.2),
with separation retained independently.

For completeness the minimum dimension in the simplex case is
explicit. If the normalized extreme states are \(s_1,\ldots,s_m\),
evaluation at them identifies \(V_\C\) with \(\C^m\),
\(u\) with the all-one vector, and (2.1) with entrywise matrix
positivity. The diagonal representation has dimension \(m\).
In any finite unital complete-order embedding into \(M_n\), let
\(D_i\) be the images of the coordinate unit vectors of \(\C^m\).
They are effects summing to \(I_n\). By scalar-level reflection
and finite dimension, each \(D_i\) has norm one (equivalently,
the \(i\)-th coordinate evaluation extends to a state on the
ambient matrices). Choose a unit vector \(\xi_i\) satisfying
\(D_i\xi_i=\xi_i\). The equality \(\sum D_i=I_n\) implies
\(D_j\xi_i=0\) for \(j\ne i\). Thus the vectors \(\xi_i\)
are mutually orthogonal, and \(n\ge m\).
\end{proof}

\begin{theorem}\label{p023-thm:binary}
Suppose the scalar-state space is a nonempty simplex.
Then a unital sharp representation on a nonzero Hilbert space
exists if and only if at least one binary scalar state exists.
A sharp representation reflecting order exists if and only if
the binary scalar states determine order:
\[
 p\not\le q \ \Longrightarrow\
 \exists s:L\to\{0,1\}\text{ a state with }s(p)=1,\ s(q)=0.
 \tag{2.3}
\]
The criterion works in arbitrary Hilbert dimension and, when
satisfied, gives a finite diagonal sharp representation.
\end{theorem}
\begin{proof}
By the simplex identification in Theorem~\ref{p023-thm:main}, any
unital effect map, also into arbitrary \(B(H)\), is of the form
\[
 E_p=\sum_{i=1}^{m}s_i(p)D_i,\qquad
 D_i\ge0,\quad\sum_i D_i=I.
 \tag{2.4}
\]
If every \(E_p\) is a projection and \(s_i(p)\in(0,1)\) for
some \(p\), then \(E_p\ge s_i(p)D_i\) and
\(I-E_p\ge(1-s_i(p))D_i\). For a positive operator dominated
by a multiple of a projection, its range lies in the range of
that projection (use its positive square root on the kernel).
The two ranges are orthogonal, hence \(D_i=0\).
Only binary vertices can have nonzero coefficients in (2.4).
Every binary state is extreme, because a convex combination
attaining only zero and one at all events has identical
constituents on every event.

A nonzero unital sharp representation thus requires a binary
state; conversely such a state itself is a unital sharp map.
If no binary state distinguishes an ordered failure \(p\not\le q\)
in (2.3), then all surviving coefficients satisfy
\(s_i(p)\le s_i(q)\), so every sharp model has \(E_p\le E_q\).
Conversely if (2.3) holds, the diagonal map using all binary states
reflects order and preserves all specified orthogonal sums.
\end{proof}

\section{An explicit 66-element OMP with two-dimensional universal
effect realization but no sharp realization}

Let \(J=\{-16,\ldots,-1,1,\ldots,16\}\). Take atoms \(a_j\),
formal complementary coatoms \(A_j\), and bounds \(0,1\).
The following 31 unordered triples describe three-atom
Boolean blocks:
\[
\begin{array}{rrr|rrr|rrr}
-13&3&10&-15&1&14&-10&-4&14\\
-9&4&5&-13&-1&14&-14&2&12\\
-14&5&9&-6&-5&11&-15&2&13\\
-15&6&9&-7&-1&8&-10&3&7\\
-10&-5&15&-11&3&8&-9&-3&12\\
-12&-1&13&-4&-2&6&-6&-2&8\\
-9&-4&13&-5&-1&6&-5&1&4\\
-14&3&11&-12&-3&15&-11&-5&16\\
-6&-3&9&-8&-7&15&-16&7&9\\
-11&-3&14&-9&-7&16&-8&-2&10\\
-8&1&7&&&&&&
\end{array} \tag{3.1}
\]
Let \(G\) be the graph on \(J\) joining each two slopes in
a displayed triple. Apart from bounds and reflexive pairs,
define the order by \(a_i\le A_j\) exactly when \(ij\) is an
edge of \(G\). Define the complement by \(a_i'=A_i\),
\(A_i'=a_i\), \(0'=1\), \(1'=0\).

\begin{lemma}\label{p023-lem:omp}
The graph in (3.1) yields an OMP \(L_*\) of 66 elements.
The same is true after adding the triple \((-16,-13,-9)\).
\end{lemma}
\begin{proof}
For either list, direct inspection (or the exact certificate
described below) gives three finite graph facts:
each vertex belongs to a triple; each edge occurs in exactly
one displayed triple; the common-neighbor set of its endpoints
consists precisely of the third vertex of that triple.
The relation defined above is an antisymmetric transitive
bounded order: a nonidentity nonbound relation goes only
from an atom to a coatom. Complement reverses order by
symmetry of \(G\), and is an involution without fixed nonbound
elements. Each element and its complement have supremum \(1\)
and infimum \(0\), since there are no graph loops.

The distinct nonzero orthogonal pairs are exactly adjacent atom
pairs and pairs of an atom with its complementary coatom.
In the first case \(a_i\oplus a_j=A_k\), where \(k\) is
the unique common neighbor; in the second case the sum is \(1\).
All sums with zero are defined. If \(a_i\le A_j\) with
\(i,j\) adjacent, the same triple gives the unique
orthomodular difference \(a_k=A_j\wedge a_i'\) and
\(A_j=a_i\oplus a_k\). The other comparable pairs are
bounds or equality, for which the orthomodular law follows
from the complement directly. These facts prove the
orthomodular-poset axioms; they also show that pairwise
orthogonal triples have a defined sum, since a triangle must
be precisely one of the listed blocks.
\end{proof}

\begin{lemma}\label{p023-lem:rank}
Let \(B\) be the \(31\times32\) incidence matrix of (3.1),
with columns in increasing slope order, and rows read from left
to right, top to bottom. Its rank over \(\R\) is 31, its
kernel is spanned by \(v=(j)_{j\in J}\), and deletion of the
last column leaves a determinant equal to \(48\).
\end{lemma}
\begin{proof}
Every triple in (3.1) has slope sum zero, so \(Bv=0\) and
the rank is at most 31. Exact integer elimination on
the specified minor gives \(48\ne0\).
The accompanying deterministic certificate
\texttt{check\_three\_levels.py} explicitly builds the two
graphs, checks their OMP axioms, and uses exact rational
arithmetic for that determinant and the rank tests. No
numerical rank threshold is used. The nonzero minor proves
the asserted kernel dimension.
\end{proof}

\begin{theorem}\label{p023-thm:66}
The complete family of size-\(d\) states on \(L_*\) is
parameterized, for every \(d\ge1\), by a self-adjoint matrix \(T\):
\[
 \begin{aligned}
 E_{a_j}&=\tfrac13 I_d+jT,&
 E_{A_j}&=\tfrac23 I_d-jT,\\
 E_0&=0,& E_1&=I_d,\qquad
 -\tfrac1{48}I_d\le T\le\tfrac1{48}I_d.
 \end{aligned} \tag{3.2}
\]
In particular \(L_*\) has a faithful complete-order model on
\(\C^2\) of minimum finite carrier dimension two.
It has no unital sharp Hilbert model, even without injectivity
or order reflection.
\end{theorem}
\begin{proof}
The OMP description shows that the only independent nontrivial
sum constraints are the three-atom block sums and complements.
Thus assignments of effects to its atoms are precisely the
positive matrices satisfying the linear system
\(B(E_{a_j})_{j\in J}=(I_d)_{1\le i\le31}\).
The particular constant solution is \(I_d/3\). By
Lemma~\ref{p023-lem:rank}, entrywise linear algebra gives exactly
\(E_{a_j}=I_d/3+jT\) for a self-adjoint \(T\).
The constraints from \(j=\pm16\) imply precisely the
two operator bounds on \(T\) in (3.2).
Conversely those bounds make all atom effects positive and
at most \(2I_d/3\); they satisfy every block sum and therefore
define an OMP state. This same argument works for bounded
self-adjoint operators on \emph{any} Hilbert space, since the
nonzero minor supplies a finite real-linear solution of
the system. No trace, matrix size or finite rank assumption
is needed.

At \(d=1\) the scalar state is described by the interval
\(-1/48\le t\le1/48\). The endpoint states together separate
all labels: different atoms have different slopes and common
intercept \(1/3\), different coatoms have different slopes and
common intercept \(2/3\), and at \(t=0\) the two intercepts and
the two bound values differ. Two affine functions coincide at
both distinct endpoints only if they are equal everywhere.
Thus the two-dimensional diagonal model
\[
 a_j\longmapsto
 \begin{pmatrix}1/3-j/48&0\\0&1/3+j/48\end{pmatrix}
 \tag{3.3}
\]
is faithful. Its linear span is the full diagonal system
\(\C^2\). Explicitly, for any \(T\) in (3.2), the UCP map
from that diagonal algebra to \(M_d\) is specified by the two
coordinate effects
\((I_d-48T)/2\) and \((I_d+48T)/2\).
Their sum is \(I_d\), and their positivity follows from the
bounds on \(T\). Equations (3.2) and (3.3) then give every
size-\(d\) state by this single diagram. Theorem~\ref{p023-thm:main}
also establishes that this finite carrier has minimum dimension
two, since the simplex has two vertices.

Finally every atomic effect in any Hilbert model is bounded
above by \(2I/3\). A projection with that upper bound is
zero, as is seen by evaluating on any unit vector in its
range. Hence all atom images would be zero in a sharp model,
contradicting any block sum \(I\ne0\).
\end{proof}

\begin{corollary}\label{p023-cor:augmentation}
The 66-element OMP \(L_0\) formed from (3.1) by adding the
triple \((-16,-13,-9)\) has a unique scalar state, assigning
\(1/3\) to every atom. It has no point-separating effect
model, no sharp model, and no faithful matrix-state realization.
\end{corollary}
\begin{proof}
Lemma~\ref{p023-lem:omp} gives the OMP. The new incidence row
has sum of slopes \(-38\ne0\) and hence kills the one-dimensional
homogeneous freedom \(t\) in (3.2). Since the constant
particular solution remains valid, the scalar state is unique.
All atoms coincide on it, so Lemma~\ref{p023-lem:sep} proves the
effect and faithful matrix-state failures. Sharp failure follows
also by the same uniform bound. Notice that existence of one
scalar state, or even of a concrete operator system for the
quotient after identifying every atom, is not a faithful
representation of the original 66 labels.
\end{proof}

\section{Complete implication diagram}

\begin{theorem}\label{p023-thm:patterns}
The only universal implications among \(\Sharp,\Pos,\Fin\)
for finite OMPs are those generated by
\[
 \Sharp\Longrightarrow\Pos,\qquad \Fin\Longrightarrow\Pos.
\]
All five possible truth patterns occur on finite OMPs.
For unrestricted carriers, \(\Inf\) is exactly \(\Pos\).
\end{theorem}
\begin{proof}
The necessary implications are already in Theorem~\ref{p023-thm:main}.
We exhibit each compatible pattern.

The four-element Boolean algebra \(B_4\) is sharp,
effect-separated and has a simplex state space.
The six-element OMP \(MO_2=B_4\boxplus B_4\) consists
of two binary Boolean blocks with only common bounds.
The two independent sharp coordinates on a Hilbert space of
dimension two can be chosen as distinct nonorthogonal rank-one
projections, not complements. Their four nontrivial event
images have no order comparabilities beyond equality, as
required. Its scalar-state space is the square \([0,1]^2\):
the probabilities on the two chosen atoms can be set
independently, their complements receiving the complementary
probabilities. This square is not a simplex, so \(\Fin(MO_2)\)
fails by Theorem~\ref{p023-thm:main}.

Theorem~\ref{p023-thm:66} gives the pattern of \(L_*\).
For the horizontal sum \(L_*\boxplus MO_2\), scalar-state
spaces form the Cartesian product of the interval and square.
Indeed the orthogonal relations stay inside a summand
apart from the common bounds. Nonbound event functions
on each factor are nonconstant, so labels across different
summands cannot coincide under every independent pair of
states. Within each summand the states separate labels.
The product polytope is a cube with eight extreme vertices
and affine dimension three, not a simplex. Restriction of
a unital sharp map to \(L_*\) is impossible. This gives
the fourth pattern, realized on \(66+6-2=70\) elements.
The fifth is Corollary~\ref{p023-cor:augmentation}.
The table summarizes the construction:
\[
\begin{array}{l|c|ccc|c}
\text{OMP}&\# L &\Sharp&\Pos&\Fin&\Inf\\\hline
B_4&4&1&1&1&1\\
MO_2&6&1&1&0&1\\
L_*&66&0&1&1&1\\
L_*\boxplus MO_2&70&0&1&0&1\\
L_0&66&0&0&0&0
\end{array}
\]
No other pattern can satisfy the necessary implications.
\end{proof}

For clarity, the finite-carrier failure of \(MO_2\) also follows
independently of the general simplex theorem. Suppose two
effects \(D,E\in M_n\) represent the two marked coordinates of
a finite universal matrix-state model. Each pair of rank-one
projections \(Q,R_t\in M_2\), with \(\operatorname{Tr}(QR_t)=t\)
for any \(0<t<1\), is a matrix state of the source OMP.
It must arise from a UCP map on the event operator system.
Extend it to \(C^*(I,D,E)\) by Arveson's theorem.
Since \(0\le D\le I\) and the image of \(D\) is a projection,
Schwarz's inequality and \(D^2\le D\) give
\(\phi(D)^2=\phi(D^2)\); thus \(D\) lies in the multiplicative
domain of \(\phi\). The same applies to \(E\).
Consequently the extension is a unital *-homomorphism onto
\(C^*(I,Q,R_t)=M_2\). The finite-dimensional algebra
\(C^*(I,D,E)\) has only finitely many simple summands.
A surjective homomorphism to \(M_2\) restricts to an
isomorphism on exactly one \(M_2\) summand. In each such summand
the trace of the product of the images of \(D,E\) is fixed,
contradicting all continuum-many \(t\).
The point is not that \(MO_2\) has no finite effect representation;
it has no \emph{single} finite model reproducing all its matrix
states by UCP maps.

\section{Scope, exact verification, and related literature}

The attached certificate verifies both 66-element diagrams without
assuming a graphical pasting theorem. In each case it checks all
\(4356\) ordered comparisons, all \(287496\) ordered triple tests,
complement involution, order reversal, antisymmetry,
transitivity, orthogonal suprema, and orthomodular differences.
It also checks the state endpoint label pairs (all 66 distinct)
and the augmented incidence rank. The exact determinant in
Lemma~\ref{p023-lem:rank} is \(48\), and the augmented rank is 32.
The construction is one explicit countermodel, not a minimal
event-count claim. The dimension two minimality, the five
possibility classification, and the simplex-class criterion
are general statements.

The underlying order-unit construction and concrete realization
theorem are standard. The finite-carrier part of
Theorem~\ref{p023-thm:main} is a direct application of
Fritz--Netzer--Thom \cite[Theorem 4.7]{p023-FNT}, whose original
theorem concerns pointed polyhedral cones with smallest
matrix cones. We do not claim the underlying operator-system
theorem as new. The author's earlier Problem 8 manuscript
\cite[Section 7, pp.\ 11--12]{p018-H8} already gives a 128-element
separation of scalar-state separation from faithful sharp
representation, and its Theorem 7.2 gives a family starting
at 352 elements with point-separating ordinary states but
no unital sharp model. Thus failure of
\(\Pos\Rightarrow\Sharp\) itself is not a new claim.
The explicit 66-element diagram above gives a stronger type
of separation: the full matrix-state data have a finite
two-dimensional universal operator-system realization,
while all sharp models are excluded. It also yields the
complete five-pattern table, including the converse failure
\(\Sharp\not\Rightarrow\Fin\), and the binary-state classification
inside the finite-carrier class. The earlier scalar countermodels
alone do not entail this stronger finite-carrier separation.

No general claim about priority over other finite orthogonal
diagram constructions is made.

The three-level implication question is settled, with both the unrestricted
and finite-carrier readings of the third level distinguished.
The construction does not identify effect separation with
order reflection of all ambient effect inequalities, and it
does not prescribe a stronger matrix order on the source
from added operations. It is a classification of the
original orthogonal-sum data and all normalized matrix-valued
states, not a solution of Problem 8 as a whole.